\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=22mm,vmargin=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\microtypesetup{expansion=false}
\usepackage{xcolor,tikz}
\definecolor{linkink}{HTML}{182C78}

\usepackage[bookmarksdepth=2,colorlinks=true,citecolor=linkink,linkcolor=linkink,urlcolor=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Fuhong Ma},pdftitle={Cycle decompositions of even graphs with and without girth restrictions}}
\newtheorem{conjecture}{Conjecture}

\makeatletter
\newcommand{\papercontents}{%
  \par\begingroup
  \small
  \setlength{\parskip}{0pt}%
  \renewcommand*{\l@section}[2]{%
    \addvspace{2.7pt}\begingroup
    \bfseries\@dottedtocline{1}{0em}{2.5em}{##1}{##2}%
    \endgroup}%
  \renewcommand*{\l@subsection}{\@dottedtocline{2}{2.5em}{2.9em}}%
  \pdfbookmark[1]{Contents}{contents}%
  \hypersetup{linkcolor=black,linktoc=all}%
  \tableofcontents
  \endgroup\clearpage}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{citedtheorem}{Theorem}

\newtheorem{citedprop}[citedtheorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\numberwithin{equation}{section}
\DeclareMathOperator{\cd}{cd}
\newcommand{\Hajos}{Haj\'os}

\begin{document}

\title{Cycle decompositions of even graphs\\with and without girth restrictions}
\author{Fuhong Ma\thanks{Corresponding author. Email: \href{mailto:mafuhongsdnu@163.com}{\texttt{mafuhongsdnu@163.com}}}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \renewcommand{\thefootnote}{\ensuremath{\ast}}%
  \begingroup\centering
  {\LARGE\@title\par}
  \vspace{7pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small Shandong University of Technology\par}
  \endgroup}
\makeatother
\maketitle

\begin{abstract}
\Hajos\ conjectured that every even graph on $n$ vertices decomposes
into at most $\lfloor(n-1)/2\rfloor$ cycles. We prove that $14.4(n-1)$
cycles suffice in general. For graphs of girth at least five we obtain
the bound $0.4754(n-1)$ by a computer-assisted proof. For all integers
$n\ge g$ with $g$ sufficiently large, the sharp upper bound on the cycle number
of an $n$-vertex even graph of girth at least $g$ is $\lfloor(n-1)/(g-1)\rfloor$ for odd
$g$ and $\lfloor(n-2)/(g-2)\rfloor$ for even $g$.
\end{abstract}

\papercontents

\section{Introduction}\label{sec:intro}

Veblen~\cite{Veblen} proved that the edges of a graph can be partitioned
into cycles if and only if all its degrees are even. We call such a graph
\emph{even} and write $\cd(G)$ for the least number of cycles in a
decomposition of an even graph $G$.

A vertex of degree $2r$ lies on exactly $r$ cycles in any decomposition.
In particular, $\cd(K_{2r+1})\ge r$. Equality holds by Walecki's
decomposition of $K_{2r+1}$ into Hamilton cycles (see
Alspach~\cite{Alspach}). \Hajos\ conjectured that this example is extremal.

\begin{conjecture}[{\Hajos, see Lov\'asz~\cite{Lovasz} and Dean~\cite{Dean}}]\label{conj:hajos}
Every even graph $G$ on $n\ge1$ vertices satisfies
\begin{equation}\label{eq:hajos}
                        \cd(G)\le\lfloor(n-1)/2\rfloor .
\end{equation}
\end{conjecture}

Lov\'asz recorded the conjecture with the bound $\lfloor n/2\rfloor$.
Dean observed that the two formulations are equivalent. To see this, take $k$ disjoint copies of $G$ and
identify the $k$ copies of one vertex. The resulting graph has
$k(n-1)+1$ vertices and requires $k\cd(G)$ cycles, since each cycle
lies in a single copy. Taking $k=2$ proves Dean's observation.
Letting $k$ tend to infinity shows that even the bound $n/2+o(n)$
for all even graphs would imply the conjecture.

Granville and Moisiadis~\cite{GM} proved the conjecture for graphs of
maximum degree at most four, and Seyffarth~\cite{Sey} proved it for planar
graphs. Fan and Xu~\cite{FXfinite} extended the latter result to graphs
embeddable in the projective plane. Fuchs, Gellert and
Heinrich~\cite{FGHfinite} proved the conjecture for graphs of pathwidth at
most six. For dense graphs, Gir\~ao, Granet, K\"uhn and
Osthus~\cite[Theorem~1.10(ii)]{GGKO} obtained the asymptotic bound
$\cd(G)\le n/2+o(n)$ whenever $\delta(G)\ge\alpha n$ for a fixed
$\alpha>0$. The argument with $k$ copies does not apply here, since
the degrees away from the identified vertex stay fixed as $k$ grows.

We mention two related results on paths and on cycle covers. Lov\'asz~\cite{Lovasz} proved
that every graph on $n$ vertices can be decomposed into at most
$\lfloor n/2\rfloor$ paths and cycles. Fan~\cite{FanCover} proved
that the edges of every even graph on $n$ vertices can be covered by
$\lfloor(n-1)/2\rfloor$ cycles.

Erd\H{o}s and Gallai conjectured that every $n$-vertex graph
decomposes into $O(n)$ cycles and single edges (see~\cite{EGP}). This is equivalent to asking whether
$\cd(G)=O(n)$ for every even graph $G$. Indeed, repeatedly removing
cycles from an arbitrary graph leaves a forest, and the union of the
removed cycles is even. Conversely, in a decomposition of an even graph
into cycles and single edges, the single edges themselves form an even
graph and hence can be decomposed into cycles.

The circumference theorem of Erd\H{o}s and Gallai~\cite{EGconst} gives
an $O(n\log n)$ bound by successive removal of longest cycles.
Conlon, Fox and Sudakov~\cite{CFS} improved this to $O(n\log\log n)$,
and Buci\'c and Montgomery~\cite{BM} obtained $O(n\log^* n)$.
Kim~\cite{Kim} and OpenAI~\cite{OpenAI} independently proved the
linear bound.

\par\pagebreak[3]
In his concluding remarks, Kim~\cite{Kim} asks for the best constant
in the linear bound for cycles and single edges. We give an explicit
bound for decompositions of even graphs into cycles. Let
$\rho(G)=|V(G)|-b(G)$, where $b(G)$ counts all components of $G$,
including isolated vertices.

\begin{theorem}\label{linear}
Every even graph $G$ on $n\ge1$ vertices satisfies
\[
           \cd(G)\le \left\lfloor\frac{72}{5}\rho(G)\right\rfloor
                  \le \lfloor14.4(n-1)\rfloor .
\]
\end{theorem}

Equality in~\eqref{eq:hajos} also holds for a graph with only $3r$ edges
on $2r+1$ vertices. Take a chain of $r$ triangles, consecutive triangles
sharing a single vertex and all other pairs disjoint. The triangles are
the only cycles of this graph. Even if we forbid triangles, the
coefficient $1/2$ cannot be improved. Indeed, $K_{2,2r}$ consists of $2r$ internally disjoint paths of
length two with common ends, and every cycle uses exactly two of
them. Hence
\[
               \frac{\cd(K_{2,2r})}{\rho(K_{2,2r})}
                    =\frac{r}{2r+1}\longrightarrow\frac12 .
\]
We show that forbidding both triangles and quadrilaterals suffices to
obtain a coefficient strictly smaller than $1/2$.

\begin{theorem}[Computer-assisted]\label{main}
Every even graph $G$ of girth at least five satisfies
\[
                  \cd(G)\le \frac{2377}{5000}\rho(G)=0.4754\,\rho(G).
\]
\end{theorem}

In particular, Conjecture~\ref{conj:hajos} holds for graphs of girth at least
five. How does the best possible bound depend on the girth?

Let $M_g(n)$ denote the maximum of $\cd(G)$ over connected even graphs
of order $n$ and girth at least $g$, where $n\ge g\ge3$. Replacing each triangle
in the chain by a cycle of length $g$ gives a graph on $1+r(g-1)$
vertices whose only cycles are the $r$ cycles in the chain. For even $g$,
we can instead join two vertices by $2r$ internally disjoint paths of
length $g/2$. This graph has $2+r(g-2)$ vertices. Every cycle consists
of two of the paths, and pairing the paths arbitrarily gives a
decomposition into $r$ cycles. See Figure~\ref{fig:girth}.

\begin{figure}[htb]\centering
\begin{tikzpicture}[draw=black,line width=.75pt,line join=round,line cap=round]
\begin{scope}[xshift=-3.3cm]
\foreach \i in {-1,0,1}{
 \begin{scope}[shift={({1.84*cos(90/7)*\i},0)}]
 \draw (90:.92) \foreach \j in {1,...,6} {-- ({90+360*\j/7}:.92)} --cycle;
 \foreach \j in {0,...,6}{\fill ({90+360*\j/7}:.92) circle(1.55pt);}
 \end{scope}
}
\foreach \i in {-1,1}{\fill ({.92*cos(90/7)*\i},{-.92*sin(90/7)}) circle (2.25pt);}
\node[font=\small] at (0,-1.63) {Odd $g$, $1+r(g-1)$ vertices};
\end{scope}
\begin{scope}[xshift=3.3cm]
\foreach \h in {-1.16,-.69,-.22,.22,.69,1.16}{
 \draw (-2.25,0)--(-1.3,{.76*\h})--(0,\h)--(1.3,{.76*\h})--(2.25,0);
 \foreach \x in {-1.3,1.3}{\fill (\x,{.76*\h}) circle(1.55pt);}
 \fill (0,\h) circle(1.55pt);
}
\foreach \x in {-2.25,2.25}{\fill (\x,0) circle(2.25pt);}
\node[font=\small] at (0,-1.63) {Even $g$, $2+r(g-2)$ vertices};
\end{scope}
\end{tikzpicture}
\caption{The two constructions for $r=3$, with $g=7$ on the left and $g=8$ on the right.}\label{fig:girth}
\end{figure}

Subdividing an edge preserves the cycle number, since any cycle
using one of the two new edges must use both. It cannot decrease
the girth. The two constructions therefore give the lower bounds in
the following theorem for every $g\ge3$. We prove that they are sharp
for all sufficiently large $g$.

\begin{theorem}\label{thm:sharp}
There is an integer $g_0$ such that for all integers $n\ge g\ge g_0$,
\begin{equation}\label{eq:sharp}
 M_g(n)=
 \begin{cases}
    \lfloor(n-1)/(g-1)\rfloor &\text{if $g$ is odd},\\[3pt]
    \lfloor(n-2)/(g-2)\rfloor &\text{if $g$ is even}.
 \end{cases}
\end{equation}
More generally, if $G$ is an even graph on $n$ vertices of girth at
least $g\ge g_0$ and $u(G)$ is the number of its components containing
an edge, then
\[
 \cd(G)\le
 \begin{cases}
 \lfloor\rho(G)/(g-1)\rfloor &\text{if $g$ is odd},\\
 \lfloor(\rho(G)-u(G))/(g-2)\rfloor &\text{if $g$ is even}.
 \end{cases}
\]
\end{theorem}

The difference between odd and even girth already arises for four
internally disjoint paths with common ends in a graph of girth at
least $g$. If their lengths are
$a\le b\le c\le d$, then $a+b\ge g$ and $c,d\ge\lceil g/2\rceil$.
For odd $g$ their union therefore has at least $2g-1$ vertices, just
as many as two $g$-cycles meeting in one vertex. For even $g$, four
paths of length $g/2$ use only $2g-2$ vertices.

\subsection{Outline of the proofs}

We first prove Theorem~\ref{main} in Section~\ref{sec:girthfive}.
Consider a decomposition obtained by successively removing a longest
cycle, keeping all vertices. If $c$ is the length of the cycle removed
at a given step and $j$ is the increase in the number of components,
then the sum of the $c$'s is $e(G)$ and the sum of the $j$'s is
$\rho(G)$. We show that $2c+7j\ge38$ at every step. Summing gives
$38\cd(G)\le2e(G)+7\rho(G)$, which implies~\eqref{eq:hajos}
when $e(G)\le6\rho(G)$. For denser graphs we
also need a lower bound on $c$ in terms of the current average degree.
We obtain it by counting pairs of vertices on a longest cycle
which have a common neighbour outside the cycle and extending
the count to the components left after deleting its vertices.

For Theorem~\ref{thm:sharp} we would like each deletion to increase
the number of components by $g-1$ if $g$ is odd and by $g-2$ if $g$
is even. We prove in Sections~\ref{sec:weights}--\ref{sec:centres}
that this increase can be obtained on average by removing a family of
edge-disjoint cycles at each step. The proof gives no explicit value
of $g_0$.

The proof of Theorem~\ref{linear} occupies
Sections~\ref{sec:general}--\ref{lin:numerics}. Kim~\cite{Kim} reduced
the Erd\H{o}s--Gallai problem to finding cycle packings in graphs of
polynomial minimum degree. His argument allows a linear number of
edges to be left uncovered. To obtain the constant in Theorem~\ref{linear}
we apply further packing arguments to these edges. For the last few applications we bound a weighted sum of the number of
cycles used and the number of edges left over.

\subsection{Notation}

All graphs are finite and simple unless otherwise specified, and all
cycles are simple. We write $|G|=|V(G)|$ and $e(G)=|E(G)|$. An \emph{Eulerian} graph is
a connected even graph. We set $\cd(G)=0$ for an edgeless graph.
Both $\cd$ and the graphic rank $\rho$ are additive over components
and under identification of one vertex of a graph with a vertex of a disjoint graph. The \emph{circumference} of a graph containing
a cycle is the length of a longest cycle. We give forests infinite
girth.

\section{Graphs of girth at least five}\label{sec:girthfive}

Suppose that an even graph $G$ has girth at least five. If we delete
the edges of a longest cycle of length $c$, how many components do we
create? If $c=5$, any path between vertices of the cycle that uses no
edge of the cycle and has no internal vertex on it would have length
at most two and form a triangle or a quadrilateral. Thus the five
vertices end up in distinct components and the increase is four. For $c=6$ the increase is still at least four. In general, Lemma~\ref{r5:ears} gives an increase of at
least $2(19-c)/7$, which is useful only for $c<19$.

For longer cycles we use a bound on the number of edges in terms of
the circumference. We shall prove that a graph $B$ of girth at least
five and circumference $c\ge400$ satisfies $e(B)\le0.63\sqrt c\,\rho(B)$.
For smaller values of $c$ we need the more precise bounds in
Proposition~\ref{density}. These estimates hold without any assumption
on the parities of the degrees.

\subsection{Boundaries along a longest cycle}
Let $C$ be a longest cycle of length $c$. A path with distinct ends
on $C$ and all its internal vertices outside $C$ is no longer than
the shorter arc between its ends, since otherwise we could replace
that arc and obtain a longer cycle. We shall use this observation
recursively. After deleting $V(C)$, we keep the positions of the
neighbours of each remaining component on $C$. The next lemma shows
how to assign positions to the new boundary vertices at each subsequent
step. Distances between positions are measured on the cycle of length
$c$. For disjoint vertex sets $P,T$, let $e(P,T)$ count the edges
between $P$ and $T$, and let $e(P)$ count the edges within $P$.

\begin{lemma}\label{r6:map}
Let $B$ be a $2$-connected graph of circumference $c$. Construct
a rooted tree of vertex sets as follows. The root is $V(B)$, and its
children are the vertex sets of the components obtained by deleting
the vertices of a longest cycle. At any other node $S$, let
$A=N_B(S)\setminus S$. Choose a longest path with distinct ends
$a,b\in A$ and a nonempty set of internal vertices, all in $S$.
The children of $S$ are the vertex sets of the components left in
$B[S]$ after deleting these internal vertices.

For each nonroot node $S$ there is an injection $f$ of $A$ into the
vertex set of a cycle of length $c$ with the following property. If
$x,y\in A$ are distinct, then every $x,y$-path with at least one
internal vertex and all internal vertices in $S$ has length at most
the distance between $f(x)$ and $f(y)$ on the cycle.
\end{lemma}
\begin{proof}
Each $S$ other than the root misses all vertices of the original
cycle. Its external neighbourhood $A$ therefore has at least two
vertices by $2$-connectivity, and the connectedness of $B[S]$ gives
the required path. Initially use the original vertex positions on the longest cycle. Either arc closed with a path through $S$ gives a cycle, so the longer arc proves the bound.

Suppose the chosen path is $a=p_0,p_1,\ldots,p_w=b$. We have $w\le d(f(a),f(b))\le c/2$. Every neighbour outside a child component $D$ lies in $A$ or
on the chosen path. Retain all old boundary positions still needed. For $1\le i<w$, place each $p_i$ needed in the new boundary $i$ steps from $f(a)$ along a fixed shorter arc to $f(b)$. Consider a path with nonempty interior in $D$, of length $h$, between two new boundary vertices in the sense of the lemma. Two old endpoints are covered by the previous invariant. Between $p_i,p_j$ with $i<j$, replacing the corresponding segment of the chosen path gives $h\le j-i$. This includes an endpoint $a$ or $b$ if present. The assigned distance is $j-i$ for $0\le i<j<w$. When $j=w$ it is at least $w-i$, since $b$ retains its original position. Finally, for an old endpoint $x\ne a$ and an internal $p_i$, prefixing $a,\ldots,p_i$ gives a path through $S$ from $a$ to $x$, whence
\[
 i+h\le d(f(a),f(x))\le i+d(f(p_i),f(x)).
\]
The concatenated path is simple because $D$ misses the chosen path. This proves the inequality. Any two distinct boundary points are joined by a path through $D$ of length at least two, so the assigned positions are distinct. Notice that only the original boundary is required to lie on a cycle of $B$.
\end{proof}

\begin{lemma}\label{boundary}
Suppose that $B$ in Lemma~\ref{r6:map} has girth at least five.
For a nonroot node $S$, let $a$ count the vertices of $A$ with at
least three neighbours in $S$. The remaining vertices of $A$ together
send at most $\lfloor c/2\rfloor-3a$ edges to $S$. Moreover, $a=0$
if $|S|\le5$.
\end{lemma}
\begin{proof}
Use a spanning tree of $S$. Two distinct neighbours of a boundary vertex have tree distance at least three, since a shorter tree path gives a triangle or quadrilateral. At each boundary vertex $x$ select a pair of neighbours at maximum distance $D_x$, permitting a repeated neighbour for a singleton. Three neighbours have pair distances summing to an even integer at least ten, as each edge of their minimal subtree is counted twice. Thus they need at least six vertices and some pair has distance at least four.

For two boundary vertices $x,y$, some cross distance between the selected pairs is at least $(D_x+D_y)/2$. Indeed the largest of the three sums of distances of two disjoint pairs of four labelled points in a tree occurs at least twice. An edge separating one point from three contributes equally to all sums. Edges giving a two--two separation induce the same partition since edge cuts of a tree cannot cross, and each contributes two to the same two sums. This also proves the assertion for repeated points. Adding the two attachment edges, Lemma~\ref{r6:map} bounds the distance on the circle below by $2+(D_x+D_y)/2$. Sum over successive boundary vertices in cyclic order, using both gaps when there are two vertices. If $a_i$ counts the boundary vertices having exactly $i$ neighbours
in $S$, the sum of the directed gaps around the circle gives
\[
 c\ge \sum_{x\in A}(2+D_x)\ge 2a_1+5a_2+6a.
\]
In particular $a_1+2a_2\le\lfloor c/2\rfloor-3a$, as required.
\end{proof}

At the root the boundary positions lie on a longest cycle of $B$.
Two paths of length two through vertices outside the cycle may together
give a longer cycle. This restricts the pairs of positions that can
have a common neighbour outside the cycle.

\begin{lemma}\label{fivepairs}
Let $C$ be a longest cycle of length $c$ in a graph of girth at least five. Number its vertices modulo $c$. Call an ordered pair of distinct positions active if the vertices have a common neighbour outside $C$. The number of active pairs is at most
\[
                         H_c=\left\lfloor c(4c-19)/10\right\rfloor.
\]
\end{lemma}
\begin{proof}
For an active pair $(i,j)$ the forward distance $d=j-i\bmod c$ lies in $[3,c-3]$. Neither arc may have length one or two. The assertion follows at once if $c=5$. For $c\ge6$ an active pair excludes $(i+a,j+b)$ whenever
\[
                       (a,b)\in\{(1,1),(1,2),(2,1)\}.
\]
The two outside neighbours would be distinct since one of the two shifts is one and there are no triangles. The endpoints occur in the order $i,i+a,j,j+b$. Replace the arcs from $i$ to $i+a$ and from $j$ to $j+b$ by the two paths of length two, traversing one retained arc in reverse. This is one simple cycle of length $c+4-a-b>c$.

Consider the five pairs, in the indicated order,
\[
 (i,j),\quad(i+1,j+1),\quad(i+2,j+2),\quad
 (i+3,j+3),\quad(i+1,j+2).
\]
The first three successive shifts are $(1,1)$, the fourth is
$-(2,1)$ and the last, returning to the first pair, is $-(1,2)$.
Thus two consecutive entries cannot both be active, so at most two
of the five are active. Sum over $i$ and $3\le d\le c-3$. If there are $A$ active pairs and $A_3$ of forward distance three, the first four terms count $4A$ and the last counts $A-A_3$. The forward distance $c-2$ contributes nothing. At distance three no two consecutive starting positions work, so $A_3\le c/2$. Hence $5A\le 2c(c-5)+c/2$.
\end{proof}

\subsection{A density criterion}\label{criterion}
For disjoint sets $P,T$, let $d_P(v)$ denote the number of neighbours of $v$ in $P$. Write $p=|P|\ge1$, $t=|T|$, $b=e(P,T)$, and $u=\sum_{v\in T}d_P(v)(d_P(v)-1)$. In a graph of girth at least five,
\begin{equation}\label{pairs}
 \frac{4e(P)^2}{p}+u\le p(p-1),\qquad
 b^2\le t(u+b).
\end{equation}
Indeed, ordered adjacent pairs of $P$ and pairs with a common neighbour in $P\cup T$ are disjoint, and such a common neighbour is unique. Thus
\[
 p(p-1)\ge 2e(P)+\sum_{v\in P} d_P(v)\big(d_P(v)-1\big)+u
 =\sum_{v\in P} d_P(v)^2+u .
\]
Also $\sum_{v\in T} d_P(v)^2=u+b$. Applying Cauchy--Schwarz to
the two sums of squares gives \eqref{pairs}. Put
\[
 D_5(p)=\left\lfloor p\sqrt{p-1}/2\right\rfloor,\qquad
 A(p,t)=t/2+\sqrt{(t+p/4)(p(p-1)+t/4)} .
\]
Then $e(P)\le D_5(p)$ and $e(P)+b\le A(p,t)$. For $t>0$ the latter follows by applying Cauchy--Schwarz to
$4e(P)^2/p+(b-t/2)^2/t\le p(p-1)+t/4$. For $t=0$ it follows directly.

If $B$ is a graph of minimum order violating
$e(B)\le\lambda(|B|-1)$ among nonempty subgraphs of a given graph,
then deleting a nonempty proper set $S$ removes more than
$\lambda|S|$ edges. We apply this observation to the tree in
Lemma~\ref{r6:map}. Condition~(1) below rules out nonroot nodes of
orders $x+1,\ldots,M$. Thus if $S$ is a deepest node of order
greater than $M$, every child of $S$ has order at most $x$.
Conditions~(2) and~(3) deal with $S$ according as it is the root
or not. For $z>0$ put $g(z)=(z+1/z)/4$.
\begin{lemma}\label{cert}
Let $B$ be a $2$-connected graph of girth at least five and
circumference $c$. Let $\lambda>0$ and suppose that more than
$\lambda|S|$ edges are incident with each nonempty proper subset
$S$ of $V(B)$, counting each edge once. Suppose further that there
are integers $0\le x<M$ with $M\ge\lfloor c/2\rfloor$ and positive
reals $K,r$ satisfying the following conditions.
\begin{enumerate}
\item $M\le2\lambda\sqrt{M-1}$. For $x<s\le M$ and $0\le a\le\lfloor c/6\rfloor$, both integral, with $a=0$ required for $s\le5$, we have
\begin{equation}\label{mid}
 \min\{D_5(s+a),\lfloor A(s,a)\rfloor\}+\lfloor c/2\rfloor-3a\le\lambda s .
\end{equation}
\item Let $\mu=\max(\{0\}\cup\{D_5(i)/i:1\le i\le x\})$ and $h=\lambda-\mu-1/2$. We have $g(K),g(r)\le h$. For some $H_c\le H<c(c-1)$ put $D_*=c(c-1)-H$. Then
\begin{equation}\label{root}
   16K^2D_*\ge c,\qquad KH+\tfrac12\sqrt{cD_*}\le\lambda(c-1).
\end{equation}
\item At the four choices $w\in\{1,\lfloor c/2\rfloor-1\}$ and $a\in\{0,\lfloor c/6\rfloor\}$, put $p=w+a$. We require
\begin{equation}\label{four}
 r p(p-17/16)+g(r)p/4+\lfloor c/2\rfloor-3a
 \le\lambda w+(h-g(r))(M+1-w).
\end{equation}
\end{enumerate}
Then $e(B)\le\lambda(|V(B)|-1)$.
\end{lemma}

\begin{proof}
Write $N=|V(B)|$. If $N\le M$, then $D_5(N)/(N-1)\le M/(2\sqrt{M-1})$ by monotonicity on $[2,\infty)$, as required. Otherwise, apply Lemma~\ref{r6:map}, viewing $V(B)$ as the root. At any later node $S$ write $s=|S|$ and denote the boundary vertices having at least three neighbours in $S$ by $Q$. Put $a=|Q|$. If $x<s\le M$, the number of edges incident with $S$ is at
most the left side of \eqref{mid}. Indeed $e(S)+e(S,Q)$ is bounded by both terms in the minimum, and Lemma~\ref{boundary} accounts for all remaining edges. Thus no node has order strictly above $x$ and at most $M$.

Take a deepest node $S$ of order above $M$. Let $W$ be the set removed there and $T=S\setminus W$, with $w=|W|$, $t=|T|$. Each component of $T$ has order at most $x$, whence $e(T)\le\mu t$. At the root take $Q=\varnothing$ and $a=0$. Put $P=W\cup Q$, $p=w+a$. Apply \eqref{pairs} with this $P,T$.

\paragraph{The root.}
Here $P$ is the vertex set of a longest cycle. Since two distinct vertices have at most one common neighbour, Lemma~\ref{fivepairs} gives $u\le H$. If $t>0$, the inequality $g(K)\le h$ gives
\[
 b-(\lambda-\mu)t\le K(b^2/t-b)\le Ku .
\]
Indeed, writing $z=b/t$, we have
\[
 K(z^2-z)-z+\lambda-\mu
 =K\left(z-\frac{1+K}{2K}\right)^2+h-g(K)\ge0.
\]
The second inequality follows from \eqref{pairs}. If $t=0$ the outer inequality still holds. Therefore
\[
 e(B)-\lambda t\le Ku+\tfrac12\sqrt{c(c(c-1)-u)}
 \le KH+\tfrac12\sqrt{cD_*}\le \lambda(c-1).
\]
For the middle inequality, the derivative with respect to $u$ on
$[0,H]$ is at least $K-\sqrt{c/D_*}/4\ge0$ by \eqref{root}. Since
$N=c+t$, this gives the desired bound.

\paragraph{Any other node.}
The chosen ear gives $1\le w\le\lfloor c/2\rfloor-1$. Put $X=t+p/4$ and $Y=p(p-17/16)$. Since $Y+X/4=p(p-1)+t/4\ge0$, the arithmetic--geometric mean inequality gives
\[
 A(p,t)=t/2+\sqrt{X(Y+X/4)}
 \le t/2+rY+g(r)X .
\]
Here we used $\sqrt{XV}\le X/(4r)+rV$ with $V=Y+X/4$.
Every edge incident with $S$ either lies in $P$, lies in $T$,
joins $P$ to $T$, or has one end in $A\setminus Q$. By
Lemma~\ref{boundary} their number is at most
\[
 A(p,t)+\mu t+\lfloor c/2\rfloor-3a .
\]
Subtracting $\lambda(t+w)$ gives an upper bound of
\[
 rY+g(r)p/4+\lfloor c/2\rfloor-3a-\lambda w-(h-g(r))t .
\]
Here any edges inside $Q$ have simply been overcounted. Replace $t$ by its lower bound $M+1-w$, since $g(r)\le h$. The resulting function is convex in $(w,a)$, hence at most its maximum at the four corners. By \eqref{four} it is nonpositive, contrary to the incidence hypothesis.
\end{proof}

\subsection{Verification of the density estimates}
\paragraph{The case $c\ge400$.}
We apply Lemma~\ref{cert} with
\[
 \lambda=0.63\sqrt c,\quad x=\lfloor0.06c\rfloor,\quad M=\lfloor0.88c\rfloor,
 \quad K=r=0.58/\sqrt c,\quad H=0.4c^2 .
\]
Clearly $M\ge c/2$ and $M^2/(M-1)\le M+2\le 4\lambda^2$. For \eqref{mid} write $m=s/c$, $k=a/c$. We have $0.06<m\le0.88$ and $0\le k\le1/6$. Since $a/4\le s$, we have $s(s-1)+a/4\le s^2$. Using $A(s,a)$, the left side divided by $s\sqrt c$ is at most
\[
                 \sqrt{m/4+k}+\frac{1/2-5k/2}{20m}.
\]
For fixed $k$ its maximum on the closed interval in $m$ is at an endpoint, since $m^2/\sqrt{m/4+k}$ is increasing and thus the derivative changes sign at most once, from negative to positive. At $m=0.06$ use the tangent bound $\sqrt z\le 0.12+z/0.48$.
The terms in $k$ cancel, leaving $0.12+0.015/0.48+0.5/1.2<0.569$. At $m=0.88$ the expression is increasing in $k$ by differentiation and is less than $0.628$ at $1/6$.

We have $\mu\le\sqrt{0.06c}/2$, so $h/\sqrt c>0.482$, and $g(r)/\sqrt c<0.432$. The first condition in \eqref{root} follows from $16(0.58)^2(0.6-1/400)>1$. The second follows from
\[
              0.58\cdot0.4+\sqrt{0.6}/2<0.63\cdot399/400 .
\]
Finally write $z=w/c$ and again $k=a/c$. The left side of \eqref{four} minus the right side, divided by $c^{3/2}$, is at most
\[
 0.58(z+k)^2+0.108(z+k)+(1/2-3k)/20
                -0.63 z-0.05(0.88-z).
\]
For $k=0,1/6$ respectively the values are $-19/1000,-89/9000$
at $z=0$, and $-11/100,-19/4500$ at $z=1/2$. All four numbers
are negative. Convexity proves \eqref{four} throughout the rectangle.

\paragraph{The case $5\le c<400$.}
We take $H=H_c$. Each row in \texttt{witnesses.tsv} consists of six integers $c,L,x,M,B,R$ specifying
$\lambda_c=L/100$, $K=B/10^5$ and $r=R/10^5$ for Lemma~\ref{cert}. For example the rows at $15$ and $399$ are
\[
 (15,253,3,19,19000,23750),\qquad (399,1224,20,364,2609,2844).
\]
The supplementary files \texttt{witnesses.tsv} and
\texttt{verify\_density.py} give the certificate and its verification.
We describe the checks here. The first column lists the integers
$5,\ldots,399$ in order. For each row we check the ranges of the
parameters and square both sides of $M\le2\lambda_c\sqrt{M-1}$.
For each admissible pair $s,a$ put
$v=\lfloor Ls/100\rfloor-\lfloor c/2\rfloor+3a$.
If $D_5(s+a)>v$, we check that
\[
 4(v+1)-2a>0,\quad
 (4(v+1)-2a)^2>(s+4a)(4s(s-1)+a).
\]
Together these inequalities are equivalent to $A(s,a)<v+1$.
To evaluate $D_5(i)$, we take the integer square root of $i^2(i-1)$,
divide by two and round down. We then compute $\mu$ and $h$, check
that $g(K),g(r)\le h$, and verify~\eqref{root} by checking
$16K^2D_*\ge c$ and
\[
   v'=\lambda_c(c-1)-KH\ge0,\qquad 4(v')^2\ge cD_* .
\]
Finally we check~\eqref{four} at the four corners. All 395 rows
satisfy the required inequalities. These checks use only rational
arithmetic.

\begin{proposition}\label{density}
Put $z_4=0$, $z_c=\max_{5\le i\le c}\lambda_i$ for $5\le c<400$ and $z_c=0.63\sqrt c$ for $c\ge400$. If every cycle of a graph $G$ has length between five and $c$, where $c\ge5$, then
\[
                         e(G)\le z_c\rho(G).
\]
\end{proposition}
\begin{proof}
The sequence is nondecreasing, with $z_5>1$, $z_{399}=12.24$
and $z_{400}=12.6$. If the conclusion fails, a component violates the bound. Take a smallest subgraph $B$ of order $N\ge2$ with $e(B)>z_c(N-1)$. It is connected and has no cut vertex by additivity over a split at one vertex. Since $z_c>1$, it contains a cycle. Deleting a nonempty proper set $S$ loses more than $z_c|S|$ edges by minimality, also when only one vertex remains. Apply Lemma~\ref{cert} at the actual circumference $i$ of $B$ with the certified value $\lambda_i$ for $i<400$ or $0.63\sqrt i$ otherwise. Either value is at most $z_c$, giving a contradiction.
\end{proof}

\subsection{Short cycles and the number of components}\label{sec:earshort}

\begin{lemma}[Computer-assisted]\label{r5:ears}
Let $G$ be a simple even graph of girth at least five. If $C$ is a longest
cycle of length $c$ and deleting its edges increases the number of
components by $j$, then
\[
                    2c+7j\ge38 .
\]
\end{lemma}

\begin{proof}
The inequality is immediate for $c\ge19$, so assume $5\le c\le18$. Let $B$ be the maximal
$2$-connected block containing $C$. This block is even, since an
edge decomposition of $G$ into cycles restricts to one of $B$. Label
the vertices of $C$ cyclically by $0,\ldots,c-1$ and call them terminals.
Write $U$ for the terminals of degree two in $B$. Any path joining two
distinct vertices of $B$ stays inside $B$, for an excursion outside it
would enlarge the block. Thus each terminal in $U$ belongs to a separate
component after deletion, containing no other terminal. In particular
$j\ge |U|$ if $|U|<c$, and $j\ge c-1$ otherwise.

We verify that
\[
                  |U|\ge \left\lceil 2(19-c)/7\right\rceil
\]
by considering all possible sets $U$ smaller than this bound, up to
the symmetries of $C$. For each $U$ we start with $F=C$ and add
paths with distinct ends in $F$ and all internal vertices new.
In this way $F$ remains $2$-connected. We add no edges at terminals
in $U$. For the other terminals we require only that their degrees
eventually reach four. In particular, we impose no parity condition
on $F$.

Choose a terminal $x\notin U$ with $d_F(x)<4$. If $F$ extends to
$B$, then every unused edge of $B$ at $x$ starts a path to some
$y\in V(F)\setminus(\{x\}\cup U)$ with all internal vertices outside
$F$. Indeed, if the other end of the edge is new, use the connectivity
of $B-x$ to reach $F$ and stop at the first vertex of $F$. This
vertex cannot belong to $U$, since both edges of $B$ at each vertex
of $U$ already lie on $C$.

The length $w$ of such a path is at most $c/2$. If $y\notin V(C)$,
extend the path in $F-x$ from $y$ to the first terminal it meets.
In either case we have a path between distinct terminals, internally
disjoint from $C$, which forms a cycle with the longer arc of $C$.

Let $a$ and $b$ be the minimum and maximum lengths of simple $x,y$-paths
in $F$. The complete list of lengths to try at $y$ is
\[
            \max(1,5-a)\le w\le\min(\lfloor c/2\rfloor,c-b).
\]
Indeed, each new cycle is the union of the added path and an old
$x,y$-path. The lower bound on $w$ also excludes a duplicate edge.
For each pair $(y,w)$ on the list, insert the path, recurse, and undo
the insertion. Consider the sum
\[
 \sum_{x\in V(C)\setminus U}\max\{4-d_F(x),0\}.
\]
It decreases at every insertion, so the depth is at most $2c$.
If a completion exists, the argument with $B-x$ shows that at
least one child can still be completed, whichever deficient terminal
is chosen. Reaching zero deficit would leave the case unresolved. An
empty list rules out the branch. If $x$ has degree two and the whole
list consists of a single pair of length at most two, the branch also
fails. The two missing edges at $x$ would give two different paths of
that same length to the same vertex. This contradicts simplicity at
length one and the girth at length two.

The search uses the following symmetries. Terminal sets $U$ are
considered up to rotation and reflection. When $U$ is empty, choose
as the first added path one minimising the ordered pair of length and
shorter circular distance between its ends, lexicographically, over all
paths in $B$ with distinct terminal ends, no internal terminals and no
edge of $C$. Such a path exists by the preceding argument. Relabelling
allows its ends to be $0$ and its shorter circular distance. We exclude
any subsequent addition between two terminals having a smaller ordered
pair. The restriction is valid since any subsequent ear with both ends
on $C$ was already among the original candidates in $B$. No such
restriction is applied to paths ending off $C$. Fix this labelling
and the embedding of the first ear in a putative completion $B$.
At every later step the path supplied by $B-x$ is still admissible
under this restriction, since if it ends on $C$ it is itself a
candidate for the original minimum.

For reproducibility, \texttt{EarCertificate.py} computes both old path
length extrema by depth-first search with a mask of unused vertices.
For a proposed starting vertex $x$, the search starts with the
trivial path at $x$. At each step it records the length at the last
vertex, then branches over all its unused neighbours. Thus every
simple path from $x$ is counted, including those that pass through
other terminals. To choose the branching terminal, compare list
sizes in label order, keeping the first minimum and allowing the
scan to stop at a singleton. A list can be abandoned once it ties
the current minimum, since a tie never replaces the incumbent.
Thus the list used for branching or for the single-pair test is
always complete. In the initial graph with $U$ empty all lists are
equivalent by rotation. The table gives the number of sets tried up
to symmetry, the total number of recursive calls including initial
calls, and the largest order attained. The program stops with an
error before any insertion requiring more than $64$ vertices.
No overflow of this limit occurred and no branch reached zero deficit.
\[
\begin{array}{c|rrrrrrr}
 c&5&6&7&8&9&10&11\\\hline
 \text{sets}&6&8&9&11&6&7&7\\
 \text{calls}&6&15&23&87&147&535&1540\\
 \text{order}&5&10&10&15&16&21&22
\end{array}
\]
\[
\begin{array}{c|rrrrrrr}
 c&12&13&14&15&16&17&18\\\hline
 \text{sets}&2&2&2&2&1&1&1\\
 \text{calls}&1346&4605&17919&77940&69598&303848&1796420\\
 \text{order}&24&27&28&34&37&39&49
\end{array}
\]
The lower bound on $|U|$ together with the component count proves the
lemma.
\end{proof}

\subsection{Counting the cycles}\label{sec:sum}
For $u>0$ put
\[
 L(u)=\min\{i\ge19:z_i\ge u\},\qquad f(u)=1/L(u),\qquad
 I(y)=\int_0^y f(u)\,du .
\]
\begin{proof}[Proof of Theorem~\ref{main}]
We may assume that $G$ has an edge. For a spanning subgraph $H$ of
$G$, put $\Phi(H)=nI(e(H)/n)+\frac7{38}\rho(H)$, where $n=|G|$.
We claim that deleting the edges of a longest cycle from an even
spanning subgraph decreases $\Phi$ by at least one.

Indeed, suppose that the current graph has $ny$ edges and circumference
$c$. Delete the edges of a longest cycle, let $j$ be the increase in
the number of components and put $y'=y-c/n$. By
Proposition~\ref{density}, $y\le z_c$, so $L(u)\le\max\{19,c\}$ for
$y'<u\le y$. By Lemma~\ref{r5:ears} the decrease in $\Phi$ is
\[
      n(I(y)-I(y'))+\frac7{38}j
      \ \ge\ \frac{c}{\max\{19,c\}}+\frac7{38}j\ \ge\ 1 .
\]
Repeat until no edges remain. The final graph has $n$ isolated
vertices and hence potential zero. Thus
\begin{equation}\label{int}
     \cd(G)\le \frac7{38}\rho(G)+n I(e(G)/n).
\end{equation}
For $C\le399$ the finite part of the bound per vertex is
\[
       P_C=\frac7{38}+\sum_{i=5}^{C}\frac{z_i-z_{i-1}}{\max(19,i)} .
\]
The following entries are rounded for display only.
\[
\begin{array}{c|rrrrrrr}
 C&19&30&60&100&200&300&399\\ \hline
 z_C&2.83&3.59&4.99&6.32&8.80&10.70&12.24\\
 P_C&.333158&.364968&.396646&.413431&.430826&.438542&.442987
\end{array}
\]
On $(12.24,12.6]$ the function $f$ equals $1/400$. For $u>12.6$ we have $L(u)=\lceil(u/0.63)^2\rceil$. Hence
\begin{equation}\label{five:terminal}
  \frac7{38}+I(\infty)
  \le P_{399}+\frac{12.6-12.24}{400}+\frac{0.63^2}{12.6}
  <0.475388<0.4754 .
\end{equation}
Here we used $f(u)\le0.63^2/u^2$ for $u>12.6$. The strict
inequality follows by evaluating $P_{399}$ with rational arithmetic.

To replace the factor $n$ in the second term of~\eqref{int} by
$n-1$, take $m$ disjoint copies of $G$ and identify the $m$ copies
of a fixed vertex. The resulting graph has order $1+m(n-1)$,
rank $m\rho(G)$ and $me(G)$ edges. Every cycle lies in a single
copy. Thus the new graph has girth at least five and cycle number
$m\cd(G)$.
Apply~\eqref{int}, divide by $m$ and let $m$ tend to infinity.
Since $I$ is continuous, we obtain
\begin{equation}\label{glue}
    \cd(G)\le \frac7{38}\rho(G)+(n-1)I(e(G)/(n-1)).
\end{equation}
Applying this to each nontrivial component and using \eqref{five:terminal} gives the asserted bound.
\end{proof}

\section{The upper bound for large girth}\label{sec:weights}

We proved the lower bounds in Theorem~\ref{thm:sharp} in the
introduction. In the chain of $g$-cycles, deleting one cycle increases
the number of components by $g-1$. In the construction with $2r$
paths, each of the first $r-1$ deletions increases it by $g-2$ and
the last by $g-1$. We shall obtain the same lower bounds on the
average increase for an arbitrary even graph of sufficiently large
girth. In Sections~\ref{sec:weights}--\ref{sec:centres} logarithms
are natural unless otherwise indicated.

\subsection{Deleting several cycles at once}

Deleting a cycle isolates every vertex of degree two on it. In a
$4$-regular graph no single cycle isolates a vertex, but deleting two
edge-disjoint cycles isolates every vertex they have in common. More
generally, to isolate a vertex of degree $2r$ it suffices to find $r$
edge-disjoint cycles through it. We need to do this at many vertices
with the same family of cycles.

Write
\[
                 q=2\lfloor(g-1)/2\rfloor,\qquad k=q/2 .
\]
Thus $q$ is $g-1$ for odd $g$ and $g-2$ for even $g$. In all deletions of edges we keep the full vertex set.

\begin{lemma}\label{lem:batch}
For all sufficiently large $g$, every connected even graph $R$ with at least one edge and girth at least
$g$ contains $s\ge1$ edge-disjoint cycles whose deletion increases the number of components by at least
$qs$. If $g$ is even and the deletion leaves no edges, the increase is at least $qs+1$.
\end{lemma}

\begin{proof}[Deduction of the upper bounds in Theorem~\ref{thm:sharp}]
Apply Lemma~\ref{lem:batch} repeatedly, each time in a component containing an edge. The remaining graph
is even and its girth cannot decrease. At the end every vertex is isolated, so the successive increases
sum to $|V(G)|-b(G)$. For even $g$ the last step in each original component containing an edge
contributes at least one extra unit. Thus if we have used $r$ cycles in total, then
\[
 qr\le |V(G)|-b(G) \quad\text{for odd }g,\qquad
 qr+u(G)\le |V(G)|-b(G) \quad\text{for even }g .
\]
Dividing by $q$ and rounding down gives the two bounds.
\end{proof}

The rest of this section and the next two sections are devoted to
Lemma~\ref{lem:batch}. In a counterexample, no cycle can contain
$q$ vertices of degree two. We suppress these vertices and use the
resulting restriction on cycle lengths to find a large clique minor.
In Section~\ref{sec:locate} we use this minor to find a large subgraph
whose edges have not been subdivided. In Section~\ref{sec:centres}
we find cycles in the original graph which together use all the
edges incident with many vertices of this subgraph.

\subsection{The weights forced by a counterexample}

Suppose that Lemma~\ref{lem:batch} fails along a sequence with $g\to\infty$, and choose a counterexample
$R$ for each $g$ in the sequence. All asymptotic statements through Section~\ref{sec:centres} refer to
this sequence or a subsequence of it. If $R$ were a cycle, deleting it would increase the number of
components by at least $g-1$, as required. Hence deleting any one cycle leaves an edge. In particular,
every cycle contains at most $q-1$ vertices of degree two. Indeed, deleting a cycle through $q$
such vertices would create at least $q$ isolated vertices in addition to a component containing an edge.

Replace each maximal chain of degree-two vertices by an edge between its ends, which may coincide. The
resulting connected even multigraph $D$ has minimum degree at least four. Give an edge $e$ of $D$ weight
$w(e)$ equal to the number of vertices suppressed on its chain. The length of this chain in $R$ is
$1+w(e)$. Every cycle $C$ of $D$, including a loop or a pair of parallel edges, expands to a simple cycle
of $R$. Hence
\begin{equation}\label{eq:weight}
       g-|E(C)|\le w(C):=\sum_{e\in E(C)}w(e)\le q-1\le g-2 .
\end{equation}
This rules out loops, and for even $g$ it also rules out parallel edges. For odd $g$ two parallel edges
have lengths summing to $g$. Three such edges would all have length $g/2$, which is impossible.

For each parallel pair keep the longer edge. If the resulting simple graph had a bridge, its cut in $D$
would have size two, since every cut of $D$ is even. The two parallel edges in the cut expand to a cycle.
Removing it isolates $g-2$ vertices and separates the two ends, each of which retains positive degree.
The increase is at least $g-1=q$, a contradiction. Moreover, each edge retained from a pair has weight
greater than $(g-2)/2$. By \eqref{eq:weight} no block contains two of these edges, since any two edges of
a block lie on a common cycle.

Choose an end block $J$ of the simple graph, taking the whole graph if it has only one block. In a
subgraph of $J$ we call a vertex \emph{full} if it retains every edge incident with it in $D$. In $J$ at
most three vertices can fail to be full, namely the possible cut vertex and the two ends of an edge
retained from a pair. Every vertex other than the possible cut vertex has degree at least three in $J$.

\subsection{Why a small clique model is impossible}

A $K_t$-model consists of $t$ pairwise disjoint connected vertex sets, called branch sets, with an edge
between each pair. Its order is the number of vertices in their union. We claim that every $K_4$-model in
$J$ has order at least $(g+2)/2$.

Choose one edge between each pair of branch sets. In a spanning tree of each branch set take the median
of the three attachment points, allowing repetitions. The three paths to the median meet only there.
Together with the six chosen edges they give a subdivision of $K_4$. Say it has $m$ vertices, and hence
$m+2$ edges. The four triangles of $K_4$ lift to four cycles covering every edge of the subdivision
twice. The three quadrilaterals lift to three cycles with the same property. Comparing the two total
weights by \eqref{eq:weight} gives
\[
                     4g-2(m+2)\le 3(g-2).
\]
This proves the claim, since the subdivision lies in the model.

We record two elementary consequences of excluding a $K_4$-minor. First, in a $2$-connected simple graph
with no such minor there is a vertex of degree two outside the ends of any specified edge $st$. We prove
this by induction, starting with a triangle. A $3$-connected graph has a $K_4$-minor, as one sees by
taking a cycle avoiding a given vertex and using the fan lemma to join the vertex to three distinct
points of that cycle. Thus in the induction step there is a separating pair $x,y$. Since $st$ is an edge,
some component of the graph minus $x,y$ contains neither $s$ nor $t$. Take the graph induced by this
component and $x,y$, adding $xy$ if necessary. It is a minor, since every other component supplies an
$x$--$y$ path. It is also $2$-connected. After deletion of any vertex, excursions through other
components can be replaced by the edge $xy$ or omitted if they return to the same vertex. Apply induction
with the edge $xy$. The resulting degree-two vertex retains its degree in the original graph.

Second, a simple graph with no $K_4$-minor has at most $2m-3$ edges on $m\ge2$ vertices. Indeed, it
always has a vertex of degree at most two, by applying the first fact to an end block with an edge at the
cut vertex, or by taking a leaf or an isolated vertex. Now delete such vertices down to order two. If
equality holds and $m\ge4$, the minimum degree is at least two and no two degree-two vertices are
adjacent. Deleting a vertex of degree at most one or an adjacent pair of degree-two vertices would
violate the bound on the remaining graph.

In particular $J$ has a $K_4$-minor, by the first fact applied with an edge at the possible cut vertex.
Thus $|J|\ge(g+2)/2$. We next show that even a subgraph retaining almost all incidences at its vertices
must be much larger.

\subsection{Large clique minors}

\begin{lemma}\label{lem:localminor}
Suppose $L\subseteq J$ has $N\to\infty$ vertices, all but $o(N)$ of them full. For every fixed $a>0$ and
all sufficiently large $g$, the graph $L$ contains a $K_{\lceil g^a\rceil}$-model. In particular $N$
exceeds every fixed power of $g$.
\end{lemma}
\begin{proof}
Fix $a$ and suppose along a subsequence that $L$ has no $K_t$-minor, where $t=\lceil g^a\rceil$. We shall
first bound the average degree by $4+o(1)$. Since almost all vertices have degree at least four, the key
case is equality to first order.

\paragraph{The upper bound on the average degree.}
We claim that
\begin{equation}\label{eq:twoN}
                          e(L)\le (2+o(1))N.
\end{equation}
By the separator theorem of Alon, Seymour and Thomas \cite[(1.2)]{AST}, each subgraph of order $m$ has a
separator of size at most $t^{3/2}\sqrt m$ splitting the remaining vertices into two sets of size at most
$2m/3$ with no edge between them. Include the separator on both sides and repeat the procedure until all
pieces have order at most $M_0=(gt)^{10}$.

When $m>M_0$, each child has order at most $3m/4$ and their orders sum to at most $m(1+t^{3/2}/\sqrt m)$.
The ratio of total final order to initial order is bounded by the largest product of these factors along
a root-to-leaf chain. This follows by bounding the ratio at each child by the larger of the two ratios
before adding the child orders. Reading the chain backwards, the logarithm of the product is at most
\[
                \frac{t^{3/2}}{\sqrt{M_0}}\sum_{j\ge0}(3/4)^{j/2}=o(1).
\]
For each fixed $\xi>0$, average degree at least $4+\xi$ forces a $K_4$-model of order $O_\xi(\log m)$ by
Fiorini, Joret, Theis and Wood \cite[Theorem~3.3]{FJTW}. Since $\log M_0=o(g)$, the lower bound $(g+2)/2$
on the order of such a model implies that every final piece has average degree less than $4+\xi$. The
pieces cover all edges, proving \eqref{eq:twoN}.

We will also use \eqref{eq:twoN}, with the new order in place of $N$, after taking a subgraph,
contracting a matching and simplifying. The same proof applies. A $K_t$-minor is still excluded and every
$K_4$-model lifts to one of at most twice its order.
In fact the separator loss factor is at most
$\exp(O(t^{3/2}/\sqrt{M_0}))$ independently of the initial order.
For each fixed $\xi$, even twice the small-model bound on a final
piece is $O_\xi(\log M_0)=o(g)$. Thus taking these minors does not
require an upper bound on $N$.

\paragraph{Most vertices have degree four and most edges lie in triangles.}
Full vertices have even degree at least four. Summing degrees in \eqref{eq:twoN}, the total degree of the
vertices that are not full, plus the sum of the excesses over four at full vertices, is $o(N)$.
Consequently the vertices other than full degree-four vertices have total degree $o(N)$. The graph
induced by the full degree-four vertices therefore has $2N+o(N)$ edges.

All but $o(N)$ of these edges belong to triangles in the induced graph. Otherwise we could select an
induced matching of $s=\Omega(N)$ edges outside triangles, since after each choice we need discard only
edges meeting the closed neighbourhoods of its ends. Contract the matching in this induced graph. No parallel pair arises,
since an edge contracted has no common neighbour of its ends and there are no edges between different
matched pairs. The resulting graph has $2N-s+o(N)$ edges on $N-s+o(N)$ vertices, contradicting
\eqref{eq:twoN}.

It follows that for each fixed radius, all but $o(N)$ vertices have a ball of that radius in $L$ in which
every vertex is full of degree four and every incident edge lies in a triangle of $L$. Indeed, mark the
neighbours of the vertices outside the induced graph and the ends of its edges lying in no triangle. This
marks $o(N)$ vertices. The set within any fixed distance of them in the induced graph still has size
$o(N)$, by the degree bound four.

\paragraph{Edges in two triangles.}
Call an edge \emph{shared} if it lies in at least two triangles of $L$. The sum of the weights of two
triangles sharing $e$ is $2w(e)$ plus the weight of their outside quadrilateral. Hence
\[
                     2w(e)\ge 2(g-3)-(g-2)=g-4 .
\]
By \eqref{eq:weight} no cycle of $D$ can contain three shared edges. In particular the shared edges form a forest.

Suppose $xy$ lies in exactly two triangles and the preceding ball property holds within distance ten of
$x$. Write $c,d$ for the common neighbours and $x',y'$ for the fourth neighbours of $x,y$, respectively.
Since $xx'$ lies in a triangle and $x'$ misses $y$, it is adjacent to at least one of $c,d$. The same
holds for $y'$. If both are adjacent to $c$, all three edges of $xyc$ are shared, and the analogous
statement holds for $d$. After renaming, $x'$ is adjacent just to $c$ among $c,d$, and $y'$ just to $d$.
The edge $cd$ is absent since a $K_4$ is excluded. The only shared edges at $x$ and $y$ besides $xy$ are
therefore $xc$ and $yd$, and each of these belongs to exactly two triangles.

Start with $v_0=x$, $v_1=y$, and at each new end take its unique other shared edge. This gives
a path $v_0\ldots v_7$ with every two successive edges in a triangle. Indeed the preceding argument for
a given edge needs only that its two ends have degree four and every edge at either end lies in a
triangle, in addition to the restrictions on shared edges and $K_4$ already proved. At each of
the six steps both ends are within distance ten of $x$, and the new edge again belongs to exactly
two triangles. The forest property prevents repetition. For $2\le i\le5$, the four neighbours of $v_i$ in $D$ are exactly
$v_{i-2},v_{i-1},v_{i+1},v_{i+2}$, by fullness. Temporarily delete $v_2,\ldots,v_5$. Exactly three edges
went from the deleted set to $\{v_0,v_1\}$ and three to $\{v_6,v_7\}$, with no other exits. Since each
pair is adjacent, the two pairs lie in the same remaining component. Otherwise the component of the first
pair would give an odd cut in $D$. A remaining $v_1$--$v_6$ path now closes a cycle with five shared
edges, a contradiction.

\paragraph{Counting the remaining triangles.}
Take the following collection of subgraphs of $L$. Include a member
only if all its vertices are full and have degree four. Count the
triangles through each edge in $L$ itself, before restricting the
vertex set.
\begin{itemize}
\item Take every triangle having no shared edge. Call its three vertices terminals.
\item For each edge $pq$ in three triangles take $pq$, the three common neighbours of $p,q$, and the six edges joining them to $p,q$. Call the common neighbours terminals.
\end{itemize}
In the second case the terminals are independent, since a $K_4$ is excluded. Each of the six side edges
belongs to a unique triangle, since $p,q$ are saturated. Hence distinct members are edge-disjoint and can
meet only at terminals. A terminal occurs in at most two members.

Their intersection graph is a forest. To see this, first observe that between two terminals $x,y$ of a
member of the second kind we can find a path of weight at least $g-3$. Indeed, the weights of $xpqy$ and
$xqpy$ sum to the weights of the triangles $xpq$ and $ypq$. Two members cannot share two terminals. Two
triangles would share an edge, a triangle and a member of the second kind would give a $K_4$, and two
members of the second kind would give a cycle of weight at least $2(g-3)$ by the path observation.

On a shortest cycle in the intersection graph the two contacts in each member are distinct, since no
vertex occurs three times. Join these contacts by the heavier arc in a triangle, of weight at least
$(g-3)/2$, or by the path just found in a member of the second kind. These paths form a simple cycle,
since consecutive members have just one vertex in common and the intersection cycle has no chord. Its
weight is at least $3(g-3)/2>g-2$, again impossible.

Finally consider a vertex having the ball property within distance twenty. Every incident edge lies in a
triangle, and any shared edge of such a triangle belongs to exactly three triangles by the preceding
paragraph on shared edges. Hence the vertex is covered by the collection. Indeed every
triangle containing the vertex and every common neighbour of a shared
edge of that triangle lie within distance two. Hence all the vertices
needed to include the corresponding member are full of degree four. If it occurs as a terminal, its
two remaining edges place it in a second member, again as a terminal. Thus the number $a'$ of members is
$\Omega(N)$ and all but $o(N)$ of their $3a'$ terminal occurrences are paired. The intersection graph has
$(3a'-o(N))/2$ edges, too many for a forest. This proves the lemma.
\end{proof}

\section{Locating the edges of positive weight}\label{sec:locate}

Suppressing vertices of degree two may create short cycles in $D$.
We shall find a large subgraph $Q$ whose edges all have weight zero.
By~\eqref{eq:weight} its girth will be at least $g$. To see how the
clique minor helps, suppose we could link $g$ independent edges of
positive weight in cyclic order. The resulting cycle would have weight
at least $g$, contrary to~\eqref{eq:weight}. We use this restriction
to locate the edges of positive weight and to control the edges
leaving $Q$.

\subsection{A matching whose ends can be linked}

A separation of a graph is a pair $(P,T)$ of sets covering its vertices with no edge between the open
sides $P\setminus T$ and $T\setminus P$. Its order is $|P\cap T|$. The inner boundary $\partial^v P$
consists of the vertices in $P$ with a neighbour outside $P$. We indicate the ambient graph by a
subscript.

We use the linkage theorem of Robertson and Seymour
\cite[(5.4)]{RS}, in the form of Grohe, Kawarabayashi, Marx and
Wollan \cite[Lemma~4.1, conference version]{GKMW}. We use $t$ throughout for the number
of branch sets. Fix a $K_t$-model and a vertex set $Z$, where
$t>3|Z|/2$. Suppose that no separation $(P,T)$ of order less than $|Z|$ has $Z\subseteq P$ and some
branch set disjoint from $P$. Then every partition of $Z$ into nonempty classes can be realised by
pairwise vertex-disjoint connected subgraphs, each meeting $Z$ in precisely its assigned class. In
particular, any prescribed pairs of distinct terminals can be joined by vertex-disjoint paths when the
pairs are disjoint, with unused terminals treated as singletons.
The formulation with vertex sets is equivalent here to the one with
edge-disjoint subgraphs. Given the sets, put each edge in a side
containing both ends, choosing either side for edges of the separator,
and retain all vertices prescribed for each side. Conversely the
vertex sets of the two subgraphs satisfy the separation condition.

Put $M=g^8$ and choose an induced subgraph $U$ of $J$ of least order subject to
\[
                |U|\ge M,\qquad |\partial^v_J V(U)|\le g^4.
\]
The graph $J$ itself qualifies by Lemma~\ref{lem:localminor}. In $U$ at most $g^4+3\le g^5$ vertices fail
to be full. Applying the same lemma to $U$, its order exceeds every fixed power of $g$ and it contains a
$K_{10M}$-model, which we fix.

No separation of $U$ of order at most $4g$ has both closed sides of size at least $M$. Otherwise take the
open side containing fewer vertices of $\partial^v_J V(U)$ and add the separator. This gives a proper
subset of $V(U)$ of size at least $M$ whose boundary in $J$ has size at most $g^4/2+4g\le g^4$,
contradicting minimality.

For $P\subseteq V(U)$ write $s(P)=|\partial^v_U P|$. Call $P$ \emph{small} if some branch set is disjoint
from $P$. Every branch set meeting a small set $P$ also meets its boundary, by connectedness and
adjacency to a disjoint branch set. Thus $P$ meets at most $s(P)$ branch sets. We use two consequences.
\begin{itemize}
\item If $P$ is small and $s(P)\le4g$, then $|P|<M$. Indeed the other closed side $(V(U)\setminus P)\cup\partial^v_U P$ contains at least $10M-4g$ intact branch sets.
\item The union of two small sets is small if the sum of their boundary sizes is less than $10M$.
\end{itemize}
We also have
\begin{equation}\label{eq:submod}
 s(P\cup P')+s(P\cap P')\le s(P)+s(P').
\end{equation}
Indeed $s(P)$ is $|P|$ minus the number of vertices whose closed neighbourhood is contained in $P$. For
each vertex the indicator of this containment is supermodular.

Call $Z$ \emph{free} if $s(P)\ge|Z|$ for every small set $P$ containing $Z$. In a separation $(P,T)$ we
have $\partial^v_U P\subseteq P\cap T$, so the linkage theorem applies to free sets of size at most $2g$.
Choose a matching of at most $g$ positive-weight edges in $U$ with free set of ends $Z$, maximising the
number of edges. If it has $g$ edges $x_i y_i$, link $y_i$ to $x_{i+1}$ with indices taken cyclically.
The linking paths avoid the other terminals and therefore the matching edges. Together with the matching
they form a cycle of weight at least $g$, contrary to \eqref{eq:weight}. Thus $r=|Z|\le2g-2$.

\subsection{Sets separated by just one additional vertex}

The failure to extend the matching localises each remaining positive-weight edge. Choose an
inclusion-maximal small set $A$ containing $Z$ with $s(A)=r$. This is possible since $Z$ itself meets at most $r$ of the $10M$ disjoint branch sets
and $r\le s(Z)\le |Z|$. Put $F=\partial^v_U A$.

For a positive-weight edge $uv$ in $U-A$, the set $Z\cup\{u,v\}$ cannot be free. Thus some small set $P$
contains it and has $s(P)\le r+1$. The set $A\cup P$ is small and $s(A\cap P)\ge r$, since $Z$ is free.
By \eqref{eq:submod},
\[
                      s(A\cup P)\le r+1 .
\]
Consider the inclusion-maximal small sets $B$ strictly containing $A$ with $s(B)\le r+1$. Each has
boundary size exactly $r+1$ by maximality of $A$. Every positive-weight edge of $U-A$ lies in some
$B\setminus A$. These differences are pairwise disjoint. Indeed, if $B$ and $B'$ meet outside $A$, then
$s(B\cap B')\ge r+1$ by freeness and maximality of $A$. The union is small and \eqref{eq:submod} gives
$s(B\cup B')\le r+1$, contradicting maximality for distinct $B,B'$.

If a vertex of $F$ disappears from the boundary of $B$, all its neighbours outside $A$ lie in $B\setminus
A$. This can happen for at most one $B$ per vertex of $F$. Set aside every $B$ where this occurs or where
$B\setminus A$ contains a vertex that is not full in $U$. There are at most $r+g^5$ such $B$. Each
remaining $B$ satisfies
\[
            \partial^v_U B=F\cup\{v_B\}, \qquad v_B\in B\setminus A.
\]
Thus every vertex of $B\setminus(A\cup\{v_B\})$ retains all its incident edges of $D$ in the graph induced by $(B\setminus A)\cup F$.

\subsection{Bounding the number of sets that contain a positive-weight edge}

We claim that fewer than $g^6$ of the remaining differences $B\setminus A$ contain an edge of positive
weight. Otherwise, along a subsequence, choose $g^6$ such differences. Let $L$ be the graph they induce
together with $F$. Its order $N$ is at most $g^6M+2g$, since each $B$ has fewer than $M$ vertices. Except
for the $v_B$ and vertices of $F$, all vertices are full in $L$. If $N/g^6$ were unbounded, we could pass
to a subsequence with $N/g^6\to\infty$ and apply Lemma~\ref{lem:localminor}, contradicting the polynomial
upper bound on $N$. There is therefore a constant $C$ such that $N\le Cg^6/2$ along
the sequence. At least half the chosen differences have order at most $C$.

In each of these bounded differences choose a component $W$ after deleting $v_B$. There is a vertex left
since the difference contains an edge. Every neighbour of $W$ outside $W$ lies in $F\cup\{v_B\}$. Write
$T_W$ for the set of its neighbours in $F$. For each pair in $F$, count once and for all how many of
the sets $T_W$ contain it. Discard simultaneously all $W$ for
which $T_W$ contains a pair with count at most three. We discard at most $3\binom{|F|}{2}$ components, so some remain.

For each remaining $W$ we have $|T_W|\le2$. Otherwise choose three of its neighbours in $F$. Each pair
can be joined by a path through one of at least three other components of the original collection. Choose
these components successively so that they are distinct. The paths form a cycle through the three
neighbours, disjoint from $W$. Since $W$ is connected and adjacent to all three, we obtain a $K_4$-model
on at most $4C+3$ vertices, which is impossible.

Fix such a $W$ and form the graph on $W$ and its external neighbours with just the edges incident with
$W$. If $|T_W|=2$, add the edge joining these two vertices. The resulting graph has no $K_4$-minor.
Indeed a model using the added edge lifts through another bounded component joining the same pair, and in
either case the order of the lifted model is bounded.

Let $m$ be the order of this graph and let $a$ count the external vertices. We have $m\ge5$ and $a\le3$,
since all vertices of $W$ have degree at least four. By Section~\ref{sec:weights} the degree sum is at
most $4m-6$. If $a\le2$, it is at least $4(m-a)+a\ge4m-6$. Equality forces two vertices of degree one,
which is impossible at equality in the edge bound. If $a=3$, two external vertices are adjacent and each
has a neighbour in $W$. The degree sum is at least $4(m-3)+1+2+2=4m-7$. By parity it is $4m-6$, and
equality in the edge bound forces minimum degree two. Thus the three external vertices all have degree
two and two are adjacent, again impossible. This proves the claim.

\subsection{What remains after the deletions}

Select the sets $B$ previously set aside and all remaining $B$ for which $B\setminus A$ contains a
positive-weight edge. From each selected difference retain only
\[
                  P_B=\partial^v_U B\setminus A .
\]
If $t_B$ vertices of $F$ disappeared from the boundary of $B$, then $|P_B|=1+t_B$ and $\sum_B t_B\le r$.
Delete $A$ and the discarded vertices of all selected differences. The number of deleted vertices is less
than $M(1+r+g^5+g^6)<g^{16}$. Mark the retained sets $P_B$ and all remaining vertices that were not full
in $U$ as exceptional. Their total number is at most $r+g^5+g^6+r+g^5<g^8$.

Every surviving positive-weight edge has both ends in a single $P_B$. Delete these edges to obtain $Q$.
By \eqref{eq:weight} the girth of $Q$ is at least $g$. Every nonexceptional vertex retains each incident
edge of $D$ either in $Q$ or as an edge to $F$. Indeed, $A\setminus F$ has no neighbour outside $A$, and
the deleted interior of a selected difference has no neighbour outside that difference except in $F$. We
call the edges from $Q$ to $F$ in $U$ \emph{attachments}, with their original lengths $1+w(e)$. In
particular $F$ itself is disjoint from $Q$.

\subsection{Controlling the attachments}

We want many vertices with at most one attachment and, if there is one, of length at least $k$. A short
path in $Q$ between the neighbours of two different vertices of $F$ gives information on both attachment
lengths.

For distinct $i,j\in F$, consider paths in $Q$ of length at most two from a neighbour of $i$ to a
neighbour of $j$, allowing a path of length zero at a common neighbour. Join $i$ to $j$ in an auxiliary
graph on $F$ if there are ten vertex-disjoint such paths. For each unjoined pair put all vertices of a
maximal disjoint family of such paths into a set $Z_0$. Thus $|Z_0|\le27\binom{|F|}{2}$. Any pair
admitting such a path in $Q-Z_0$ is joined.

For each joined pair fix ten disjoint paths. Give each path the sum of the weights of its two
attachments. Any two paths together with their attachments form a cycle of at most eight edges in $D$.
Their assigned weights therefore sum to a number in $[g-8,g-2]$, by \eqref{eq:weight}. At least nine of
the ten paths have assigned weight at least $(g-8)/2$. A triangle in the auxiliary graph would allow us
to choose one of these heavy paths per edge, avoiding the at most six vertices used by the earlier paths
in $Q$. This gives a cycle of weight at least $3(g-8)/2>g-2$. Hence the auxiliary graph is triangle-free.

Each vertex outside $Z_0$ consequently has at most two attachments, since their ends in $F$ form a
clique. If it has two of lengths at least $k$, its path of length zero has assigned weight at least
$2k-2$. A disjoint path of weight at least $(g-8)/2$ then contradicts \eqref{eq:weight}. Thus every such
vertex with two attachments has a short attachment of length less than $k$.

Enlarge the exceptional set by $Z_0$ and denote it by $E$. Among vertices outside $E$, call a vertex
\emph{good} if it has no attachment or just one of length at least $k$, and \emph{bad} otherwise. Colour
each bad vertex by the end in $F$ of a short attachment. Two vertices of the same colour have distance at
least three in $Q$, since otherwise $R$ would contain a cycle of length at most $2(k-1)+2<g$. A path of
length two on bad vertices would therefore give three different
colours. The whole path lies in $Q-Z_0$, so the path itself witnesses
adjacency of the first and last colours in the auxiliary graph, and
each edge of the path witnesses adjacency of its own two colours. This is impossible.

We summarise the properties needed below. The order of $Q$ exceeds every fixed power of $g$, its girth is at least $g$, and
\[
                         |E|\le g^{20},\qquad |F|\le 2g .
\]
Every good vertex $v$ has even degree $d_v\ge4$ in $D$ and retains all its edges in $Q$ except possibly
one attachment of length at least $k$. Every bad vertex has degree at least two in $Q$, and the bad
vertices induce a graph of maximum degree at most one. Every edge in $Q$ has weight zero.

\section{Isolating many vertices simultaneously}\label{sec:centres}

We shall choose good vertices of $Q$, called \emph{centres}, and
construct cycles which together use every edge of $D$ incident with
each chosen centre. To prescribe the order of the centres on these
cycles we need disjoint paths joining prescribed pairs of their
neighbours in $Q$ after deleting the centres. The number of terminals
depends on the degrees of the centres. We therefore choose the degree
bound together with the subgraph in which to find the paths. We then
reserve a tree at each terminal to rule out a small separator between
the terminals and the clique minor.

\subsection{Choosing the region and the degree bound}

All original degrees $d_v$ in this section are degrees in $D$. Fix $R_0=1000$, let $d_0$ be the least
even integer at least $g$, and put $p(a)=(ga)^{200}$. For $U\subseteq V(Q)$ let $d(U)$ be the least even
integer $a\ge d_0$ for which $U$ contains $p(a)$ good vertices of original degree at most $a$ at pairwise
distances greater than $R_0$ in $Q$. Set $d(U)=\infty$ if no such integer exists. All these distances are
measured in the fixed graph $Q$, with distance $+\infty$ between components. In particular $d(A)\ge d(U)$ whenever $A\subseteq U$.

Choose $U$ of least order subject to
\begin{equation}\label{eq:region}
 N=|U|\ge g^{70},\qquad
 |\partial^v_Q U|\le\min\{N^{1/8},(g d(U))^4\}.
\end{equation}
When $d(U)=\infty$ only the bound $N^{1/8}$ on the boundary
is imposed. The whole graph qualifies. Put $B=Q[U]$, let $D_0=(E\cap U)\cup\partial^v_Q U$, and let $Y$ consist of
the good vertices in $U\setminus D_0$. All vertices of $B$ outside $D_0$ retain their $Q$-neighbours. Our
first task is to prove that $d(U)$ is finite and small relative to $N$.

\paragraph{Contractions in a graph of large girth.}
In a graph of girth at least $h$, partition the vertices into sets with spanning trees of radius at most
$r$, where $4r+2<h$. Each set induces its tree, and at most one edge joins any two sets. Indeed, a
further edge in either case would give a cycle of length at most $4r+2$. Contracting the sets therefore
gives a simple graph. Its girth is at least $h/(2r+1)$, since a cycle lifts through the trees with at
most $2r$ additional edges per vertex. The number of edges minus the number of vertices is unchanged.

Every component of $B-(Y\cup D_0)$ consists of one or two bad vertices. It sends at least two edges to
distinct vertices of $Y\cup D_0$, since the bad vertices have degree at least two in $B$ and there are no
triangles. Assign each component to one of those neighbours and contract the resulting sets, using the
observation with radius two. Write $B_0$ for the quotient and $m=|Y|+|D_0|$ for its order. Each vertex of
$Y$ has degree at least three in $B_0$, since absorbing a component replaces one incident edge by at
least one other. Each absorbed component contributes a distinct edge of $B_0$. To see this, take an edge from
it to a neighbour other than the one to which it was assigned. The chosen edges are distinct before
contraction and remain distinct by the girth bound. Thus $N\le m+2e(B_0)$.

By the irregular Moore bound \cite{AHL}, a graph of girth at least $h$ and average degree $a\ge2$ has
order at least $(a-1)^{\lfloor(h-1)/2\rfloor}$. At $h=g/5$ this gives $e(B_0)\le2m^{1+20/g}$ for large
$g$, since $\lfloor(h-1)/2\rfloor\ge g/20$. In using the Moore bound, vertices of degree zero or one may first be pruned, since their
removal cannot lower an average degree of at least two. The upper bound on $e(B_0)$ also holds
for average degree less than two.
Therefore $N\le5m^{1+20/g}$ and $m\ge N^{0.95}$ for large $g$. It follows that $|D_0|\le
g^{20}+N^{1/8}=o(m)$. The average degree of $B_0$ is thus at least $3-o(1)$. Applying the Moore bound
once more gives
\begin{equation}\label{eq:surplus}
           N\ge\exp(\Omega(g)),\qquad e(B)-N=e(B_0)-m\ge m/3 .
\end{equation}

\paragraph{What happens below the degree threshold.}
Suppose $d_0\le a<d(U)$ is even and $p(a)\le N^{1/4}$. Choose an inclusion-maximal subset of $Y$ of
original degree at most $a$ with mutual distances greater than $R_0$ in $Q$. It has fewer than $p(a)$
vertices. Together with $D_0$ it gives a set $P_0$ of size at most $2N^{1/4}$. Every vertex of $Y$ of
original degree at most $a$ has distance at most $R_0$ from $P_0$ in $B$. Indeed, a short path in $Q$
leaving $U$ first meets its boundary.

Assign all vertices within distance $R_0$ of $P_0$ in $B$ to a nearest vertex of $P_0$, breaking ties by
a fixed ordering. Each class contains a shortest path from each of its members to the chosen vertex. Give
every remaining good vertex a singleton class. Each remaining component of bad vertices has order at most
two and sends at least two edges to vertices already assigned. Attach it to any adjacent class. These
classes have radius at most $R_0+2$.

The resulting quotient $B_a$ has girth at least $g/(2R_0+5)$. Each good vertex outside the
radius-$R_0$ neighbourhood of $P_0$ gives a vertex of degree at least $a$ in $B_a$.
Indeed its original degree is at least $a+2$, at most one incident edge
goes to $F$, and absorbing bad components cannot reduce its degree. By \eqref{eq:surplus} the simple
graph $B_a$ has at least $m/3$ edges, hence at least $N^{0.45}$ vertices. At most $2N^{1/4}$ of them
arise from $P_0$. The average degree is therefore at least $a/2$. In particular the estimate
does not require the vertices near $P_0$ to retain any prescribed fraction of their degrees.

Now take $C=100(2R_0+5)$ and let $a$ be the least even integer at least $gN^{C/g}$. By
\eqref{eq:surplus}, $\log g=O(\log\log N)$, whence $a=N^{o(1)}$ and $p(a)\le N^{1/4}$. If $a<d(U)$, the
Moore bound applied to $B_a$ gives
\[
 N\ge |B_a|\ge (a/2-1)^{\lfloor g/(3(2R_0+5))\rfloor}>N.
\]
Here $a/2-1\ge N^{C/g}$ and $C\lfloor g/(3(2R_0+5))\rfloor/g>1$ for large $g$. This contradiction proves
that $d=d(U)$ is finite and $d=N^{o(1)}$.

\subsection{A clique minor in the chosen region}

For the remainder of the proof put
\[
                         K=4gd^2,\qquad M=(gd)^{40}.
\]
We shall have at most $K$ terminals. We show that $B$ has a $K_{3M}$-model and that no separation of
order at most $2K$ has both open sides of size at least $M$.

For the minor we use the Kostochka--Thomason theorem, in the form that average degree at least
$ct\sqrt{\log t}$ suffices for a $K_t$-minor, for an absolute constant $c$ \cite{AKS}. In the two
applications below choose vertices at pairwise distances greater than $2r$ until the set is maximal, and
assign every vertex to a nearest chosen vertex, breaking ties as before. Each class has radius at most
$2r$ and contains the entire ball of radius $r$ about its chosen vertex. In each application the girth
exceeds $8r+2$ for large $g$, so we can contract these classes as above.

If $d>d_0$, take $a=d-2$. We may form $B_a$ since $p(a)\le N^{1/4}$. Repeatedly delete vertices of degree
less than $a/4$. Some nonempty subgraph remains, since otherwise fewer than $a|B_a|/4$ edges would be
deleted in total, contradicting the average degree bound. In this subgraph use $r=500$. Every radius-$r$
ball is a tree of order at least $(a/4-1)^r$. If the subgraph and its quotient have orders $n_1,n_2$,
then $n_1/n_2\ge (a/4-1)^r$ and contraction removes $n_1-n_2$ edges. The new average degree is at least
\[
              2+(a/4-2)n_1/n_2\ge (a/4-2)(a/4-1)^r .
\]
This exceeds $c(3M)\sqrt{\log(3M)}$ since $g\le d=a+2$ and $M\le d^{80}$.

If $d=d_0$, use $B_0$ directly with $r=\lceil200\log_2 g\rceil$. Each class avoiding $D_0$ contains at
least $2^r$ vertices, since its radius-$r$ ball branches at least twice at each step. There are at most
$m/2^r+|D_0|\le 2m/g^{200}$ classes by \eqref{eq:surplus} and $|D_0|\le g^{20}+(gd)^4$. The contraction
retains at least $m/3$ edges, giving average degree at least $g^{200}/3$. This suffices since
$M=O(g^{80})$. In either case the clique minor lifts to $B$.

For the separation assertion, suppose both open sides have size at least $M$. Add the separator to the
open side containing fewer vertices of $\partial^v_Q U$, obtaining $A\subsetneq U$. Then
\[
 |\partial^v_Q A|\le (gd)^4/2+2K\le(gd)^4
                  \le\min\{|A|^{1/8},(g d(A))^4\}.
\]
The last inequality uses $|A|\ge (gd)^{40}$ and $d(A)\ge d$. Since $M\ge g^{80}$ this contradicts the choice in \eqref{eq:region}.

\subsection{Reserving a tree at each neighbour}

Take $p(d)$ good vertices witnessing $d(U)$ and discard those in $D_0$. Group the others according to
their neighbour in $F$, with one group for those having no attachment. The largest group has at least
$(p(d)-|D_0|)/(2g+1)$ candidates. From it we shall choose $4gd$ centres. For every neighbour in $B$ of
each centre we shall reserve a tree of order $M$ containing this neighbour. All these trees will be
disjoint from each other and from all centres. The reason for their size is that no small separation can
cut off an entire tree on its smaller side.

Suppose some centres and their trees have already been chosen. Write $W$ for their union, including the
centres. Since each centre has degree at most $d$, we have $|W|\le K(M+1)$. Put $a$ equal to the largest
even integer at most $d^{1/8}$. If $a\ge d_0$, choose a maximal subset $P_1$ of $Y$ of original degree at
most $a$ at mutual distances greater than $R_0$ in $Q$. As before, $|P_1|<p(a)$ and every such low-degree
vertex lies within $B$-distance $R_0$ of $P_1\cup D_0$. If $a<d_0$, put $P_1=\varnothing$. Set
\[
               P=D_0\cup W\cup P_1,\qquad
               L=10000+\lceil5000\log_2g\rceil .
\]

Exclude candidates within $B$-distance five of $P$ or of any path of length at most $2L$ joining two
distinct members of $P$. Each pair has at most one such path since $4L+2<g$. Also a vertex is within
distance five of at most one candidate. Thus at most $O(L(|P|+1)^2)$ candidates are excluded. This number
is $o(p(d)/g^{10})$. Indeed $|D_0|+|W|=O((gd)^{44})$ and, if $P_1$ is nonempty, then $d\ge g^8$ and
\[
                 \frac{Lp(a)^2}{p(d)}\le Lg^{200}d^{-150}\le Lg^{-1000}.
\]

Take a surviving candidate $v$. Its ball of radius $L$ in $B$ is a tree rooted at $v$. Consider one
branch starting at a neighbour $z$. Starting at $z$ and moving away from $v$, we meet a good vertex $u$
within two steps. Indeed the first few levels avoid $D_0$ and no three consecutive vertices are bad. The
vertex $u$ has at least two children. Some child subtree in the ball avoids $P$, since otherwise the
paths from two children to members of $P$ give a path through $u$ of length at most $2L$, contrary to the
exclusion rule. The initial segment from $z$ to that subtree also avoids $P$, since its vertices have distance at
most four from $v$.

We verify that this subtree is large enough. Every three levels at least double the number of vertices,
since up to the penultimate level each bad vertex has a child, each good vertex has at least two, and every downward path of
three edges has a good vertex among its first three vertices. Here we use that the subtree misses
$D_0$, so each vertex before the last level keeps all its $Q$-neighbours in the ball, with only its parent on an earlier level. If $a<d_0$, then $d<(g+2)^8$ and $3\lceil\log_2 M\rceil+6<L$, which suffices. If $a\ge d_0$ we need
faster growth. A vertex of the subtree at depth between $R_0+6$ and $L-R_0$ has its entire radius-$R_0$
ball in $B$ inside the subtree. A path of length at most $R_0$
from it stays in the radius-$L$ ball by the upper depth bound.
That ball is a tree and the path cannot reach the parent of the
subtree root by the lower depth bound, since the subtree begins
at depth at most four. It is therefore at $B$-distance greater than $R_0$ from $P$.
In particular, no good vertex in this range has degree at most $a$
in $D$. Indeed, by maximality of $P_1$ such a vertex would have a $Q$-path
of length at most $R_0$ to $P_1$. This path either stays in $B$ or
first meets $\partial^v_Q U\subseteq D_0$ before leaving $U$. Both
alternatives contradict the distance bound. Every good vertex in this range has
original degree greater than $a$, so has at least $a-1\ge d^{1/9}$ children. In each group of three
successive levels the number of descendants thus grows by a factor at least $d^{1/9}$. There is room for
$500$ such groups, giving more than $M$ vertices since $d^{500/9}>d^{45}\ge M$ for $d\ge g^8$.

In either case we may take a subtree of order $M$ containing $z$ in the union of the initial segment and
the chosen subtree. The different branches are disjoint, the new trees avoid $W$, and the next exclusion
step protects everything already chosen. This finishes the selection of the centres.

\subsection{Linking the neighbours and closing the cycles}

Take any nonempty subset $X$ of the chosen centres, and write $Z_X$ for the union of their neighbourhoods
in $B$. These neighbourhoods are disjoint and avoid $X$, with $|Z_X|\le K$. In $B-X$ at least $3M-|X|\ge
2M$ branch sets of the clique model survive intact. Fix $2M$ of them.

Suppose there is a separation $(A,C)$ in $B-X$ of order less than $|Z_X|$ with $Z_X\subseteq A$ and a
fixed branch set disjoint from $A$. Every fixed branch set avoiding the separator lies in $C\setminus A$
by connectedness and adjacency to the disjoint branch set. Thus $|C\setminus A|\ge 2M-K\ge M$. Adding $X$
to both sides gives a separation of $B$ of order at most $2K$. Hence $|A\setminus C|<M$. Each reserved
tree at a vertex of $Z_X$ lies in $B-X$ and has order $M$. As it meets $A$, it must meet the separator.
The trees are disjoint, so the separator has order at least $|Z_X|$, a contradiction. The linkage theorem
in Section~\ref{sec:locate} now realises any disjoint pairs in $Z_X$ by vertex-disjoint paths
in $B-X$, treating unused terminals as singleton classes.

Put $s=d/2$. The two possible types of the chosen group lead to different ways of closing the $s$ cycles.

\paragraph{Centres with no attachment.}
Use $gd$ centres as $X$. At each $v\in X$ choose $d_v/2$ distinct colours from $1,\ldots,s$, ensuring
that each colour occurs at least twice. This is possible by assigning two centres to
each colour first, with all $2s=d$ initial centres distinct. Each
centre may then receive further colours. The remaining slots can be
filled independently at each centre since $d_v\le d$. Partition the neighbours at
$v$ into ordered pairs, one per chosen colour, with the first vertex serving as entrance and the second
as exit.

For each colour order its centres cyclically and pair the exit of each with the entrance of the next.
Link all these pairs simultaneously in $B-X$ and add back the edges at the centres. Each colour gives a
simple cycle since it uses each of its centres once and the linking paths are vertex-disjoint. The $s$
cycles are edge-disjoint and exhaust every edge at the $gd\ge sq$ centres.

\paragraph{Centres with the same attachment vertex.}
Let $x\in F$ be their common neighbour. Take $d$ centres as $X$ and split them into $s$ pairs, the end
pairs of $s$ paths. Assign each $v\in X$ to $d_v/2-1$ further distinct paths on which it will be
internal. This is feasible since $d_v/2-1\le s-1$. Order the internal centres of each path arbitrarily.
Use one neighbour in $B$ for the end occurrence of $v$ and two for each internal occurrence, using
exactly $d_v-1$ neighbours. At an internal occurrence use one neighbour as entrance and one as exit. At the first and last
occurrences use the unique designated neighbour as exit and entrance, respectively. Pair each exit
with the next entrance on the same path. These pairs partition $Z_X$, so we may link them all
at once in $B-X$. Close every path through $x$ using
the two attachments at its ends. These cycles are simple since $x\notin B$, and their edges are disjoint.

Upon expanding the cycles in $R$, we isolate the $d$ centres as well as all the internal vertices of
their $d$ attachments. Each attachment has length at least $k$, so the number of isolated vertices is at
least
\[
                        d+d(k-1)=dk=sq .
\]
In both cases a chosen centre outside $X$ retains an edge. Indeed, it has original degree at least four
and the linking paths together visit it at most once. Hence at least one component with an edge remains,
in addition to the $sq$ or more isolated vertices. The number of components has increased by at least
$sq$. This contradicts the choice of $R$ and proves Lemma~\ref{lem:batch}.\qed

\section{Cycle packings}\label{sec:general}

A \emph{packing} is a collection of edge-disjoint cycles. We call
an edge \emph{uncovered} if it belongs to none of these cycles.
When we find a packing in an even graph $G$, the uncovered edges
form an even graph. We may therefore construct a packing separately
in each member of an edge partition of $G$, even though the members
of the partition need not themselves be even.

We follow Kim~\cite[Section~2]{Kim} for the first packing.
After deleting vertices of small degree, Kim either removes a cycle
containing many vertices of relatively small degree or finds an
induced subgraph of polynomial minimum degree in which many vertices
have few neighbours outside the subgraph. In the latter case he
decomposes the subgraph and deletes the vertices with few outside
neighbours. In
Section~\ref{sec:largest} we give quantitative versions of the two
results used in this last step. Lemma~\ref{const:light} finds the
subgraph and Lemma~\ref{fastpower} gives the packing.

Applied to an even graph on $n$ vertices, our version of this argument
uses fewer than $1.15n$ cycles and leaves at most $2^{10^{18}+2}n$
edges uncovered. To see why we need another packing, suppose that at
most $zn$ edges remain, where $z\ge128$. Removing longest cycles
and then applying the estimate in Section~\ref{sec:finaleven}
gives a bound of $(\tfrac12\ln z-0.040)n$ further cycles. Even for
$z=2^{100}$ this bound exceeds $34n$.

We use the following observation twice. Suppose that at most $zn$
edges remain, where $z\ge1$. Remove cycles of length at least
$k=\lceil1024z\rceil$ until none remain. This uses at most $n/1024$
cycles. Lemma~\ref{const:dfs} partitions the remaining edges into
graphs of order at most $2049k$ whose orders sum to at most
$(1+1/1024)n$. Thus a bound on $z$ allows us to use packing results
for graphs of bounded order.

The table lists the estimates used in the proof. Here $D_{\rm cyc}$
denotes the number of cycles in a packing of a graph of order $m$,
and $I$ the number of uncovered edges.
\[
\begin{array}{lll}
\text{Lemma}&\text{Order}&\text{Bound}\\ \hline
\ref{newpack}\ {\rm A}& m\le 2^{10^{18}+26}&
 D_{\rm cyc}\le1.014m,\quad I\le 2^{221}m\\
\ref{newpack}\ {\rm B}& m\le 2^{245}&571D_{\rm cyc}+2^{-36}I\le820m\\
\ref{const:medium}&m\le2^{61},\ 0<\lambda\sqrt m\le .009& D_{\rm cyc}+\lambda I\le m(1+h(\lambda\sqrt m))
\end{array}
\]
The first row reduces the bound on $z$ to $2^{222}$. The second
allows us to leave more edges uncovered if we use fewer cycles.
We use the last row twice, with $\lambda\sqrt m\le .009$ each time.
Section~\ref{sec:finaleven} deals with the remaining even graph.
We combine the estimates in Section~\ref{lin:numerics}.

\subsection{Preliminaries}

In Sections~\ref{sec:general}--\ref{lin:numerics} we write $\log$
for the logarithm to base two and $\ln$ for the natural logarithm.
When specifying a subgraph we count all its vertices, including
isolated vertices. The neighbourhood of a set is external unless
otherwise indicated. We write $d_D(x,Y)$ for the number of neighbours
of $x$ in $Y$ along edges of $D$, counted with multiplicity if $Y$
is a sequence. A path \emph{through} $V$ has all its internal vertices
in $V$. Its ends need not belong to $V$.

We shall use the circumference theorem of Erd\H{o}s and
Gallai~\cite{EGconst} in the following form. A graph with $m$ vertices
and $e$ edges which contains a cycle has a cycle of length at least
$2e/(m-1)$.

\paragraph{A path observation.}
After setting aside
at most $m$ edges, a graph on $m$ vertices splits into at most $m/2$
paths with all ends distinct. In each component of order $h$, choose
$2\lfloor h/2\rfloor$ vertices to be odd. The symmetric difference
of this set with the current odd set has even order. In a spanning
tree, from the leaves upwards, delete the edge to the parent whenever
needed to correct the parity at a vertex. The parity at the root is
then correct. Apply Lov\'asz's theorem \cite[Theorem~21]{BM} to the
remaining graph on these $h$ vertices. Among at most $\lfloor h/2\rfloor$
paths and cycles the required ends already force that many paths,
with one end at each odd vertex.

\subsection{Reducing the order of the pieces}

\begin{lemma}\label{const:dfs}
Suppose all cycles of an $n$-vertex graph have length less than
an integer $k\ge3$. For each integer $b\ge1$ the edges can be
partitioned into subgraphs of orders at most $(2b+1)k$ whose
orders sum to at most $(1+1/b)n$.
\end{lemma}
\begin{proof}
We adapt the depth-first search argument from the proof of
Lemma~3.2 in~\cite{Kim}. Add a new root adjacent to the roots of
a depth-first search forest. Each original edge joins a vertex
to an ancestor at distance less than $k$, since a non-tree edge
closes a cycle with the tree path. In the remaining tree take a
deepest vertex with at least $bk$ proper descendants. Each child
subtree has at most $bk$ vertices. Take whole child subtrees until
their combined order first reaches $bk$, and remove this group of
fewer than $2bk$ vertices. Edges to vertices still present can
reach only the selected parent and at most $k-1$ of its ancestors.
Continue until fewer than $bk$ original vertices remain, taking
them as one last group. Assign every edge to the first group meeting
it, adding the necessary ancestors to that group. At most $k$
vertices are added for each group of at least $bk$ vertices,
which proves both assertions. We shall also use the fact that
every group other than the last has between $bk$ and $2bk$ original
vertices, with the upper endpoint excluded.
\end{proof}

\section{Packings in graphs of large order}\label{sec:largest}

\subsection{Bounding the number of uncovered edges}

We follow Buci\'c and Montgomery~\cite{BM} in choosing the paths
which close up the cycles. The first result below joins one of
several prescribed pairs. To join all the pairs by edge-disjoint
paths we apply the second result to hypergraphs whose vertices
are the edges of the original graph. References to~\cite{BM}
use the numbering of the arXiv version.

\begin{citedprop}[{Buci\'c and Montgomery~\cite[Proposition~8]{BM}}]\label{old:routes}
Suppose that $1\le t,\ell\le m$ and $V$ is a set of at least
$4t-2$ vertices of a graph on $m$ vertices. From each set of $t$
vertices suppose that more than half of $V$ can be reached by paths
of length at most $\ell$ through $V$, allowing paths of length zero.
Of any $2t-1$ pairs with all $4t-2$ ends distinct, some pair can be
joined through $V$ in at most $4\ell\log m$ steps.
\end{citedprop}

\begin{citedtheorem}[{Aharoni and Haxell~\cite{AH}, see also \cite[Theorem~6]{BM}}]\label{old:ah}
Let $\mathcal H_1,\ldots,\mathcal H_q$ be hypergraphs on a
common vertex set, with edges of size at most $b$. If every nonempty
subfamily of $j$ hypergraphs has a matching of size greater than
$b(j-1)$ in its union, one can choose an edge from each of the $q$
hypergraphs so that all chosen edges are disjoint.
\end{citedtheorem}

\begin{lemma}\label{fastpoly}
Let $n\ge1$ and put $L=\max\{1,\lceil\log n\rceil\}$. Every $n$-vertex simple graph admits
a packing of at most $1.023n$ cycles leaving at most $2^{80}nL^8$ edges.
\end{lemma}

\begin{proof}
We first partition the graph into pieces in which each cut contains
a large bipartite graph of bounded maximum degree. Within each piece
we reserve edges for joining the ends of paths and apply the path
observation of Section~\ref{sec:general} to the remaining edges.

Put $s=2^{78}L^8$, $d=s/(128L)$ and $p=1/(32L)$. A piece will be
a graph $J$ on $m\ge2$ vertices in which every cut with smaller side
of size $a$ contains a bipartite subgraph of maximum degree at most
$s$ with at least $da$ edges. In particular $\delta(J)\ge d$.

\paragraph{Splitting.}
When a cut fails the test, greedily take a maximal set of crossing
edges of maximum degree at most $s$. On each side fewer than
$a/(128L)$ vertices are saturated. Set aside the crossing edges
with neither end saturated. By maximality these are among the chosen
edges and their number is less than $da$. Each remaining edge can
be assigned to a side enlarged by the saturated vertices on the other
side. Denote the two resulting orders by $m_1,m_2$ with $m_1$
coming from the smaller side. We have $a\le m_1\le0.51m$,
$m_2<m$ and $m_1+m_2\le m+a/(64L)$. Since
$1-0.51^{1/(32L)}\ge0.020/L$ for $L\ge1$,
\[
              m^{1+p}-m_1^{1+p}-m_2^{1+p}\ge a/(256L).
\]
Iterating and ignoring singleton pieces gives an edge partition apart
from at most $2sn^{1+p}$ edges, with sum of orders at most
$n^{1+p}\le 2^{1/32}n<1.023n$. Indeed, the loss at each split is
less than $da$, which is at most $256Ld=2s$ times the decrease in
the sum of the powers. A vertex copied to both pieces counts twice
towards their total order. Every edge occurs at most once.

\paragraph{The three edge classes.}
In a piece $J$, fix a witness of maximum degree at most $s$ and at least
$dh$ edges for every cut of smaller order $h$. Colour edges independently
with three equiprobable colours. For any particular colour the
probability of retaining fewer than $dh/4$ edges in the witness
is at most $\exp(-dh/96)$ by Chernoff. Since there are at most
$m^h$ cuts at each $h$, we may fix three classes simultaneously satisfying
all these bounds. Let $D$ be one such class, and let $M_X$ denote
its retained witness for $X,V(J)\setminus X$. When
$h=\min(|X|,m-|X|)$ we have
\[
                 e(M_X)\ge dh/4,\qquad \Delta(M_X)\le s.
\]
Write $D_x=\min\{s,d_D(x)\}$, so $D_x\ge d/4$.

\paragraph{Sampling vertices and approximating sets.}
The next random choice must work for the sets reached by short paths
after prescribed edge deletions. There are too many choices of the
deleted edges for a direct union bound. We use a small sample of a
reached set $Y$ to select a cut, and ask only that the witnesses for
cuts obtainable in this way survive the random choice.

For each integer $y$ with $d/32\le y\le m$, put
$r_y=\lceil 2^{14} yL/d\rceil$. For an ordered sequence $R$ of $r_y$
vertices of $J$, repetitions allowed, put
\[
                 X(R)=\{x:d_D(x,R)\ge3D_x r_y/(32y)\},
\]
where neighbours count with multiplicity. For every $Y$ of size $y$
there is such a sequence of vertices of $Y$ for which
\begin{equation}\label{fast:classify}
 \{x:d_D(x,Y)\ge D_x/8\}\subseteq X(R)
 \subseteq \{x:d_D(x,Y)>D_x/16\}.
\end{equation}
Indeed sample uniformly with replacement. At the two boundary
values the means are $D_xr_y/(8y)\ge512L$ and $D_xr_y/(16y)\ge256L$.
The threshold is three quarters of the larger and three halves of
the smaller, so both tail probabilities are at most $\exp(-16L)$.
When a boundary exceeds $y$ the corresponding tail bound is either
vacuous or automatic. A union bound and monotonicity give the assertion.

Independently colour the vertices with three equiprobable colours.
We claim that for each edge class $D$ and its corresponding vertex
class $V$ we can require the following simultaneously.
\begin{enumerate}
\item $0.3m\le|V|\le0.36m$ and $d_D(x,V)\ge D_x/4$ for all $x$.
\item For every candidate $X=X(R)$ above with $|X|\ge y/2$,
we have $|X\cap V|\ge |X|/4$.
\item For every candidate with $h=\min\{|X|,m-|X|\}\ge y/2$,
we have $e(M_X[V])\ge dh/72$.
\end{enumerate}
The first requirement fails with probability at most
$2\exp(-m/1000)+m\exp(-d/384)$ for a particular colour, using
Hoeffding's inequality for $|V|$. For fixed
$X$ the second fails with probability at most $\exp(-y/192)$.
For the third, edge-colour the bipartite graph $M_X$ with $s$ matchings.
The edge survival indicators in any one matching are independent
with mean $1/9$. Writing $Z=e(M_X[V])$, H\"older's inequality with
$s$ equal exponents gives
\[
 \mathbb E\exp(-(\ln2)Z/s)\le
 (1-1/18)^{e(M_X)/s}.
\]
Markov's inequality bounds the probability that $Z\le e(M_X)/18$
by $\exp(-e(M_X)/(72s))\le\exp(-y/(2^{17}L))$. Indeed,
$(\ln 2)/18+\ln(1-1/18)<-1/72$ and $e(M_X)\ge dy/8$.
There are at most $m^{r_y}$ candidates for each $y$, and
$r_y\ln m\le 2^{15} yL^2/d\le y/(2^{19}L)$.
After summing over all $m$ possible values of $y$ and three
colours, the last two failure probabilities total at most
$6m\exp(-d/(2^{23}L))$. Together with the first estimate this is
less than one since $d=2^{71}L^7$ and $d<m\le2^L$.
Fix the colouring.

\paragraph{Growth after deletions.}
Let $T\subseteq V(J)$ have size $t>0$, and let $F\subseteq E(D)$
have at most $dt/2^{16}$ edges. Put $A_0=T\cap V$ and define
\[
 A_1=(T\cup N_{D-F}(T))\cap V,\qquad
 A_{j+1}=(A_j\cup N_{D-F}(A_j))\cap V\quad(j\ge1).
\]
Thus only the first vertex of a path may be outside $V$.
Since each vertex has at least $D_x/4$ neighbours in $V$,
all except at most $64|F|/d$ vertices of $T$ have at least
$D_x/8$ neighbours in $A_1$ in $D$. In particular $|A_1|\ge d/32$.
We have $|A_2|\ge t/5$. Otherwise apply \eqref{fast:classify}
to $A_1$, obtaining a candidate $X$ containing at least
$t-64|F|/d$ roots. The second sampling condition gives
$|X\cap V|\ge(t-64|F|/d)/4$. At most $128|F|/d$ of them
lie outside $A_2$, since each such vertex is incident to more than
$D_x/16$ deleted edges. This contradicts $|A_2|<t/5$.

Set $\eta=d/(1024s)$. We claim that if $j\ge3$ and
$|A_{j+1}|\le |V|/2$, then $|A_{j+1}|>(1+\eta)|A_{j-1}|$.
Otherwise put $y=|A_j|$ and choose $X$ by \eqref{fast:classify}
for $A_j$. Vertices of $A_{j-1}\setminus X$ have each lost
at least $D_x/8$ incident edges to $F$. Vertices of
$(X\cap V)\setminus A_{j+1}$ have each lost more than $D_x/16$.
Since $t\le5y$, this gives
\[
 |X|\ge y/(1+\eta)-64|F|/d\ge y/2,\qquad
 |X\cap V|\le |V|/2+128|F|/d<0.19m.
\]
The second condition yields $|X|<0.76m$, so also $m-|X|>y/2$.
By the third, $e(M_X[V])\ge dy/144$.
Each of these edges belongs to $F$, meets $A_{j+1}\setminus A_{j-1}$,
or meets one of the two exceptional sets just bounded. Indeed, surviving
edges inside $V$ from $A_{j-1}$ go to $A_j$. The witness degree of
$x$ is at most $D_x$, so its edges incident with the exceptional
sets number at most $16|F|+32|F|$. Consequently
\[
                dy/144\le49|F|+s\eta y
                \le (245/2^{16}+1/1024)dy<dy/144 ,
\]
a contradiction. With $\ell=2^{19}L^2$ we conclude $|A_\ell|>|V|/2$,
since $(\ell/2-1)\ln(1+1/(2^{17}L))>L\ln2$.

\paragraph{An auxiliary routing graph.}
There is a loopless multigraph on $V(J)$ of maximum degree at most
$128L$ in which every matching on $V(J)\setminus V$ can be joined
by edge-disjoint paths with interiors in $V$. Here are details for
completeness. Let $M$ be the least power of two at least $m$.
Take the rearrangeable permutation network on $M$ input and output
ports, with $\log M$ stages of binary splitting followed by binary
merging. More explicitly, for $M=2$ use one switch. For larger $M$
use $M/2$ input and $M/2$ output switches, each with one connection
to each of two networks on $M/2$ ports. These recursively arranged
networks use $2\log M-1$ layers of $M/2$ switches. Every permutation
can be routed. In the bipartite multigraph on the first and last
switches the demanded connections form a $2$-regular graph, so alternate
two colours on every cycle and route the two colour classes in
the two smaller networks. Each switch may support two connections
on distinct wires.

Assign the vertices outside $V$ injectively to ports, with the same
assignment on both sides of the network, and ignore the other external
wires. Any matching, after orienting its edges, gives a partial
permutation and thus extends to a permutation. Only the routes for
the specified edges are retained. Realise the switches of each layer
as evenly as possible on $V$, each vertex receiving at most four
switches per layer since $M<2m$ and $|V|\ge0.30m$. Treat wires as
distinct edge occurrences, omit loops and shorten walks to paths.
The maximum degree is at most $4\cdot4\cdot2L<128L$ on $V$ and
at most two outside.

We spell out the argument of Buci\'c and Montgomery
\cite[Lemma~9]{BM} to permit repeated pairs of wire ends. Put
$k=128L$ and $b=\lfloor4\ell\log m\rfloor$. Note that
$\ell\le m$, since $m>d=2^{71}L^7$. To each wire assign
the hypergraph on $E(D)$ whose edges are the edge sets of paths of
length at most $b$ joining its ends through $V$. Parallel wires
give separately indexed copies of the same hypergraph. By the
Aharoni--Haxell theorem in \cite[Theorem~6]{BM}, it suffices that
the union for every nonempty family of $j$ wires contains a matching
of size $bj$. Otherwise a maximal matching gives a set $F$ of fewer
than $b^2j$ edges meeting all these paths. Greedily select a maximal
subfamily of $h$ wires with all ends distinct. Then $2kh\ge j$.
Set $t=\lceil h/16\rceil$. We have $2t-1\le h$, $4t-2\le m/8+2\le |V|$,
and
\[
  |F|<2^9kt(\ell\log m)^2\le 2^{54}L^7t< dt/2^{16}.
\]
Thus in $D-F$ every set of $t$ vertices reaches more than half of
$V$ through $V$ within $\ell$ steps. Proposition~8 of \cite{BM}
applied to $2t-1$ selected wires supplies a path for one of them in
$D-F$ of length at most $b$ through $V$, a contradiction.
We therefore obtain edge-disjoint paths for all wires.
Their union is a reserved graph with at most
$kmb/2\le2^{27}mL^4$ edges.
It routes any matching outside $V$ through $V$, by substituting
the wire paths and shortening walks. Make these reservations
in all three edge classes.

\paragraph{Closing the paths.}
Delete the reserved graphs temporarily. With colour classes $V_i$
indexed modulo three, assign all other edges within $V_{i+1}$ and
between $V_{i+1},V_{i+2}$ to the graph on the complement of $V_i$.
On that graph set aside at most $m-|V_i|$ edges and partition the
rest into paths with distinct ends using the path observation.
Close them by the reserved graph for $V_i$. The interiors of the
original and closing paths are disjoint for each request, and no
edge can be used twice. The three classes give at most $m$ cycles,
leaving at most $(2+3\cdot 2^{27}L^4)m$ edges. The total
number of edges left over all pieces and during splitting is at most
\[
         \big(2s+2+3\cdot2^{27}L^4\big)n^{1+p}\le 2^{80}nL^8.
\]
\end{proof}

\subsection{Bounding the degree in the uncovered graph}

Lemma~\ref{fastpoly} bounds the total number of uncovered edges.
For Lemma~\ref{fastpower} we also need a bound on the number incident
with any one vertex. We restrict how often a vertex can occur
internally on a connecting path and reserve a separate graph for
correcting parities.

\begin{lemma}\label{hub:routes}
Let $L$ be a positive integer, and put
\[
        S=2^{200}L^{16},\qquad P=2^{20}L,\qquad d=S/P .
\]
Suppose a simple graph $J$ of order $2\le m\le2^L$ has, across
every cut of smaller order $a>0$, a bipartite subgraph of maximum
degree at most $S$ with at least $da/2$ edges. Then there is a
packing of at most $m$ cycles leaving a graph of maximum degree at
most $18S$.
\end{lemma}
\begin{proof}
We refine the argument of Lemma~\ref{fastpoly}, first choosing one
witness of the indicated kind for each cut. Colour edges independently
with six equiprobable colours. We may require that in each colour
$D$ every cut retains a witness $M_X$ with at least $da/16$ edges
of that colour, where $X$ denotes one side of the cut. Indeed the
mean is at least $da/12$, so Chernoff bounds the failure probability
for one cut in one colour by $\exp(-da/384)$. Sum over the six
colours and at most $m^a$ cuts at each $a$.

For each $D$ we can designate $d/16$ distinct neighbours of every vertex,
with no vertex designated more than $3S$ times. Use the bipartite
graph with left and right copies of the vertices of $D$, a unit arc
from $x$ on the left to $y$ on the right for each adjacency, source
arcs of capacity $d/16$ and sink arcs of capacity $3S$.
For every left set $A$ of order at most $m/2$ and every right set $B$,
the number of arcs from $A$ to the complement of $B$ is at least
$d|A|/16-S|B|$, by the witness for $A$. Partitioning any left set
into at most three such sets gives the bound $d|A|/16-3S|B|$.
This is the required cut condition for an integral flow saturating
all source arcs.

\paragraph{Sampling.}
Assign a class $V$ to each of the six edge colours, two colours to
each member of a random three-way vertex partition. For integers
$d/128\le y\le m$, take $r_y=\lceil 2^{16}Ly/d\rceil$.
The candidates for a fixed colour $D$ are
\[
 X=X(R)=\{x:d_D(x,R)\ge 3dr_y/(512y)\},
\]
where $R$ ranges over ordered sequences of $r_y$ vertices and
neighbours count with multiplicity. For every vertex set $Y$ of
size $y$ one candidate satisfies
\[
 \{x:d_D(x,Y)\ge d/128\}\subseteq X
       \subseteq \{x:d_D(x,Y)>d/256\}.
\]
Indeed in sampling from $Y$ with replacement the boundary means
are at least $512L$ and $256L$, and the respective threshold ratios
are $3/4$ and $3/2$. The Chernoff bounds used in
Lemma~\ref{fastpoly} apply.

Assign vertices independently with probabilities $1/3$. We require
the following properties for each colour and its assigned class.
\begin{enumerate}
\item $0.30m\le|V|\le0.36m$, and every vertex has at least
$d/64$ designated neighbours in $V$.
\item For each candidate $X$ with $|X|\ge y/2$,
$|X\cap V|\ge |X|/4$.
\item If $h=\min\{|X|,m-|X|\}\ge y/2$ then $e(M_X[V])\ge dh/288$.
\end{enumerate}
The first requirement fails with probability at most
$2\exp(-m/1000)+m\exp(-d/1536)$ per colour, using Hoeffding and
Chernoff. For fixed $X$ the second fails with probability at most
$\exp(-y/192)$. For the third, the matching partition and
H\"older estimate of Lemma~\ref{fastpoly} give failure probability
at most $\exp(-e(M_X)/(72S))\le\exp(-y/(2304P))$.
Since $r_y\ln m\le 2^{17}yL^2/d\le y/(8192P)$,
the total probability of failure of the last two requirements
is at most $12m\exp(-d/(128\cdot4096P))$. The combined bound is
less than one by $m>d/2$ and $\ln m\le L$. Fix a suitable partition.

\paragraph{Simultaneous deletion of vertices and edges.}
For a set $T$ of $t>0$ vertices, an edge set $F\subseteq E(D)$
and a vertex set $Z$ define
\[
       \omega=2^{15}\left(P|Z|+|F|/d\right).
\]
Suppose that $\omega\le 2^{-20}t/P$. We show that more than half
of $V$ can be reached from $T\setminus Z$ through $V\setminus Z$
in $(D-F)-Z$ within $\ell=2^{37}L^2$ steps.
Let $A_1$ consist of the vertices of $V\setminus Z$ in the closed
one-neighbourhood of $T\setminus Z$ there. Inductively let $A_{i+1}$
be the closed one-neighbourhood of $A_i$ in $(D-F)[V\setminus Z]$.

Apart from at most
\[
       |Z|+128(3S|Z|+2|F|)/d\le\omega
\]
vertices, every vertex has at least $d/128$ surviving designated
neighbours in $V\setminus Z$. This is where we use the bound on
the number of designations received by one vertex.
Hence $|A_1|\ge d/128$. For a candidate $X$ approximating $A_i$
as above, the set $(X\cap V)\setminus A_{i+1}$ has size at most
$|Z|+512|F|/d\le\omega$, since each vertex in it outside $Z$
has lost more than $d/256$ edges to $A_i$. If $|A_2|<t/5$ the
candidate for $A_1$ contains at least $t-\omega$ roots, so
$|A_2|\ge(t-\omega)/4-\omega$, a contradiction.

Let $\eta=1/(2^{14}P)$. For $i\ge3$, suppose that
$|A_{i+1}|\le |V|/2$ and $|A_{i+1}|\le(1+\eta)|A_{i-1}|$.
Write $y=|A_i|$, so $t\le5y$, and use the candidate for $A_i$.
Then $|A_{i-1}\setminus X|\le\omega$ by the surviving designations.
It follows that $|X|\ge y/(1+\eta)-\omega\ge y/2$ and
$|X\cap V|\le |V|/2+\omega<0.19m$. Thus $|X|<0.76m$ and
$m-|X|>y/2$. Every witness edge in $V$ belongs to $F$, meets $Z$, meets
$A_{i+1}\setminus A_{i-1}$, or meets one of the two exceptional
sets just bounded. Indeed a surviving edge from $A_{i-1}$ has its
other end in $A_i$. Since $|Z|\le\omega$ we obtain
\[
            dy/576\le |F|+S(\eta y+3\omega)<dy/576 .
\]
This contradiction proves growth every two steps until the target
is reached. Indeed $(\ell/2-1)\ln(1+\eta)>L\ln2$.

\paragraph{Bounded use of a vertex.}
For each $D$ construct the permutation network of
Lemma~\ref{fastpoly}, now assigning \emph{all} vertices to ports,
including those of $V$. As before, omit loop wires and keep
distinct occurrences of parallel wires. Switches remain in $V$,
so each remaining wire has distinct ends and at least one end in $V$. The maximum wire degree, including
the two possible additional port incidences, is at most $k=128L$.
Put $b=\lfloor4\ell\log m\rfloor$. In addition to the edge ground
set $E(D)$ provide $S$ distinct slots at each vertex. A hyperedge
for a wire consists of the edges of a path in $D$ joining its ends
through $V$ in at most $b$ steps, together with one slot at each
vertex on the path. Include every such choice. The rank is at most
$3b$.

For $j$ wires, suppose their union of hypergraphs has no matching
of size $3bj$. A maximal matching yields a hitting set of size
less than $9b^2j$. Let $F$ be its graph edges and $Z$ the vertices
all of whose slots are hit. Select a maximal subfamily of $h$ wires
with distinct ends, and put $t=\lceil h/16\rceil$. As $j\le2kh$,
\[
       |F|+S|Z|<9b^2j\le 2^{94}L^7 t,\qquad
       2^{15}(P|Z|+|F|/d)\le 2^{-20}t/P.
\]
After excluding ends in $Z$ at least $2t-1$ of the $h$ wires remain,
since $|Z|<t/2$ and $h\ge16(t-1)+1$. Also
$4t-2\le m/8+2\le |V\setminus Z|$ and $\ell\le m-|Z|$.
Apply \cite[Proposition~8]{BM} in $(D-F)-Z$ with $V\setminus Z$
and $2t-1$ of these wires. The preceding growth estimate applies to
every set of $t$ vertices in that graph. We obtain a path of length
at most $b$ for one wire, with an unhit slot available at every
vertex, contradicting the hitting property.
Thus \cite[Theorem~6]{BM} gives disjoint hyperedges for all wires.
The union of their paths has maximum degree at most $2S$, since
every visit costs one slot. In particular, if a vertex can be used
at all after the hitting set is removed, a surviving slot at that
vertex suffices for the single path sought in the preceding argument. As in Lemma~\ref{fastpoly}, these paths
route any matching through $V$. Every edge of the union meets $V$.

\paragraph{Parity and closure.}
Index vertex classes $V_i$ modulo three. For the two edge colours
assigned to $V_i$ call their disjoint routing graphs $B_i$ and $C_i$.
Set aside all $B_i$. From the remaining edges take as $J_i$ those
inside $V_{i+1}$ and those between $V_{i+1}$ and $V_{i+2}$, on
the complement of $V_i$. In particular $J_i$ contains all edges
of $C_{i+1}$ with both ends in this complement, since every such
edge meets $V_{i+1}$ and no $C$-edge was set aside with the $B$-edges. Choose any
$2\lfloor(m-|V_i|)/2\rfloor$ vertices of $J_i$ to have odd degree.
Pair the vertices where the required parity differs from the
current one and route the pairs through $V_{i+1}$ in $C_{i+1}$.
All these paths lie in $J_i$ because the ends are in the
complement of $V_i$ and the interior vertices are in $V_{i+1}$. Put aside their edges. The remaining
graph now has the required parities, so the Lov\'asz argument from
the path observation partitions it into paths with all ends distinct.
Close them through $V_i$ using $B_i$. The three steps use at most
$\sum_i(m-|V_i|)/2=m$ cycles. Every remaining edge is in one of
the six routing graphs, so the maximum remaining degree is at most
$12S\le18S$.
\end{proof}

\subsection{Packing a graph of polynomial minimum degree}

A vertex may belong to many pieces of our partition. Thus even
if the uncovered edges in each piece have bounded maximum degree,
their union need not. We set aside a random subgraph of each piece
and use it to join paths formed by the uncovered edges. Following
Kim~\cite[Section~6]{Kim}, we group these paths according to their
ends. Vertices belonging to many pieces may still occur internally
on the paths.

\begin{lemma}\label{fastpower}
Let $N\ge N_0=2^{10^{18}}$. Every graph $J$ of order $N$ with
$\delta(J)\ge N^{10^{-12}}$ has a packing of at most $1.0001N$ cycles
leaving at most $13\cdot10^{12}N$ edges.
\end{lemma}
\begin{proof}
We give the details of the partition and the estimates for joining
the paths. Put
\[
 u=N^{1/(60\cdot10^{12})},\quad \lambda=\lceil u\rceil,\quad
 L=\lceil\log N\rceil,\quad s=\lceil u^{16}\rceil,\quad r=2^{12}L^2 .
\]
We have $u>2^{16000}$, $2^{80}L^8\le u^{1/4}$ and $r\le u^{1/4}$
by comparing $2^{80}(1+\log N)^8$ with $2^{(\log N)/(240\cdot10^{12})}$
for $\log N\ge10^{18}$. Indeed $80+8\log(1+y)<y/(240\cdot10^{12})$ at $y=10^{18}$ and the right side has larger derivative thereafter.
\paragraph{Two consequences of splitting.}
For an integer $d\ge1$ test every cut of a graph of order $m\ge2$
for a witness, a bipartite subgraph of the cut of maximum degree
at most $128Ld$ and size at least $da$, where $a$ is the smaller
order. Such graphs have minimum degree at least $d$ when all cuts
pass. In a graph on $m\le N$ vertices split at failed cuts as
in Lemma~\ref{fastpoly}, omitting singleton pieces. With
$p=1/(32L)$ each split costs fewer than $da$ edges and decreases
the sum of the $(1+p)$-th powers of the orders by at least
$a/(256L)$. The total loss is thus at most
$256Ld m^{1+p}\le512Ld m$, and the final orders sum to at most
$m^{1+p}\le2m$. The loss bound still holds if we repeatedly
remove cycles from pieces passing all tests and then test again,
since removing edges leaves the potential unchanged.

Even if we require only $da/4$ witness edges at every cut, any
two vertices can be joined by a path of length at most $r$ avoiding
any prescribed set of at most $d/8$ other vertices. Indeed a set
of $a$ allowed vertices of size at most half the original order
loses at most $ad/8$ witness edges to forbidden vertices. It has
at least $a/(1024L)$ allowed external neighbours. Starting from
either end we reach more than half the vertices within $r/2$
steps, since $\ln(1+1/(1024L))\ge1/(2048L)$. The two sets intersect.

\paragraph{A first splitting, before sampling.}
Now use $S=2^{200}L^{16}$, $P=2^{20}L$, $d_*=S/P$.
We have $S\le u^{1/8}$ since $200+16\log(1+y)<y/(480\cdot10^{12})$ at $y=10^{18}$,
and the right side has larger derivative thereafter.
Split $J$ at cuts without witnesses of size $d_*a$ and maximum
degree $S$, where $a$ is the smaller order. Use the maximal
crossing subgraph and the copying rule of Lemma~\ref{fastpoly}.
In particular an omitted edge has \emph{neither} end copied at
the split and the omitted edges there have maximum degree at most
$S$. Retain singleton pieces in counting orders. Put $p=32/P$.
For a split of an order $m$ into $m_1,m_2$ we have
$a\le m_1\le0.51m$, $m_2<m$ and $m_1+m_2\le m+2a/P$.
As $1-0.51^p\ge p/2$,
\[
        m^{1+p}-m_1^{1+p}-m_2^{1+p}
        \ge m^p(m_1(1-0.51^p)-2a/P)\ge a/P.
\]
Write $J_f$ for the final pieces, with vertex sets $V_f$. Their
orders sum to at most $N^{1+p}\le2^{1/32768}N<1.000022N$,
and at most $2SN$ edges are omitted. Write $B$ for the vertices
occurring in more than one $V_f$, so $|B|<0.000022N$.

For each fixed vertex $w$ and each final piece, at most $S$ omitted
edges join $w$ to $V_f\setminus B$. To see this, follow the unique
branch of the splitting tree leading to $J_f$. Every vertex in
$V_f\setminus B$ belongs only to that branch at each split.
If an edge from $w$ to one of them is omitted, $w$ must then
disappear from that branch because it is not copied. This can happen
at just one split, where the omitted degree is at most $S$.

\paragraph{Sampling a sparse reservoir.}
At each vertex independently choose a uniform set of
$\lceil u^{20}\rceil$ neighbours and let $R$ be the undirected
union of the chosen edges. Then $\delta(R)\ge u^{20}$ and
$e(R)\le 2Nu^{20}$. We may require that every set of
$1\le v\le u^{24}$ vertices spans fewer than $6\cdot10^{12}v$ edges in $R$.
For any $h$ specified distinct edges orient each towards a neighbour
chosen by its tail. For a fixed orientation, sampling without
replacement bounds the probability by $(2u^{-40})^h$, since
$\delta(J)\ge u^{60}$. Summing over orientations and sets, the
failure probability is at most
\[
 \sum_{1\le v\le u^{24}} N^v
      \binom{\binom v2}{6\cdot10^{12}v}(4u^{-40})^{6\cdot10^{12}v}
 \le \sum_{v\ge1} \big(u^{60\cdot10^{12}}u^{-16\cdot6\cdot10^{12}}\big)^v<1 .
\]
Here the binomial coefficient is at most $(\mathrm e v/(12\cdot10^{12}))^{6\cdot10^{12}v}$.

We can additionally require that every cut of every nonsingleton
$J_f$ retains a witness of size at least $d_*a/2$ and maximum
degree $S$ after removing all edges of $R$. Fix its original witness
of size $d_*a$. By the same orientation bound, the probability
that at least half its edges belong to $R$ is at most
$2^{d_*a}(4u^{-40})^{d_*a/2}<\exp(-d_*a)$. There are at most
$2N$ pieces and $N^a$ cuts of smaller order $a$ in each, so the
total additional failure probability is less than $1/4$, as is
the preceding geometric sum. Fix $R$ with both properties.

Split the graphs $R\cap J_f$ separately using the earlier splitting
procedure with $d=s$. The resulting nonsingleton graphs $R_i$
have total order at most $3N$ and their number $q$ is at most
$3N/s$. The omitted edges remain in $R$, unused for routing.
The sum of the orders before this second splitting is less than
$1.000022N$, so the sum afterwards is at most
$2\cdot1.000022N$. No more than $512Ls\cdot1.000022N<513LsN$
additional edges are omitted, and every nonsingleton piece has
minimum degree at least $s$.
The set $Z$ of vertices in no $R_i$ satisfies
\[
         |Z|\le 2(2S+513Ls)N/u^{20}\le N/\lambda^3,
\]
since all their incident reservoir edges were omitted at one of the
two splitting stages.

Use Lemma~\ref{hub:routes} on each nonsingleton $J_f-E(R)$.
This costs at most $1.000022N$ cycles. Let $H$ consist of the edges
outside $R$ still uncovered, including those omitted at the first
splitting. We have $e(H)\le12SN\le Nu^{1/4}$. More importantly, for
each vertex $w$ and final piece $J_f$,
\begin{equation}\label{hub:bound}
                 d_H(w,V_f\setminus B)\le19S.
\end{equation}
Indeed there are at most $S$ omitted edges of this type, and any
other edge must belong to the remainder in $J_f$ itself because
its end in $V_f\setminus B$ occurs nowhere else.
Set
\[
 W=Z\cup\{v:d_H(v)>\lambda^3\},\qquad X=V(J)\setminus W.
\]
Thus $|W|\le N/\lambda^3+2Nu^{1/4}/\lambda^3\le3N/\lambda^2$.
Assign each vertex of $X$ to one of the $R_i$ containing it and let
$A_i$ be the set assigned to $R_i$. Apply Lemma~\ref{fastpoly}
also to $H[W]$, using at most $1.023|W|$ cycles and leaving at most
$|W|u^{1/4}$ edges there. Empty graphs can be omitted throughout.

\paragraph{Lists of paths to be joined.}
Each list below has a cyclic order and a direction for each path.
The end of each path and the start of its successor lie in the same
$A_i$. When they coincide, join directly. Otherwise request a path
between them inside $R_i$. For this list let $Y$ be the union of
the vertex sets of its paths. All connecting paths in the list must
have interiors outside $Y$ and pairwise disjoint interiors.

First, partition the edges of $H[X]$ into at most $2\lambda^3$
matchings by greedy edge colouring. In each matching contract
the vertex classes $A_i$ to form a multigraph on $q$ indices.
Whenever there are more than $2q$ edges, remove a loop, a parallel
pair or a cycle of length at most $2L+3$, as follows.
In a temporary copy in the simple case, successively deleting vertices of degree at
most two leaves a nonempty graph of minimum degree at least three.
If there is no such cycle, breadth-first search to depth $L+1$
yields a tree with at least $1+3(2^{L+1}-1)>q$ vertices. Only the selected short cycle is removed from the actual multigraph. While two of the removed closed trails of
length less than $\lambda$ share an index, merge them by traversing
one after the other from this index. The result is still a closed
trail, and its length is less than $2\lambda$. At termination each
matching has at most $q$ short trails. A trail specifies one list of
edges. Repeated indices are harmless, since the real edges are from
a matching. In total there are at most
$2q\lambda^3+Nu^{1/4}/\lambda$ lists and at most $4q\lambda^3$
unlisted edges of $H[X]$.

Second, for each $i$ and $w\in W$, pair as many edges of $H$
from $w$ to $A_i$ as possible, giving two-edge paths through $w$. The set $A_i$ lies
in a single $V_f$ by construction. Hence at each centre there are at
most $(19S+|B\cap A_i|)/2$ paths, by \eqref{hub:bound}. A path meets
at most $2(\lambda^3-1)$ others at its ends. By greedy colouring,
$(19S+|B\cap A_i|)/2+2\lambda^3$ groups of vertex-disjoint paths
suffice. Split each group into lists of at most $\lambda^4$ paths
in any cyclic order. A group of size $j$ gives at most
$1+j/\lambda^4$ lists. Since $19S/2\le\lambda^3$ and the $A_i$
are disjoint, the total number of these lists is at most
\[
       0.000011N+3q\lambda^3+Nu^{1/4}/(2\lambda^4).
\]

Third, the unpaired edges of $H$ between $W$ and $X$ form a simple bipartite graph between $W$
and the indices, retaining the original point of $A_i$ on each
edge. It has at most $4N/\lambda^2$ vertices. Apply the splitting
procedure with $d=8\lambda$. In a piece passing all tests take a
path of length $\lambda$ greedily by the minimum degree bound,
then join its ends avoiding its interior by a path of length at
most $r$. Remove the resulting cycle and test again. The procedure
terminates since each split decreases the potential and each
cycle removal decreases the edge count. At most
$512L\cdot8\lambda\cdot4N/\lambda^2=2^{14}NL/\lambda$ edges
are left. Each cycle gives a list of real two-edge paths through
successive vertices of $W$. Its indices are distinct, so two paths
can meet only at a prescribed join. There are at most
$Nu^{1/4}/\lambda$ such lists.

\paragraph{Routing the lists.}
Put $t=4\lambda^4$. In the three constructions $|Y|$ is at most
$4\lambda$, $3\lambda^4$ and $3(\lambda+r)/2$, respectively,
hence at most $t$. Within each list all request ends are distinct
after direct joins. For example, the third construction gives a cycle in the
bipartite graph of centres and indices. Each index is visited just
once. At that visit only the two ends to be joined can coincide, and
then no request is made. In the first two constructions disjointness
of the original paths gives the assertion directly.
Each request end lies in $X$ and uses a
different incident edge of $H$, so each vertex occurs as an end
at most $\lambda^3$ times overall.

Process the lists in turn. In each $R_i$ delete all edges used
by earlier lists and maintain a set of bad vertices, initially
empty and never decreasing. Before each list, on the remaining
good vertices test every cut with the same degree bound $128Ls$
but requiring only $sa/4$ edges. At any failure declare the
smaller side bad and repeat. If at least half the original
vertices are bad, declare the whole graph bad.

At every stage the number of bad vertices in an $R_i$ of original
order $m$ is at most $16f/s$, where $f$ edges of $R_i$ have
been used for routing. Indeed let $B$ of size $b$ be the union
of the smaller sides discarded up to this point, stopping just
before any declaration of the whole graph as bad. A witness in
the original cut of $B$ has at least $s\min(b,m-b)$ edges if
$b>0$. At most $sb/4$ of these are unused. To see this, group
the unused witness edges by the step at which their end in $B$
was declared bad. They crossed that failed cut and obeyed its
degree bound. Thus if $b<m/2$ we have $f\ge3sb/4$. On first
reaching half we have $b\le3m/4$, since the last step discarded
at most half the remaining vertices. Then
$f\ge sm/4-3sm/16=sm/16$, as required.

Discard a list if any of its request ends is bad in its assigned
graph. Otherwise join the requests in turn inside the corresponding
good graphs. Avoid all of $Y$ except the two ends being joined,
as well as all interiors used earlier in this list. This forbids
at most $(r+1)t\le s/8$ vertices, so the short path estimate
applies. Earlier paths in this list have both ends in $Y$ distinct
from the current ends, hence none of their edges can be reused.
The $R_i$ have disjoint edge sets, even when they share vertices.
The avoidance condition was imposed over the entire list, including
requests made in different $R_i$. Delete the used edges after
completing the list. Each successful
list gives a simple cycle. In a one-segment list the segment and
the joining path cannot be the same edge since $R$ and $H$
are edge-disjoint.

In total at most $Nr\lambda^3$ edges are used for routing.
Counting bad vertices with multiplicity over the graphs gives
at most $16Nr\lambda^3/s$ of them. Hence at most
$16Nr\lambda^6/s\le2Nrt^2/s$ lists are discarded.
The original paths of a list contain at most $|Y|$ edges in
total, since they are disjoint except at prescribed joins.
Discarded lists therefore leave at most $2Nrt^3/s$ edges.

\paragraph{Finishing the reservoir.}
In the unused part of $R$, remove cycles of length at least
$k=\lfloor u^{24}/4\rfloor$ until none remain. This uses at most
$2Nu^{20}/k$ cycles. By Lemma~\ref{const:dfs} with $b=1$, the remaining
edges can be partitioned into graphs of orders at most $3k\le u^{24}$
and total order at most $2N$. Our choice of $R$ leaves at most
$12\cdot10^{12}N$ edges in these graphs.

The cycle count divided by $N$ is at most
\[
   1.000022+0.000011+
   3.069/\lambda^2+15\lambda^3/s+2u^{1/4}/\lambda+
   u^{1/4}/(2\lambda^4)+2u^{20}/k<1.0001 .
\]
Apart from the $12\cdot10^{12}N$ edges in the reservoir, the remaining
edge count divided by $N$ is at most
\[
   3u^{1/4}/\lambda^2+12\lambda^3/s+
    2^{14}L/\lambda+2rt^3/s<1.
\]
Both estimates follow directly from $u\le\lambda\le2u$, $k\ge u^{24}/5$,
$s\ge u^{16}$, $L\le r\le u^{1/4}$ and $u>2^{16000}$.
\end{proof}

\subsection{A set with many vertices of small outside degree}

To apply Lemma~\ref{fastpower} repeatedly we need a subgraph
from which we can delete many vertices after finding the packing.
Following Kim~\cite{Kim}, call $G$ \emph{light} if, for every real
$b\ge1$, each cycle of $G$ contains fewer than $b^{3/2}$ vertices
of degree at most $b$ in $G$.

Kim~\cite[Theorem~1.3]{Kim} proved that a light graph of sufficiently
large minimum degree has a nonempty vertex set $S$ with
$\delta(G[S])\ge |S|^{1/1000}$ such that at least $|S|/12$ vertices
of $S$ have at most two neighbours outside $S$. In the next lemma
we allow a smaller exponent and up to $10^4$ outside neighbours.
This lets us delete at least $|S|/1.145$ vertices at each application.

\begin{lemma}\label{const:light}
If $G$ is light and $\delta=\delta(G)\ge2^{10^{15}}$, there is a
nonempty set $S$ with $\delta(G[S])\ge |S|^{10^{-12}}$ in which at
least $|S|/1.145$ vertices have at most $10^4$ neighbours outside $S$.
\end{lemma}

\begin{proof}
We modify the degree intervals of \cite[Sections~4 and 5]{Kim}.
We use the following form of his counting observation twice. For disjoint sets $X,P$ in a graph
of order $n$, assume every cycle meets $X$ in at most $t$ vertices,
every vertex of $P$ has degree at least $d\ge1000t$, and each vertex
of $X$ has two designated distinct neighbours in $P$. If each vertex
of $P$ is designated at most $q$ times, for real $t,q\ge1$, then
\begin{equation}\label{const:designated}
                         |X|\le2000tqn/d .
\end{equation}

For completeness we prove \eqref{const:designated}. Choose greedily a vertex-disjoint subfamily of the designated three-vertex paths, each with centre in $X$. It has size at least $|X|/(2q)$, since each choice excludes at most $2q$ paths, counting itself. Colour each vertex red or blue independently with equal probability. Keep paths whose three vertices are red and whose ends each have at least $d/4$ blue neighbours. Conditional on the three colours, an end has at least $\lceil d\rceil-2$ neighbours with independent colours. A binomial lower tail bound and $d\ge1000$ give failure probability below $1/4$ per end. Thus some colouring keeps at least $|X|/(32q)$ paths.

Delete any blue vertex adjacent to ends of at most $3t$ currently kept paths, and discard any path with an end having fewer than $d/8$ remaining blue neighbours. Repeat both operations as long as possible. Each discarded path accounts for more than $d/8$ earlier deletions of distinct blue neighbours at one end. Counting incidences between deleted blue vertices and paths at the times of deletion shows that at most $24tn/d$ paths are discarded.

If some path remains, take a longest simple chain starting and ending in blue vertices, alternating blue vertices with whole retained red paths, traversed in either direction. A chain exists because each end of a retained path has at least $d/8$ blue neighbours. The last blue vertex sees ends of more than $3t$ retained paths. It cannot see an end of a path earlier than the last $\lfloor t\rfloor+1$ paths of the chain, since closing at that end gives a simple cycle containing at least $\lfloor t\rfloor+1$ later centres in $X$. Thus it sees an end of an unused path. The opposite end of that path has at least $d/8>\lfloor t\rfloor+1$ blue neighbours. A neighbour off the chain extends it. Otherwise a neighbour earlier than the last $\lfloor t\rfloor+1$ blue vertices closes a cycle with more than $t$ centres. Both are impossible. Consequently $|X|\le768tqn/d$, which implies \eqref{const:designated}.

\paragraph{Neighbours of much smaller degree.}
Write $n=|V(G)|$ and put $p=2.51$. For $D\ge2^{10^{15}}$ and an
integer $r\ge2$, let $Y$ consist of vertices $y$ of degree at least
$D$ having at least $r$ neighbours $z$ with $d(z)\le d(y)^{1/p}$.
We claim
\begin{equation}\label{const:down}
                        |Y|\le(1/r+D^{-1/300})n .
\end{equation}
Each such $y$ chooses $r$ of these neighbours. For $b=2^j$, $j\ge0$,
consider the vertices of degrees in $(b/2,b]$ chosen at least twice.
Designate two of their choosers at each. These choosers have degrees
at least $D_b=\max\{D,(b/2)^p\}$, with
\[
 D_b/b^{3/2}\ge D^{1-3/(2p)}/2^{3/2}>1000 .
\]
In particular the two sets are disjoint. Each chooser is designated
at most $r$ times. By lightness and \eqref{const:designated} at most
$2000b^{3/2}rn/D_b$ vertices of this class are chosen at least twice.
Each can be chosen at most $b$ times, giving
\[
 r|Y|\le n+2000rn\sum_b b^{5/2}/D_b .
\]
For $b\le2D^{1/p}$ the sum is at most $7D^{-1/251}$ by summing
backwards with ratio $2^{-5/2}$. The remaining sum is at most
$820D^{-1/251}$, since its first term is at most
$2^{5/2}D^{-1/251}$ and the ratio is $2^{-0.01}$. As
$2000\cdot827\le D^{1/251-1/300}$, this proves \eqref{const:down}.

\paragraph{Choosing a degree interval.}
Set $r=10^4$ and call a vertex good if it has at most $r-1$ neighbours
of degree at most its own degree to the power $1/p$. By
\eqref{const:down} at least a fraction $1-10^{-4}-\delta^{-1/300}$
are good. Put
\[
 \gamma=(4/5)^{120},\qquad \beta=(4/5)^{111},\qquad \xi=(4/5)^6.
\]
For $\sigma\in\{0,\ldots,119\}$ set
$a_j=\delta^{(5/4)^{\sigma+120j}}$, $j\ge0$. Partition the vertices
by degree into $L_0$ for $[\delta,a_0]$ and $L_j$ for
$(a_{j-1},a_j]$, $j\ge1$. In $L_j$ let $A_j$ consist of the good
vertices with degrees in $(a_j^\beta,a_j^\xi]$. Across all 120
partitions each good vertex occurs 105 times in these sets. Indeed,
for $v$ with $z=\log_{5/4}\log_\delta d(v)$ the admissible integers
$\sigma+120j$ are those in $[z+6,z+111)$, and
$a_{j-1}=a_j^\gamma<a_j^\beta$ for $j\ge1$.

Among the $120$ partitions choose one that maximises $\sum_j|A_j|$ and discard all classes
with $|L_j|<n/(1000\log a_j)$. Their total size is at most
$2n/(1000\log\delta)$ by a geometric sum. Since
\[
  (105/120)(1-10^{-4}-\delta^{-1/300})-2/(1000\log\delta)>0.8748,
\]
some remaining class, denoted by $L,A,a$ in place of $L_j,A_j,a_j$,
satisfies
\[
           \lambda=|L|\ge n/(1000\log a),\qquad |A|\ge0.8748\lambda .
\]
Put $\varepsilon=10^{-12}$, $d_0=a^{\beta/p}$, $d_1=a^{1/p}$ and $\tau=a^{2\varepsilon}$.
Direct substitution gives $2\varepsilon<\gamma$ and
\[
 \min\{\beta/p-4\varepsilon,\ \beta/p-\gamma-2\varepsilon,\
                         1/p-3\xi/2-2\varepsilon\}>\varepsilon .
\]
For the set $I$ of vertices of degrees in $[d_0,d_1]$ we have
$A\subseteq I\subseteq L$, and each vertex of $A$ has at most
$r-1$ neighbours of degree below $d_0$. We use
\[
                 h=(\log a)a^{-\varepsilon}\le10^{15}\,2^{-1000}<10^{-12},
\]
since $z2^{-\varepsilon z}$ decreases for $z\ge10^{15}$.

\paragraph{Separators and deletion.}
Let $U$ be the vertices of degree greater than $a$ with at least
$\tau$ neighbours in $I$. Each such neighbour has degree at most
$a^{1/p}$. Thus \eqref{const:down} with $D=a$ and
$r$ there replaced by $\lceil\tau\rceil$ gives $|U|\le2000h\lambda$.
Let $F$ be $G[L\cup U]$ with edges inside $U$ deleted. Each vertex
outside $F$ has degree at most $a^\gamma$ or has fewer than $\tau$
neighbours in $I$. Thus at most $1000a^\gamma\lambda\log a$ edges
go from $I$ to the outside of $F$.

As the vertices of $F$ of $G$-degree above $a$ are independent,
every cycle in $F$ has length less than $k=2a^{3/2}$ by lightness.
Use the depth-first grouping from Lemma~\ref{const:dfs} with group threshold $m=\lceil a^{1.51}\rceil$ and ancestor bound $k$. In detail, at a deepest vertex with at least $m$ remaining descendants take whole child subtrees until at least $m$ and fewer than $2m$ vertices have been taken. Each full group has at most $k$ external neighbours still present, since a non-tree edge to an ancestor at distance $j$ gives a cycle of length $j+1<k$. Take the last group of size below $m$ with empty external set. Call the groups $D_i$ and these later neighbours $P_i$. Let $P=\bigcup_i P_i$, $R_i=D_i\setminus P$, $S_i=(D_i\cap P)\cup P_i$. Then $N_F(R_i)\subseteq S_i$, since a neighbour in an earlier group would put the vertex of $R_i$ in $P$. Also $|P|\le\sum_i|P_i|\le k|V(F)|/m$. Empty groups may be omitted. Writing $F_i=F[R_i\cup S_i]$ and using $|V(F)|\le(1+2000h)\lambda$, we obtain
\begin{align*}
 |V(F_i)|&<2m+2k\le a^{1.6},\\
 \sum_i|S_i|&\le 2k|V(F)|/m\le8a^{-0.01}\lambda,\\
 \left|V(F)\setminus\bigcup_iR_i\right|
 &\le k|V(F)|/m\le4a^{-0.01}\lambda .
\end{align*}
In particular $\sum_i|V(F_i)|\le(1+2008h)\lambda$.

In each $F_i$ repeatedly delete a vertex of current degree below
$\tau$, writing $V_i$ for the surviving vertices and $B_i$ for those
deleted. Each deleted vertex has fewer than $\tau$ neighbours in
$V_i$ in this graph, and there are at most $\tau|B_i|$ edges
meeting $B_i$, by charging each to the first end deleted.
Put $Q_i=I\cap R_i\cap B_i$. All edges from $Q_i$ to $L\cup U$
belong to $F_i$. Summing degrees, using disjointness of the $Q_i$
for the edges leaving $F$, gives
\[
 \frac{\tau\sum_i |Q_i|}{\lambda}
 \le \frac{4\tau^2+1000\tau a^\gamma\log a}{d_0}
 \le1004h .
\]

\paragraph{Controlling the outside degree.}
Let $C$ consist of the vertices in $A\cap R_i\cap V_i$, over all
$i$, which lie in no separator $S_j$ and have no neighbour in
$B_i\cap(S_i\cup I)$. Edges from such candidate vertices to deleted
vertices of the same piece are present in $F_i$, since $A\subseteq L$.
Also $B_i\cap(S_i\cup I)\subseteq S_i\cup Q_i$. The deletion bounds
therefore give
\[
 |A\setminus C|\le4a^{-0.01}\lambda+
 (1+\tau)\sum_i(|S_i|+|Q_i|)\le2028h\lambda .
\]
Let $P^*$ consist of the vertices of degree greater than $a$ outside
$U$, together with all vertices in $R_i\cap B_i$ of degree above
$d_1$. In the first group each vertex has fewer than $\tau$ neighbours
in $I$. In the second group every neighbour in $C$ must belong to
the same $R_i$, since it belongs to no separator and the edge is
present in $F$. It thus lies in $V_i$. Consequently each vertex of
$P^*$ has fewer than $\tau$ neighbours in $C$. Apply
\eqref{const:designated} to vertices of $C$ with at least two
neighbours in $P^*$, designating two of them. We may take
$t=a^{3\xi/2}$ by lightness, $q=\tau$ and $d=d_1\ge1000t$.
At most $2000t\tau n/d_1\le2\cdot10^6h\lambda$ vertices are lost
by excluding all these vertices of $C$. The remaining set $C'$
has size at least $(0.8748-3\cdot10^6 h)\lambda\ge0.8747\lambda$.

For $x\in C'\cap R_i$, any neighbour outside $V_i$ of degree at
least $d_0$ must be in $P^*$. Indeed, otherwise its degree places it
in $L\cup U$, so it is in $B_i$. By the definition of $C$ it
belongs to neither $S_i$ nor $I$. Hence it lies in $R_i\cap B_i$
and its degree exceeds $d_1$, a contradiction. Thus $x$ has at most
$(r-1)+1=r$ neighbours outside $V_i$. Since
$|C'|\ge\sum_i|V(F_i)|/1.145$, some $i$ satisfies
$|C'\cap R_i|\ge |V(F_i)|/1.145>0$. Take $S=V_i$.
The deletion rule gives $\delta(G[S])\ge\tau\ge |S|^{10^{-12}}$
by $|V(F_i)|\le a^{1.6}$. This proves the lemma.
\end{proof}

\section{Packing with unequal vertex classes}\label{mainpack}

We partition the vertices of each large piece into three classes
$U_1,U_2,U_3$. At step $i$ we close paths outside $U_i$ by joining
their ends through $U_i$. The unused edges within $U_1$ and $U_2$
are available for forming paths at later steps. Only for $U_3$
do we have to treat the entire remaining internal graph recursively.
We therefore choose $U_3$ as small as possible subject to the
conditions needed to join the paths. For this we bound both the
number of edges and the maximum degree of a bipartite subgraph
across each relevant cut after sampling.

\begin{lemma}\label{newpack}
For each row of the following table and every simple graph of order
$1\le n\le 2^L$, there is a packing of $D_{\rm cyc}$ cycles leaving
$I$ edges uncovered such that the bound in the last column holds.
\[
\begin{array}{c|rccc|l}
 &L&s&P&p_0&\text{bound}\\ \hline
 {\rm A}&10^{18}+26&2^{162}&2^{67}&.01&
 D_{\rm cyc}\le1.014n,\quad I\le 2^{221}n\\
 {\rm B}&245&2^{36}&820&.14&
 571D_{\rm cyc}+ I/2^{36}\le820n
\end{array}
\]
\end{lemma}

\begin{proof}
Fix the row and induct on $n$. All recursive calls use the same
parameters. Set $w=Ps$. A piece of order at most $4s$ is left
unused, at a cost of at most $2s$ edges per vertex. In larger pieces
require every cut of smaller order $a>0$ to contain a bipartite
subgraph with exactly $sa$ edges and maximum degree at most $w$.
We call such a subgraph a witness.

\paragraph{Splitting at failed cuts.}
If the test fails, a set $W$ of vertices and a set $I_0$ of crossing
edges satisfy
\[
 w|W|+|I_0|<sa,\qquad
 \text{every crossing edge outside $I_0$ meets $W$.}
\]
Indeed, orient the cut from left to right, with capacity one on
each edge. Give the arcs from a source to the left and from the
right to a sink capacity $w$ each. An integral flow of value $sa$
would be a witness. A minimum cut gives the asserted sets.
Set aside $I_0$, copy each member of $W$ to the opposite side, and
assign each remaining edge to just one side containing both ends.
Both orders decrease since $|W|<a/P$.

Let $W_0$ be the total number of copies and $I_c$ the total number of
edges set aside in this splitting phase of the current call. Put
\[
 T=5.01\cdot10^{17}\ \text{in A},\qquad T=106\ \text{in B}.
\]
Then
\begin{equation}\label{splitcost}
       (P-T)W_0+I_c/s\le Tn .
\end{equation}
To see this, put $f(t)=t\max\{0,\ln(t/s)\}$. Before copies are made
a split at order $t>4s$ decreases the sum of $f$ by at least $a\ln4$.
If $a<s$, use $f(t)-f(t-a)\ge a\ln(t/s)$. Otherwise apply concavity
of binary entropy on $[0,1/2]$ and its values at the endpoints.
The slope of $f$ is at most $1+\ln(2^L/s)\le T\ln4$.
The increase due to copies is therefore at most $T|W|\ln4$
at a split. Summing proves \eqref{splitcost}. The final orders
sum to $n+W_0$.

\subsection*{Sampling and the degree bound on a witness}
Fix a final piece $G$ of order $m>4s$. Fix one witness for each cut
and set $D_x=\min\{w,d_G(x)\}\ge s$. Put $\ell=\ln m$.
Take $|U_3|=\lfloor p_0m\rfloor$ and divide the other $m-|U_3|$
vertices as equally as possible between classes $U_1,U_2$.
In each class $U$, use its actual proportion $p=|U|/m$, and set
$D=.98ps$. Proportions differ from their nominal values by less
than $10^{-5}$.

For each integer $.87ps\le y\le m$ and ordered sequence $R$ of
$t=\lceil72y/(ps)\rceil$ vertices with repetitions permitted, form
all candidates
\[
 X=X(R,\xi)=\{x:d_G(x,R)\ge \xi pD_x t/y\},\qquad 0\le\xi\le.58.
\]
There are at most $m+1$ candidates per sequence since they are nested.
We impose the following requirements simultaneously.
\begin{enumerate}
\item $d_G(x,U)\ge.98pD_x$ for every $x$.
\item If $T'$ is $X$ or its complement and $|T'|\ge.6y$, then
 $|T'\cap U|\le1.08p|T'|$.
\item If $u=\min\{|X|,m-|X|\}\ge.58y/p$, the witness for this cut
 contains a subgraph on $U$ of at least $.808p^2su$ edges with
 degree at most $1.12pD_x$ at every $x$.
\end{enumerate}

First colour vertices independently with the prescribed proportions.
For $\phi(a,b)=b-a+a\ln(a/b)$, the appropriate Chernoff tail at
$a$ for mean $b$ is at most $\exp(-\phi(a,b))$. This applies to
binomial and hypergeometric variables by exponential Markov and the
elementary symmetric means inequality. For independent Bernoulli
variables with weights at most $b_0$, the lower tail at a fraction
$\alpha$ of mean $\mu$ is at most $\exp(-\phi(\alpha,1)\mu/b_0)$,
by convexity of the exponential on the unit interval after scaling.
The first two requirements have individual failure probabilities
at most $\exp(-.0002ps)$ and $\exp(-.0018py)$.

For the third, write $e=su$. First sample the right vertices of
the witness, retaining at least $.92pe$ incident edges except with
probability $\exp(-.00328pe/w)$. Trim the degree at each left
vertex $x$ to at most $\lfloor1.12pD_x\rfloor$, using a fixed edge order
before exposing any left vertex. We show below
that this costs at most $.02pe$ edges with high probability.
Fix any outcome of the first stage satisfying these two bounds.
Independently sample the left vertices.
The corresponding weights are at most $1.12pw$. At least
$.92p\cdot.90pe$ edges survive except with probability
$\exp(-.00263pe/w)$, since $.90\phi(.92,1)/1.12>.00263$.
Trim on the right at the same thresholds, losing at most $.02p^2e$
edges. The resulting lower bound is $.808p^2e$.

Here is the tail estimate for the two trimming steps. At an affected
vertex let $Z_x$ be the positive part of the sampled degree minus
$\lfloor1.12pD_x\rfloor$. Its sampled degree is binomial with at most
$D_x$ trials, conditional on the first stage for the second trim.
As $\exp(.2)-1-.224<-.0025$,
\[
 \mathbb E\exp(.2 Z_x)\le1+\exp(.2-.0025pD_x).
\]
Each independent colour indicator enters at most $b_0$ variables,
where $b_0=w$ in the first trim and $b_0=1.12pw$ in the second.
Consequently
\[
 \mathbb E\exp\big(.2\textstyle\sum_x Z_x/b_0\big)
 \le \prod_x(\mathbb E\exp(.2Z_x))^{1/b_0}
 \le \exp\big(m\exp(.2-.0025ps)/b_0\big).
\]
Indeed, integrate one indicator at a time, applying H\"older with
exponent $b_0$ to the factors depending on it, filling any slack
by a constant factor. Iterating gives the displayed bound.
Here $m\exp(.2-.0025ps)<1$, and $p^2e>10^6$. Markov's inequality
gives failure probabilities at most $\exp(-.0035pe/w)$ for both
specified losses, using $.004/1.12>.0035$. Thus the third test
fails with probability at most $4\exp(-.00152y/P)$.

The logarithm of the candidate count at each $y$ satisfies
\[
 t\ell+\ln(m+1)\le76\ell y/(ps)\le .00112y/P .
\]
The two inequalities follow from $y\ge.87ps$ and the parameter table.
Conditioning on the three class sizes costs at most $(m+1)^2$,
since the specified integer sizes give a mode of the multinomial
distribution with these probabilities. With $p_*$ equal to $.00999$
or $.13999$, respectively, the failure probability is at most
\[
 (m+1)^2\left(3m\exp(-.0002p_*s)+
    18m\exp(-.0004\cdot.87p_*s/P)\right)<1/100 .
\]
For example the second exponent in absolute value exceeds
$4000$ in B and $10^{22}$ in A, whereas $\ell\le170$ and
$\ell\le 6.932\cdot10^{17}$ respectively. We impose one further
condition below.

\subsection*{Expansion after internal edges have been used}
Let $F\subseteq E(G[U])$ and $H=G[U]-F$. All balls below are closed
and taken in $H$. For $A\subseteq U$ of size $0<a\le|U|/2$ write
$Y=N^1(A)$, $Z=N^2(A)$, $y=|Y|$, $\Delta=|Z|-a$ and
$Q=\sum_{x\in Z}d_F(x)$. We claim
\begin{equation}\label{grow}
          P\Delta+6.8Q/(ps)\ge.65a .
\end{equation}
Suppose this fails. Some vertex in $A$ has lost at most $Q/a$
edges, so $y\ge(.98-.65/6.8)ps>.87ps$.

Choose $R$ uniformly from $Y$ with replacement and take one independent
uniform threshold $\xi\in[0,.58]$, common to all vertices. There is
a candidate with
\[
 E=\sum_{x\in A\setminus X}D_x+
       \sum_{x\in (U\setminus Z)\cap X}D_x
       \le .003sa+3.45Q/p .
\]
Indeed, for $x\in A$ put $V=d_G(x,R)$ and $b_x=td_F(x)/y$.
Then $\mathbb EV+b_x\ge.98pD_xt/y$. The lower tail estimate holds
for $V+b_x$ because for $\lambda>0$ its negative exponential
moment is at most $\exp((\exp(-\lambda)-1)(\mathbb EV+b_x))$.
Consequently
\[
 \Pr(V+b_x<.58pD_xt/y)
 \le\exp(-72\phi(.58,.98)D_x/s).
\]
After multiplication by $D_x$ this costs less than $.003s$.
Replacing $V+b_x$ by $V$ changes the probability of inclusion by
at most $b_xy/(.58pD_xt)$ by uniformity of the threshold.
For $x\in U\setminus Z$, the expected weighted cost of inclusion
is at most $d_G(x,Y)/(.58p)$. All these edges belong to $F$ and
are counted at $Y$. Summing the two errors gives the claim since
$2/.58<3.45$.

Each side of the cut defined by $X$ has at least $a-\Delta-E/s$
members of $U$, counting $A\cap X$ on one side and
$(U\setminus Z)\setminus X$ on the other. This is greater than
$.666a$ under the assumed failure, and $y\le(1+.65/P)a$.
Thus both sides have size at least $.6y$ and the second sampling
property gives $u\ge(a-\Delta-E/s)/(1.08p)>.58y/p$.
Every retained witness edge either meets $Z\setminus A$, meets a
vertex counted in $E$, or is a deleted edge with an end in $A$.
This follows since no edge of $H$ joins $A$ to $U\setminus Z$.
The degree bound now yields
\[
 \frac{.808p}{1.08}(a-\Delta-E/s)
       \le 1.12p(Ps\Delta+E)/s+Q/s .
\]
Put $\alpha=.808/(1.08\cdot1.12)=505/756$. Dividing by $1.12p$
and substituting the bound on $E$ gives
\[
 (\alpha-.003(1+\alpha))a\le (P+\alpha)\Delta+
 \left(3.45(1+\alpha)+1/1.12\right)Q/(ps).
\]
The coefficient on the left exceeds $.662$ and that of $Q/(ps)$
is less than $6.65$. Thus $.662a\le(P+.669)\Delta+6.65Q/(ps)$,
contrary to the failure of \eqref{grow} as $P\ge820$.

\paragraph{A deterministic bound on small balls.}
Put $M=|U|$ and
\[
 \eta=.65/P,\qquad r=2\lceil\ell/\ln(1+\eta/2)\rceil+2,\qquad
 K=\frac{4\cdot6.8}{.65ps}.
\]
When $K|F|\le M/4$, at most $K|F|$ vertices have an $r$-ball of
size at most $M/2$. To see this, take a largest $W\subseteq U$
of size at most $M/2$ with $|N^2(W)|\le(1+\eta/2)|W|$.
The empty set is allowed. By \eqref{grow} and $Q\le2|F|$,
$|W|\le K|F|$. Starting outside $W$, consider a ball $A$ of even
radius. When $|A|\le M/4$, maximality applied to $A\cup W$ gives
\[
 |N^2(A)\setminus W|
 \ge |N^2(A\cup W)|-|N^2(W)|>(1+\eta/2)|A\setminus W|.
\]
For $M/4\le|A|\le M/2$, \eqref{grow} directly gives
$|N^2(A)|\ge(1+\eta/2)|A|$. Thus until half the class is
exceeded, the lower bound grows geometrically, first outside $W$
and then on the full ball. This proves the assertion.

\paragraph{Choosing edges to the classes.}
Here and below $D$ depends on the class. We have $D\ge10000\ell^2/p$.
We impose an additional condition on the same random partition.
For each integer $0.35D\le b\le m$ and ordered sequence $R$ of
$r_b=\lceil32b\ell/D\rceil$ vertices of $G$, counting with multiplicity,
put
\[
 Y(R)=\{x:d_G(x,R)\ge0.2Dr_b/b\}.
\]
If $|Y(R)|\ge b$, require $|Y(R)\cap U|\ge .9p|Y(R)|$.
For a fixed class and candidate the hypergeometric lower tail is at
most $\exp(-.005pb)$. Since $r_b\ell\le33b\ell^2/D\le.0033pb$,
summing over $b$ and classes costs at most
$3m\exp(-.0017\cdot.35\cdot.98p_*^2s)<1/100$.
Fix a partition satisfying all four tests.
Put $k=\lceil5000\ell\rceil$. We may reserve $k$ distinct edges
from each $x\notin U$ to $U$, with reservations disjoint across all
three classes, so that for every nonempty $X\subseteq U$ fewer than
$|X|/32$ outside vertices with $d_G(x,X)<0.35D$ have fewer than
$k/20$ reserved edges to $U\setminus X$. For $X=\varnothing$
there are no exceptions. Indeed orient the edges between classes
independently and fairly. With positive probability all the required
outdegrees are at least $0.45D$, by the union bound
$2m\exp(-.98p_*s/400)<1$. Fix such an orientation and choose independently
a uniform $k$-set of outgoing edges for each vertex and target class.
For fixed $X$ and $x$ as above the mean number of chosen edges going
outside $X$ is at least $2k/9$, giving failure probability at most
$\exp(-0.09k)$. For $b=|X|\ge1$ put $j=\lceil b/32\rceil$.
The probability of any failure is at most
\[
   3\sum_{b=1}^m m^{b+j}\exp(-0.09kj)
      \le 3\sum_{b=1}^m m^{-3b/8}<1.
\]

\paragraph{Trimming paths.}
For each $U$ set $a_p=1/(.9p)-1$ and
\[
 \theta_p=2(r+1)\left((a_p+1/32)K+10a_p/D\right)+40/k .
\]
Here are bounds rounded upwards. The second column gives a lower
bound on $p$ for the listed classes.
\[
\begin{array}{c|c|r|c|c|c}
 &p_{\min}&r&K&K(r+1)(1-p)/p&\theta_p\\ \hline
 {\rm A,\ all}&.00999&6.30\cdot10^{38}&7.17\cdot10^{-46}&.00005&.00020\\
 {\rm B},\ U_3&.13999&857130&4.351\cdot10^{-9}&.023&.065\\
 {\rm B},\ U_1,U_2&.42999&857130&1.417\cdot10^{-9}&.0017&.0052
\end{array}
\]
These follow by substitution with $\ln(4s)<\ell\le L\ln2$,
using the upper limit for $r$ and the lower limit for $k$.
For $t\le(1-p)m/2$ paths, each join uses at most $2(r+1)$
internal edges. Thus throughout the process $K|F|\le M/4$ by
the penultimate column. Let $B_j$ consist of the vertices whose
closed $j$-ball in $H$ has size at most $M/2$. We have
$|B_{r+1}|\le |B_r|\le K|F|$.
Given these $t$ edge-disjoint paths on the complement of $U$, process them
in turn. Initially $F$ is empty. Say an outside vertex is available
if some unused reserved edge from it leads to a vertex outside
$B_{r+1}$. On each path take the first and last available vertices.
If these are distinct, join them through $U$ using two reserved edges
and at most $2(r+1)$ edges of $H$. This is possible as the two
corresponding balls in $H$ meet. Coincident representatives allow an
internal path of length zero. The joined segment gives one simple
cycle. Add its edges inside $U$ to $F$ and mark its reserved edges
used. A path with at most one available vertex contributes no cycle.

Availability never increases, since deleting edges only decreases
balls. Thus apart from at most two edges per original path, every
edge on the discarded prefixes and suffixes, or on a path not used
at all, lies in the subgraph induced by the final unavailable set
$T\subseteq V(G)\setminus U$. We claim $|T|\le\theta_p t$.

Indeed let $X=B_{r+1}$, $b=|X|$ and $f=|F|$ at the end. Among the
vertices of $T$ with fewer than $0.35D$ neighbours in $X$, at most
$b/32$ are exceptional for our reservations and at most $40t/k$
others can have used up $k/20$ or more reserved edges.
If $b\ge0.35D$, choose $R$ by sampling $r_b$ vertices independently
and uniformly from $X$. There is a choice with
\[
  \{x:d_G(x,X)\ge0.35D\}\subseteq Y(R)
       \subseteq\{x:d_G(x,X)>0.1D\}.
\]
Indeed $\min\{\phi(0.2,0.35),\phi(0.2,0.1)\}>0.038$ in the
Chernoff bound, giving probability less than $m^{-1.216}$ of
misclassifying any given vertex. Every neighbour of $X$ in $H$
belongs to $B_r$, since its $r$-ball lies in an $(r+1)$-ball
about a vertex of $X$. Thus each vertex of $(Y(R)\cap U)\setminus B_r$
is incident with more than $0.1D$ edges of $F$ going to $X$.
Counting each such edge once gives
\[
         |Y(R)\cap U|\le Kf+10f/D.
\]
The sampling condition implies $|Y(R)\setminus U|\le a_p(K+10/D)f$,
also true if $|Y(R)|<b$. For $b<0.35D$ there are no vertices
to classify. Adding these estimates and using $f\le2(r+1)t$
proves the claim.

\paragraph{Counting cycles and uncovered edges.}
Keep the $2km$ reserved edges out of every path decomposition.
Use the path observation on the following graphs, joining the paths
in step $i$ through $U_i$ by the trimming procedure.
At the first step use only edges between classes two and three.
At the second step use edges between classes one and three and
the remaining internal edges of class one. At the last step use
edges between classes one and two and the remaining internal edges
of class two. In this description remove every original path from
the working graph as soon as it is processed, retaining discarded
parts separately. Thus the joining class still has its entire
internal graph whenever it is needed. Each path decomposition on
the complement of a class $U$ uses at most $(m-|U|)/2$ paths and
leaves at most $m-|U|$ exceptional edges.

There are at most $m$ original paths in total and hence at most $m$ cycles, since $\sum_U(m-|U|)/2=m$. Reserving all unused connecting edges between classes for
the final remainder, and including the exceptional edges and the
boundaries of discarded portions, leaves at most $(2k+4)m$ edges
apart from the remaining internal graph on $U_3$ and the discarded
parts on the three respective unavailable sets. These four graphs
are edge-disjoint and have total order at most $\sigma m$, where
\[
  p_0+\sum_{U}\frac{1-p}{2}\theta_p\le
  \sigma=\begin{cases}.0102&\text{in A},\\ .1715&\text{in B}.\end{cases}
\]
Indeed in B the left side is at most
$.14+.430005\cdot.065+.57001\cdot.0052$.

\paragraph{Completing the induction.}
Omit empty graphs. Each recursive call now has order smaller than $n$.
The small pieces cost at most $2s$ unused edges per vertex. The
large ones cost at most one cycle and $2k+4\le2s$ unused edges per
vertex outside the recursive calls. In A put $R=P/(P-T)$, so
$n+W_0\le Rn$ and $I_c/s\le Tn$ by \eqref{splitcost}.
The two bounds follow from
\[
 R(1+1.014\sigma)<1.014,\qquad
 T+R(2+2^{59}\sigma)<2^{59},\qquad s2^{59}=2^{221}.
\]
In B we must use the same packing for both terms. Induction gives
\[
 571D_{\rm cyc}+I/s\le I_c/s+(571+2+820\sigma)(n+W_0).
\]
The coefficient is $713.63<714=P-T$, so \eqref{splitcost} bounds
the right side by $820n$. This proves the lemma.
\end{proof}

\section{A weighted estimate for smaller pieces}\label{msection}
For smaller pieces we use the sparse cut argument of Conlon, Fox
and Sudakov~\cite{CFS}. When we find a sparse cut, we set aside its
edges and apply induction to the two sides. No vertex is duplicated.
We give each cycle weight one and each uncovered edge weight
$\lambda$. We keep $\lambda$ fixed throughout the induction, so the
parameter $\lambda\sqrt m$ decreases with the order $m$ of the piece.

Set $h_0(y)=6.2\sqrt y+11y$ and, for $0<y\le.009$, define
\[
 h(y)=\max_{i\ge0}\left\{h_0(y2^{-i/2})+
                        18y\sum_{j=0}^{i-1}2^{-j/2}\right\}.
\]
Write $A_0=6.2(2-2^{3/4})$, $B_0=11(2-\sqrt2)$,
$y_0=(A_0/(36-B_0))^2$ and
$S=S(y)=\max\{36,A_0/\sqrt y+B_0\}$. The difference between
the $i$th and $(i+1)$st expressions in the maximum equals
\[
 \tfrac12 z(A_0/\sqrt z+B_0-36),\qquad z=y2^{-i/2}.
\]
Thus $h=h_0$ up to $y_0$, and $h(y)=18y+h(y/\sqrt2)$ above it.
Since $.00445<y_0<.00446$, the maximum is attained by $i\le3$.
In particular
\begin{equation}\label{hcost}
 2(h(y)-h(y/\sqrt2))=yS,\qquad
 h(y\sqrt p)\le p^{1/4}h(y)\quad(0<p\le1).
\end{equation}

\begin{lemma}\label{const:medium}
Let $1\le m\le2^{61}$, $\lambda>0$ and $y=\lambda\sqrt m\le.009$.
Every simple graph of order $m$ has a packing with
\[
                D_{\rm cyc}+\lambda I\le m(1+h(y)).
\]
\end{lemma}
\begin{proof}
We use induction. When $\sqrt m\le2\mathrm e^2(6.2/\sqrt y+11)$,
remove a longest cycle up to $m$ times. If a forest remains,
$\lambda I\le\lambda m\le mh(y)$ suffices. Otherwise each step
multiplies the edge count by at most $1-2/(m-1)$ by the
circumference theorem, so
$\lambda I/m\le y\sqrt m/(2\mathrm e^2)\le h_0(y)$.

We may therefore assume $\sqrt m>1120$. Set
\[
 s=S\sqrt m,\qquad p_0=12/S,\qquad
 g=\sqrt{3(1-p_0)},\qquad q_0=2g+.004,\qquad q=\lceil q_0\sqrt m\rceil .
\]
We have $p_0\le1/3$ and $p_0\sqrt m>360$. If $S=36$ this follows from $\sqrt m>1120$.
Otherwise $B_0\sqrt y\le B_0\sqrt{y_0}<.431$ and the strict reverse
of the greedy threshold gives
$p_0\sqrt m>12\cdot 2\mathrm e^2\cdot6.2/(A_0+.431)>450$.

If a cut with smaller order $a$ has fewer than $sa$ edges, set
them aside and use induction on both sides. In fact
$F(u)=u h(y\sqrt u)$ is convex on $[0,1]$, being the maximum of
nonnegative combinations of $u^{5/4},u^{3/2}$, with $F(0)=0$.
Hence $F(1)-F(u)-F(1-u)$ is concave and vanishes at zero.
At $u=a/m\le1/2$, it is at least
$2u(h(y)-h(y/\sqrt2))=uyS$ by \eqref{hcost}.
Multiplication by $m$ pays exactly $\lambda sa$.
Assume henceforth that every cut has at least $s$ times its
smaller order in edges.

\paragraph{Finding three vertex sets.}
Fix $|U_3|=\lfloor p_0m\rfloor$ and let $|U_1|$ and $|U_2|$ be
the floor and ceiling of $(m-|U_3|)/2$, respectively. Take a uniform
ordered partition with these sizes. We seek the following properties for every class $U$,
where $p=|U|/m$ and $D=ps$.
\begin{enumerate}
\item Every vertex has at least $0.95D$ neighbours in $U$.
\item For any disjoint nonempty $A,B\subseteq U$, some vertex of one
set has at least $q$ neighbours in $U$ outside its own set.
\end{enumerate}
The class proportions satisfy $p\ge p_0-1/m$, $p\le.50001$,
so $D\ge11.99\sqrt m$. Fix $\varepsilon=.012$, and take the
row containing $p_0$ in the table, either row at a common endpoint.
Put $\gamma=\min\{\phi(\tau,H),\phi(\tau,.95-H)\}$ and
$\zeta=\phi(H+\varepsilon,.975)$. The last two columns are lower
bounds on $\gamma$ and on $\zeta-Jp_{\max}/(\mathrm e\,11.99^2)$,
where $p_{\max}$ is the upper endpoint in the row.
\[
\begin{array}{c|rrr|rr}
p_0&H&J&\tau&\gamma\ \text{lower}&\text{margin}\\ \hline
[.29,1/3]&.247&412&.436&.05871&.021\\
{}[.24,.29]&.254&445&.4385&.05491&.033\\
{}[.18,.24]&.264&488&.442&.04971&.050\\
(0,.18]&.291&650&.4502&.03725&.018
\end{array}
\]
In every row $q_0+1/1120<11.99H$, so $q\le HD$. The first
condition fails for each class with probability at most
$m\exp(-.00127D)$ by $\phi(.95,1)>.00127$.
Suppose the first holds and the second fails.
Choose a violating pair by a fixed rule with $a=|A|\le |B|$. Every
vertex of $A$ has at least $(0.95-H)D$ neighbours in $A$, and every
vertex of $B$ has fewer than $HD$ in $A$.
For each possible $a$, conditional on the choice of $U$, sample
an ordered sequence $R'$ of $r=\lceil Ja/D\rceil$ vertices uniformly
from $U$ with replacement. This conditioning will save a factor
$p^{-r}$ in the probability of sampling entirely from $A$. Put
\[
                   X=\{v:d(v,R')\ge\tau rD/a\}.
\]
For a fixed bad partition with this $a$ the probability that all
samples lie in $A$ is $(a/(pm))^r$. Conditional on this event each vertex
of $A\cup B$ is misclassified with probability at most
$\exp(-\gamma J)$ by the two binomial tails.
As $2^{61/2}\exp(-\gamma J)<.0041\cdot11.99$,
the expected number of mistakes is below $\varepsilon D/2$.
With conditional probability at least $1/2$ we therefore have
\[
                    |A\setminus X|+|B\cap X|\le\varepsilon D .
\]

We now reverse the order of the two choices. Fix $a$ in advance
and sample $R'$ from $U$ whether or not the partition is bad.
Condition only on the value of $R'$,
and let $Q$ consist of its distinct entries. Conditional on $R'$,
the set $U$ is uniform among the $pm$-subsets containing $Q$,
because each such set gives the same likelihood $(pm)^{-r}$.
As $a\le pm/2$,
\[
 \frac{|Q|}{pm}\le\frac{J}{2D}+\frac1{pm}<0.025 .
\]
For any fixed set $Z$ of at least $s$ vertices, $|Z\cap U|$
stochastically dominates its intersection size with a uniform
$(pm-|Q|)$-subset of the entire graph. Indeed, draw a uniform
permutation, include $Q$ and then take the first $pm-|Q|$ entries
outside $Q$. This contains the first $pm-|Q|$ entries of the
permutation. The smaller sample gives mean at least $0.975D$.

Start with the smaller side $T_0$ of $X,V(G)\setminus X$, breaking
ties by a fixed rule. Repeatedly delete all vertices of $T_i$ with
at least $s$ neighbours outside it to obtain $T_{i+1}$. The cut
hypothesis guarantees that this empties $T_0$. If classification
succeeds, $T_0$ contains all but at most $\varepsilon D$ members of
one of $A,B$. That set has more than $\varepsilon D$ members by
the first condition and failure of the second. At the first deletion
of one of its members, that vertex has at most $(H+\varepsilon)D$
neighbours in $U\setminus T_i$. Given $R'$, all deletion lists and
the corresponding outside neighbourhoods are fixed. The conditional
probability of any such small intersection is therefore at most
$m\exp(-\zeta D)$ since $\phi(H+\varepsilon,0.975)=\zeta$.

Comparing the two probability bounds, the probability of failure
of the second assertion with this $a$ and the first assertion true
is at most $2m\exp(-\zeta D+r\ln(pm/a))$. Since
$x\ln(1/x)\le1/\mathrm e$ for $0<x\le1$,
\[
 r\ln(pm/a)\le\ln m+\frac{J}{\mathrm e p S^2}D
       \le\ln m+\frac{Jp_0}{\mathrm e\,11.99^2}D
       \le\ln m+(\zeta-.017)D .
\]
Here $pS\ge11.99$ and $S=12/p_0$.
Summing over $a$ and all three classes gives failure probability at most
\[
        3m\exp(-0.00127D_0)+6m^3\exp(-0.017D_0)<1,
\]
where $D_0=11.99\sqrt m$. Both terms decrease for $m\ge1120^2$.
Fix a partition meeting the conditions.

\paragraph{Reserving edges.}
Keep all edges inside each class for the time being. Also reserve
one edge from each $x\notin U$ to a representative in $U$.
Orient the bipartite graphs between pairs of classes so that
indegree and outdegree differ by at most one at each vertex in
each such graph. This follows by adding a new vertex joined to all
odd vertices, orienting along an Euler tour of each component,
and removing the new vertex. Thus each outside vertex sends at
least $0.475D-1\ge5\sqrt m$ edges into $U$. Use only outgoing edges
to ensure disjoint reservations. Choose representatives greedily,
allowing at most $B=\lceil\sqrt m\rceil$ assignments per vertex.
Fewer than $1.01\sqrt m$ vertices can be at capacity in a class
since there are at most $m$ assignments to it.

\paragraph{Routing a matching.}
We verify that the reserved edges for $U$ can join any matching of pairs outside $U$ by edge-disjoint paths with interiors in $U$. Each end initially has a private edge to its representative. Representatives of pending ends may be moved along edges of $G[U]$, extending these private paths. We keep at most $B$ pending ends at each representative.

Let $F$ be the set of edges used in shortest paths between representatives so far, excluding edges used to move representatives. A vertex is available when $d_F(v)<g\sqrt m$.
Thus, as the construction proceeds, a vertex may cease to be
available but cannot become available again. For each successive pair join its two current representatives by a shortest path on the available vertices of $G[U]-F$, permitting a path of length zero. Remove the two ends from the pending list and add the path edges to $F$. For each newly unavailable vertex, move all its pending ends by different unused edges to available vertices with spare capacity. An edge used for a move has a permanently unavailable endpoint, so cannot occur on a later shortest path.

Here are the details ensuring that these operations are possible. Before or just after a shortest path, take a vertex $x$ that is available or just became unavailable. Put $M_x=\{v:xv\in E(G[U])\setminus F\}$. Every shortest path taken so far contains at most three members of $M_x$. Indeed at that time $x$ was available, and four visits could be shortened by replacing the segment between the first and last by two edges via $x$, then erasing any closed parts. The two edges were available since both endpoints were then available and the edges are still outside $F$. There have been at most $(1-p_0)m/2+1$ paths, so
\[
 \sum_{v\in M_x}d_F(v)\le 3(1-p_0)m+6 .
\]
Thus at most $(3(1-p_0)m+6)/(g\sqrt m)$ members of $M_x$ are unavailable. Including used edges, at most
\[
             g\sqrt m+2+(3(1-p_0)m+6)/(g\sqrt m)<q_0\sqrt m
\]
incident edges are lost to $F$ or to unavailable vertices.

If two available components were distinct, their vertex sets would contradict the assertion about disjoint sets in $U$, since every vertex of either component has fewer than $q$ neighbours outside its component in $U$. Thus all available representatives can be joined. For a newly unavailable vertex the estimate leaves at least $0.95D-q_0\sqrt m>7\sqrt m$ unused edges to available neighbours. This last step uses the stronger bound on the number of neighbours, independently of the separation threshold $q$. Of these neighbours fewer than $1.01\sqrt m$ can be at capacity at any time. Even after excluding these, there are more than $B$ choices. Move the pending ends from each such vertex one by one, using distinct neighbours. An edge from a newly unavailable vertex to a still available vertex has not been used for an earlier move, since both vertices were previously available. This proves the induction. The resulting walks are edge-disjoint. Erase closed subwalks to obtain paths. Any edges freed in this way lie inside $U$, since only the first and last vertices of each walk are outside $U$. Return them to the unused internal graph.

\paragraph{Using the classes in order.}
Keep the reserved edges between different classes out of all three path decompositions. First close paths on the edges between $U_2$ and $U_3$ through $U_1$. Next close paths on edges between $U_1$ and $U_3$ together with the remaining edges inside $U_1$, using $U_2$ for the joins. Finally close paths on edges between $U_1$ and $U_2$ together with the remaining edges inside $U_2$, using $U_3$. At each step the current joining class still has its entire internal graph. On the complement of that class use the path observation and set aside the exceptional edges. The path ends form a matching, and each original path and its join form a simple cycle because their interiors are in disjoint sets. The connecting paths use only the reserved cross edges and edges inside their joining class.

The three steps use at most $\sum_U(m-|U|)/2=m$ cycles and
leave at most $4m$ exceptional edges and unused reservations
outside the remaining internal graph of $U_3$. Apply induction to
this graph. It remains to verify
\[
        4\lambda+p_0(1+h(y\sqrt{p_0}))\le h(y).
\]
We have $4\lambda\le .004y$. If $y>y_0$, then $p_0=1/3$ and
$h(y)\ge h_0(y_0)>.462$. The second inequality in \eqref{hcost}
suffices since $(1-3^{-5/4})\cdot.462>1/3+.004\cdot.009$.
If $y\le y_0$, put $t=\sqrt y$ and use
$h(y\sqrt{p_0})\le6.2t/3^{1/4}+11t^2/\sqrt3$.
After multiplying by $S$ it suffices that
\[
 (A_0+B_0t)(6.2+10.996t)-
 12(1+6.2t/3^{1/4}+11t^2/\sqrt3)\ge0.
\]
The left side exceeds $.23+5t-5.36t^2>0$ here. This closes the
induction.
\end{proof}

\section{Decomposing the remaining even graph}\label{sec:finaleven}

Consider a bound of the form $\cd(G)\le a\rho(G)+be(G)$.
To allow the deletion of a cycle of length twelve without any
decrease in rank, we take $b=1/12$. Attaching a triangle at one
vertex increases the rank by two, the number of edges by three
and the cycle number by one. Equality for this operation gives
$2a+3b=1$, so $a=3/8$. In proving this bound we allow
parallel edges since they can arise when we suppress vertices of
degree two.

All multigraphs in this section are loopless. Two parallel edges
form a cycle of length two. Write $S(G)$ for the simple support of
$G$ and put $M(G)=e(G)-e(S(G))$. Degrees and edge counts in $G$
include multiplicities. The rank is unchanged on passing to $S(G)$.

\begin{proposition}\label{terminal}
Every loopless even multigraph $G$ satisfies
\begin{equation}\label{eq:terminal-weight}
  24\cd(G)\le P(G),\qquad
  P(G)=9\rho(G)+2e(G)+11M(G).
\end{equation}
In particular, for simple even graphs,
\[
                  \cd(G)\le\tfrac38\rho(G)+e(G)/12 .
\]
\end{proposition}

With the first two coefficients fixed, the two-edge cycle shows
that the coefficient of $M(G)$ cannot be less than eleven.
Suppressing a vertex of degree two with distinct neighbours saves
$9+2$ in the first two terms of $P$. This pays exactly for a new
parallel edge, should one be created.

We begin with a useful observation. If a simple even graph on $n\ge3$ vertices has a vertex $v$ of
degree at least $n-2$, then it satisfies Conjecture~\ref{conj:hajos}.
Indeed, the odd vertices of $G-v$ are just the neighbours of $v$,
and there are $2\lfloor(n-1)/2\rfloor$ of them. By Lov\'asz's
path and cycle decomposition theorem~\cite{Lovasz}, the edges of
$G-v$ can be partitioned into at most $\lfloor(n-1)/2\rfloor$
paths and cycles. Counting ends forces all the pieces to be paths,
with each neighbour of $v$ an end exactly once. Close them through
$v$.

\begin{lemma}\label{lem:terminal-small}
Let $G$ be a loopless even multigraph. If $S(G)$ contains no cycle of
length at least nine, or if at most five vertices of $G$ have degree
at least six, then
\[
                        2\cd(G)\le\rho(G)+M(G).
\]
\end{lemma}

\begin{proof}
Fix either hypothesis. Among counterexamples of positive order to
$2\cd(G)\le |V(G)|-1+M(G)$ under that hypothesis, choose one
minimising $|V(G)|+e(G)$. Both hypotheses pass to blocks.
Each block is even, as is seen by decomposing the graph into cycles.
The rank, $M$ and the cycle number add over blocks, with all copies
of an edge kept together. Thus $G$ is connected and has no cut
vertex. A block $B$ on two vertices with $s$ parallel edges has
$2\cd(B)=s=1+M(B)$. Consequently $S(G)$ is $2$-connected.

Apply the reduction theorem of Fan and Xu~\cite{FXfinite}, in the
form of~\cite[Appendix~A, Theorem~21]{FGHfinite}. It gives a
reduction $H$ with $2\cd(H)>|V(H)|-1+M(H)$ in which the number of
vertices of degree less than six, plus the excess multiplicity,
is at most one. To see that minimality applies, observe that no
reduction increases the degree of a surviving vertex. Nor can the
circumference of the support increase. For deletion of a cycle or an
isolated vertex this is immediate. On suppressing a vertex of degree
two, a new edge can be expanded back to a path. The remaining move
deletes a vertex with four distinct neighbours $x,y,z,w$ and adds
$xy,zw$, where $xy$ was present and $zw$ absent. A cycle of the
new support can use the old $xy$, so only $zw$ ever needs to be
expanded, even when both pairs occur. Every proper reduction decreases
$|V(G)|+e(G)$. Hence
\begin{equation}\label{eq:terminal-reduced}
       M(G)+|\{u:d_G(u)<6\}|\le1 .
\end{equation}

If at most five vertices have degree at least six, a simple $G$
would have at most six vertices and could have no such vertex.
If $M(G)=1$, all vertices have degree at least six, but there are
at most five of them and the maximum degree is at most five.
In either case this is impossible, since $|V(G)|\ge3$ and
\eqref{eq:terminal-reduced} allows at most one vertex of degree
less than six.

We may therefore assume that $S(G)$ has no cycle of length at least
nine. All its vertices have degree at least six with the possible
exception of one vertex or of the two adjacent ends of a double
edge. Each pair at distance two thus has a member of degree at least
six. By Fan's circumference theorem~\cite[Theorem~2]{Fan84},
the support contains a cycle of length at least
$\min\{|V(G)|,12\}$. Hence $n=|V(G)|\le8$.

By \eqref{eq:terminal-reduced} we may choose a vertex $u$ of
degree at least six that is not an end of a double edge. Indeed,
$n\ge3$ and if $M(G)=1$ all vertices have degree at least six.
For $M(G)=0$ the path argument above applies at $u$, since
$d_G(u)\ge n-2$. If $M(G)=1$ and $n\le7$, subdivide one copy of the
double edge. This preserves the cycle number, since the two edges at
the new vertex must lie in the same cycle. The resulting simple graph
has $n+1\le8$ vertices and $u$ still has degree at least six, so the
same argument applies. If $M(G)=1$ and $n=8$, remove the two parallel
edges as one cycle. The remaining graph is simple and $u$ still has
degree six. We need at most three further cycles, giving
$2\cd(G)\le8=n-1+M(G)$.

Thus the bound with $|V(G)|-1$ holds. Applying it to each component
gives the asserted bound with $\rho(G)$.
\end{proof}

The next lemma allows us to remove a cycle through a vertex of
degree four and then suppress that vertex without increasing the
excess multiplicity. For this purpose an edge between the two
remaining neighbours causes no difficulty if the cycle uses it.

\begin{lemma}\label{lem:terminal-four}
Let $S$ be a $2$-connected simple graph containing a cycle of length
at least nine, and let $v$ be a vertex of degree four. If $S[N(v)]$
is regular, then there is a cycle $Q$ through $v$ of length at least
seven such that the two neighbours of $v$ in $S-E(Q)$ are
nonadjacent in that graph.
\end{lemma}

\begin{proof}
Write $U=N(v)$ and fix a cycle $C$ of length at least nine.
If $U$ is independent, take $C$ when it contains $v$. Otherwise
join $v$ to two distinct vertices of $C$ by paths disjoint except at
$v$ and meeting $C$ only at their ends. Such paths exist by
Menger's theorem. They and the longer arc of $C$ give a cycle of
length at least $2+5=7$.

Suppose next that $S[U]$ is a matching with edges on the pairs
$X$ and $Y$. It suffices to use one neighbour from each pair at $v$.
If $v$ is outside $C$, split $v$ into two vertices $v_X,v_Y$ with
neighbourhoods $X,Y$, respectively. There are disjoint paths from
these two vertices to distinct vertices of $C$. Indeed, deleting
one of the split vertices leaves the other connected to $C$ since
$S-v$ is connected. After deletion of any other vertex $z$, a path
in $S-z$ from $v$ to $C-z$ lifts to a path from one of the split
vertices. Thus no single vertex separates the two sets, and
Menger's theorem applies. Stop the paths at their first visits to
$C$, identify $v_X,v_Y$ and use the longer arc as before.

If $v$ lies on $C$, we need only consider the case when both its
neighbours on $C$ belong to $X$. In $S-v$ take a shortest path
from $Y$ to $C-v$, say from $y$ to $z$, allowing $y=z$. Use the
edge $vy$, this path and a longer $z$--$v$ arc of $C$. When the
path has positive length the resulting cycle has length at least
seven. When $y=z$, write $X=\{x,x'\}$ with $xv$ the last edge of
the chosen arc. The other neighbour $x'$ is internal to the unused
arc, since $y\notin X$. Replace $xv$ by $xx'v$. This gives the
required length and still uses one neighbour from each pair.

Finally $S[U]$ is a four-cycle or a complete graph. There is an
edge $pq$ outside $U\cup\{v\}$. Otherwise $V(S)\setminus U$ would
be independent and every cycle would have length at most eight.
By $2$-connectivity and Menger's theorem there are two
vertex-disjoint paths from $\{p,q\}$ to $U$. Stop them on first reaching $U$. They avoid
$v$, and together with $pq$ they form a path $L$ of length at least
three with distinct ends in $U$ and interior outside $U\cup\{v\}$.
If its ends are adjacent, label a four-cycle on $U$ as $abcda$
with ends $a,b$ of $L$. Close $L$ by $avdcb$. The remaining
neighbours are $b,c$, and $bc$ has been used. If the ends are
nonadjacent, label the four-cycle $abcda$ with ends $a,c$ of
$L$. Close it by $abvdc$. The remaining neighbours $a,c$ are
nonadjacent. Both closing paths have length four.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{terminal}]
Choose a counterexample $G$ minimising $n+e(G)$, where $n=|V(G)|$,
and write $S=S(G)$ and $M=M(G)$. All terms in
\eqref{eq:terminal-weight} add over blocks. For a block $B$ of $s$
parallel edges, $s$ is even and
\[
          P(B)=9+2s+11(s-1)=13s-2\ge12s=24\cd(B).
\]
It follows that $S$ is $2$-connected. We shall repeatedly use the
fact that no cycle can be removed with a decrease of at
least $24$ in $P$, for then we could apply minimality to the
remainder and add the cycle back. In particular, $S$ has no cycle of length at least
twelve, since neither rank nor excess multiplicity increases on
deleting edges.

A vertex of degree two has distinct neighbours by $2$-connectivity.
On suppressing it, the rank and the edge count each drop by one,
while $M$ increases by at most one. Hence $P$ does not increase.
A decomposition lifts without any extra cycle by expanding the new
edge, a contradiction. Thus $\delta(G)\ge4$.

If three copies of an edge are present, remove two as a cycle.
The decrease in $P$ is at least $4+2\cdot11$. If two distinct
edges of $S$ have parallel copies, there is a cycle of $S$ through
both edges by $2$-connectivity. Removing a copy of that cycle
decreases $M$ by at least two and again saves at least $24$.
Therefore $M\le1$. Since $e(G)\ge2n$,
\[
         P(G)-12(\rho(G)+M)=2e(G)-3(n-1)-M>0.
\]
Lemma~\ref{lem:terminal-small} now shows that $S$ contains a cycle
of length at least nine.

\paragraph{A vertex of degree four.}
Suppose $v$ has degree four in $G$ and has four distinct neighbours.
If they can be paired as $xy,zw$ with $xy\in E(S)$ and
$zw\notin E(S)$, delete $v$ and add one copy of each pair. The rank
drops by at least one, the edge count by two, and $M$ increases by
one. Thus $P$ drops by at least $9+4-11=2$. In any decomposition of
the new graph the cycle containing $zw$ can use at most one copy
of $xy$. There is another copy of $xy$ on a different cycle.
Expand this copy and $zw$ through $v$ on their respective cycles.
This lifts the decomposition without increasing its size, contrary
to minimality.

In the absence of such a pairing, each pair is an edge if and
only if its complementary pair is an edge. The induced graph is
a union of some of the three perfect matchings of $K_4$, so it is
regular. Choose $Q$ by Lemma~\ref{lem:terminal-four}. Delete its
edges, taking one copy of each, and suppress $v$. Write $x,y$ for
its two remaining neighbours. Either $xy$ was absent from $S$ or the
edge added on suppression replaces a copy used by $Q$. Even if that copy
belonged to a double edge, the final excess multiplicity is at most
$M$. The rank drops by at least one and the edge count drops by
$|Q|+1$. Thus the decrease in $P$ is at least
\[
                        9+2(7+1)=25 .
\]
Expanding the new edge and restoring $Q$ adds only one cycle.
This rules out every vertex of degree four with four distinct
neighbours.

\paragraph{The last double edge.}
If $xy$ is a double edge, every vertex of $S$ other than $x,y$
now has degree at least six. By the prescribed-endpoint theorem
of Erd\H{o}s and Gallai~\cite{EGconst}, there is an $x$--$y$ path
of length at least six in $S$.

For completeness, the path assertion with lower bound $k$ on the
degrees other than at $x,y$ follows by induction on $k$. For
$k\le2$ use a cycle through $x,y$. For $k\ge3$, if $S-x$ is
$2$-connected, choose a neighbour $z\ne y$ of $x$ and use induction
from $z$ to $y$ in $S-x$, prepending $xz$. Otherwise $S-x$ has a cut vertex, since
$k\ge3$ implies $|V(S)|\ge4$. Choose an end block $B$ of $S-x$ whose interior avoids $y$, and let $b$ be
its cut vertex. Some neighbour $z$ of $x$ is in $B-b$, since
otherwise $b$ separates $B-b$ from $x$ in $S$. All vertices in
$B-b$ have degree at least $k-1$ in $B$, so $B$ is not a single
edge. Apply induction in $B$ from $z$ to $b$, prepend $xz$ and
append a $b$--$y$ path in $S-x$ avoiding $B-b$, possibly of
length zero.

Close the resulting path of length at least six with one copy of
$xy$. The cycle saves at least $2\cdot7+11=25$ in $P$, since a
parallel copy has been removed. Hence $G$ is simple.

\paragraph{The remaining orders.}
We have $\delta(G)\ge6$. Applying Fan's theorem
\cite[Theorem~2]{Fan84} once more gives a cycle of length at
least $\min\{n,12\}$. It follows that
$9\le n\le11$ and $G$ has a Hamilton cycle $C$. If
$\Delta(G)\ge n-2$, the path argument preceding
Lemma~\ref{lem:terminal-small} gives the conjectured bound, which
suffices since $P(G)\ge12(n-1)$. Thus we may assume
$\Delta(G)\le n-3$.

Put $R=G-E(C)$. For $n=9,10$ the graph $G$ is $6$-regular, so
$R$ is $4$-regular. Lemma~\ref{lem:terminal-small} gives
\[
   \cd(G)\le1+\lfloor(n-1)/2\rfloor=5,\qquad
   P(G)=9(n-1)+6n\ge126>24\cdot5 .
\]
For $n=11$ let $t$ be the number of vertices of degree eight.
All other degrees are six. Hence
\[
                 P(G)=156+2t,\qquad P(G)/24=6+\tfrac12+t/12.
\]
The vertices counted by $t$ are exactly the vertices of degree
six in $R$, and all its other vertices have degree four.
If $t\le5$ or $R$ has no cycle of length at least nine, then
Lemma~\ref{lem:terminal-small} gives $\cd(R)\le5$, so six cycles
suffice for $G$. Otherwise $t\ge6$. Remove a cycle of length at
least nine from $R$. At most two vertices of degree six can remain,
since each vertex on the cycle loses two in degree. The same lemma
gives at most five further cycles. We have used at most seven in
all, and $156+2t\ge168=24\cdot7$. This is the final contradiction.
\end{proof}

For every even graph $G$ of order $n\ge1$ with $e$ edges we have
\begin{equation}\label{end:bound}
 \cd(G)\le\tfrac38\rho(G)+
      n\int_0^{e/n}\frac{dt}{\max\{12,\lceil 2t\rceil\}}.
\end{equation}
Indeed, as long as a longest cycle has length $c\ge12$, it satisfies
$c\ge\lceil2e/n\rceil$ by the circumference theorem. The integrand
is nonincreasing, so deleting the cycle decreases the bound by at
least one. At termination the remaining graph has at most $11n/2$
edges, so the integral term is exactly the remaining edge count
divided by twelve. Apply Proposition~\ref{terminal}.

For any upper bound $z\ge128$ on $e/n$ this gives
\[
      \cd(G)<n\big(\tfrac12\ln z-0.040\big).
\]
Here is a short verification of the constant. Write
$H_k=\sum_{i=1}^k 1/i$ and interpolate linearly between successive
integers. The integral up to $z$ is $(1+H_{2z}-H_{12})/2$.
For every integer $j\ge13$, convexity gives
\[
      \frac1j\le\int_{j-1/2}^{j+1/2}\frac{dt}{t}.
\]
Summation and the concavity of $\ln(x+1/2)$ therefore give
$H_x-H_{12}\le\ln((x+1/2)/(25/2))$ for every real $x\ge12$.
Consequently the constant added to $\frac12\ln z$ is at most
\[
 \frac78-\ln\frac52+\frac12\ln\left(1+\frac1{4z}\right)
 \le \frac78-\ln\frac52+\frac1{1024}<-0.040 .
\]
For the last step it suffices to use
$\ln(5/2)>2\sum_{j=0}^4(3/7)^{2j+1}/(2j+1)>0.91625$.

\section[Proof of Theorem~\ref*{linear}]{Proof of Theorem~\ref{linear}}\label{lin:numerics}

The preceding section gives a bound of
$(\tfrac12\ln z-0.040)n$ when $e(G)\le zn$ and $z\ge128$.
Each of the next two applications of Lemma~\ref{const:medium}
halves the coefficient of the logarithm.

\begin{lemma}\label{late:numerical}
For an even graph $G$ of order $n\ge1$, put $z=e(G)/n$ and
$z_*=\max\{65536,z\}$. Then
\begin{align*}
 \cd(G)/n&\le4.333+\tfrac14\ln z_* &&(z\le2^{41}),\\
 \cd(G)/n&\le7.262+\tfrac18\ln z_* &&(z\le1.5\cdot10^{16}).
\end{align*}
\end{lemma}
\begin{proof}
We prove the two inequalities in order. Suppose that for the
remaining graph with $nz'$ edges we have the bound
$n(A+w\ln\max\{z_0,z'\})$. In the first row of the table we use
the estimate following~\eqref{end:bound}. In the second row we use
the first inequality of the lemma.
\[
\begin{array}{c|rrr|rrrc}
 &A&w&z_0&a&b&d&M_0\\\hline
 1&-.040&1/2&128&4&5&.00269&1.91350\\
 2&4.333&1/4&65536&8&9&.00097&1.53020
\end{array}
\]
If $z\le65536$, apply the harmonic estimate at $65536$.
Otherwise let $x$ be the current edge count divided by $n$,
initially $z$. While $x>65536$ and some cycle has length
$l\ge ax$, remove one such cycle. The drop in $(w/2)n\ln x$
is at least $wl/(2x)\ge1$. If this stops with $x\le65536$
then $x>65535$, since each step decreases $x$ by at most one.
The total cost per vertex is at most
$(w/2)\ln(z/65535)-.040+\frac12\ln65536$,
which suffices in either row.

If $x>65536$ at termination, set $k=\lceil ax\rceil$ and
$\lambda=d/\sqrt k$. Apply Lemma~\ref{const:dfs} with the
indicated $b$. The orders are at most $(2b+1)k\le2^{61}$ and
$d\sqrt{2b+1}\le.009$. Use Lemma~\ref{const:medium} on each piece.
For a full group of $t$ original vertices put $u=k/t$, so
$1/(2b)\le u\le1/b$. Its contribution to $D_{\rm cyc}+\lambda I$
per original vertex is at most
\[
 (1+u)\big(1+h(d\sqrt{1+1/u})\big).
\]
The final group, if smaller than $bk$, has no added vertices, so
$u=1/b$ also suffices there. The display is convex as a function
of $u$. Indeed it is a maximum of nonnegative combinations of
$(1+u)^{1+\alpha}u^{-\alpha}$ with $\alpha=0,1/4,1/2$.
Each function has second derivative equal to itself times
$\alpha(1+\alpha)/(u^2(1+u)^2)$. Thus it suffices to check
\[
 \max_{j=b,2b}(1+1/j)\big(1+h(d\sqrt{j+1})\big)< M_0 .
\]
Direct substitution gives upper bounds $1.913496$ and $1.530196$.
Summing by the original orders gives $D_{\rm cyc}/n+\lambda z'\le M_0$
for the density $z'$ of the unused graph on the original vertices.
This graph is even, since only cycles have been removed.
In row two $z'\le M_0\sqrt{8\cdot1.5\cdot10^{16}+1}/d<2^{41}$,
which verifies the input range of row one.

The tangent inequality for the logarithm gives
\[
 w\ln\max\{z_0,z'\}\le\lambda z'+w\ln(w/d)-w+(w/2)\ln k .
\]
This holds also for $z'\le z_0$ because $w/(\mathrm e\lambda)\ge z_0$
in each row by $k\ge65536a$. Including the preliminary cycles,
the bound per vertex is at most
\[
 \frac w2\ln z+A+M_0+w\ln(w/d)-w+\frac w2\ln(a+1/65536).
\]
The terms after $A$ sum to less than $4.373$ and $2.929$,
respectively. This proves both inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{linear}]
We now return to the original even graph $G$ of order $n$.
We shall first obtain the estimate with $n$ in place of $\rho(G)$.
Recall that $N_0=2^{10^{18}}$ in Lemma~\ref{fastpower}.
Let $\Delta_0=2N_0$. Start from $G$ and perform the first applicable
operation below, repeating until no vertices remain. An edge set
aside is deleted from the working graph and retained for later use.
\begin{enumerate}
\item Delete a vertex of degree less than $\Delta_0$, setting aside
its incident edges.
\item If a cycle for some $b\ge1$ contains at least $b^{3/2}$ vertices
of current degree at most $b$, remove the cycle.
\item The current graph is now light. Choose $S$ by
Lemma~\ref{const:light}. Since a vertex of $S$ has at most $10^4$
neighbours outside, $|S|\ge\Delta_0-10^4+1>N_0$.
Remove the packing of Lemma~\ref{fastpower} in $S$ and set aside
the remaining internal edges. Delete all vertices of $S$ with at
most $10^4$ outside neighbours, setting aside those outside edges.
\end{enumerate}
In the second operation use Kim's potential argument \cite[Section~2]{Kim}
with the contribution at a vertex of current degree $d$ given by
\[
                        \sum_{N_0/2\le j\le\lfloor d/2\rfloor}(2j)^{-3/2}.
\]
The total initial potential is less than $0.001n$, by integrating
$(2x)^{-3/2}$ from $N_0/2-1$ to infinity. It never increases.
At the second operation the specified vertices have degree at least
$2N_0$, and each loses at least $b^{-3/2}$ in potential. Thus the
operation occurs fewer than $0.001n$ times. In the third operation
at least $|S|/1.145$ vertices are deleted, so $\sum |S|\le1.145n$.
In total we have used at most $(0.001+1.0001\cdot1.145)n$ cycles.

All edges set aside together form an even graph on the original
vertices, since the other edges were removed in cycles. Its number
of edges divided by $n$ is at most
\[
                \Delta_0+10^4+13\cdot 10^{12}\cdot1.145\le 2^{10^{18}+2}.
\]

For a graph with at most $nz$ edges, delete cycles of length at least
$k=\lceil1024z\rceil$ until there are none. This costs at most
$n/1024$ cycles. Apply Lemma~\ref{const:dfs} with $b=1024$.
The pieces have total order at most $Tn$, where $T=1025/1024$,
and maximum order at most $2049k$.

First take $z=2^{10^{18}+2}$. Then $2049k<2^{10^{18}+26}$.
By row A of Lemma~\ref{newpack}, at most $1.014Tn$ further cycles
leave at most $T2^{221}n<2^{222}n$ edges. Repeat the preceding
long-cycle deletion and grouping with $z=2^{222}$.
Now $2049k<2^{245}$. For the row B packing on these pieces let
$v$ be its cycle count divided by $n$ and $x$ the remaining
edge count divided by $n$. We obtain
\[
              571v+2^{-36}x\le820T .
\]
The remaining graph is even and $x\le820T2^{36}<1.5\cdot10^{16}$.
Using the tangent to $\ln x$ at $x_0=571\cdot2^{36}/8$ gives
\[
 v+\tfrac18\ln\max\{65536,x\}
 \le \frac{820T}{571}-\tfrac18+\tfrac18\ln x_0 .
\]
For $x$ below the cutoff use $x_0/\mathrm e>65536$.
Hence Lemma~\ref{late:numerical} and the previous steps yield
\begin{align*}
 \frac{\cd(G)}{n}
 &\le .001+1.0001\cdot1.145+2/1024+1.014T\\
 &\quad+7.262+\frac{820T}{571}-\tfrac18+
             \tfrac18\ln(571\cdot2^{33})\\
 &<14.39020<14.4 .
\end{align*}
Finally, for a connected even graph on $n$ vertices identify one
specified vertex in each of $l$ copies to a single vertex. Every
simple cycle lies in one copy, so $l\cd(G)\le14.4(1+l(n-1))$.
Divide by $l$ and let $l$ tend to infinity. Sum over connected
components, including isolated vertices, to get $14.4\rho(G)$.
\end{proof}

\paragraph{Logarithmic estimates.}
To estimate a logarithm one may first remove a
power of two, reducing the argument to $1\le x\le2$, and put
$y=(x-1)/(x+1)$. The bounds used are
\[
 0\le\ln x-2\sum_{j=0}^{34}\frac{y^{2j+1}}{2j+1}
 \le\frac{2y^{71}}{71(1-y^2)}.
\]
They follow by summing the tail of the series for the inverse
hyperbolic tangent.

\phantomsection
\addcontentsline{toc}{section}{Supplementary material}
\section*{Supplementary material}
The directory \texttt{anc/} contains the source code, input data,
reference outputs and instructions in \texttt{README.json}. Run the
scripts from that directory with Python 3.11 or later. The proof
of Theorem~\ref{main} uses two computations.
The script \texttt{verify\_density.py} checks the 395 rows of
\texttt{witnesses.tsv} and the sum in~\eqref{five:terminal} by exact
arithmetic. The program \texttt{EarCertificate.py} performs the
search in Lemma~\ref{r5:ears} for $5\le c\le18$.

The script \texttt{Hajos\_14\_4\_check.py} provides an additional check
of the numerical estimates in Sections~\ref{mainpack}, \ref{msection}
and~\ref{lin:numerics}. The proofs of Theorems~\ref{linear} and
\ref{thm:sharp} do not depend on these computations.

\phantomsection
\addcontentsline{toc}{section}{AI Declaration}
\section*{AI Declaration}
\begingroup\hyphenpenalty=10000\relax
OpenAI’s ChatGPT assisted in developing and checking the mathematical arguments and in
preparing the manuscript. The author is responsible for the content of the paper.
\par\endgroup

\clearpage
\phantomsection

\end{document}